\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type II: Generation in the holomorphic case and reconstruction from low weights},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Holomorphic VOA, Strong generation, C2-algebra, Two-point function, Vacuum character, Fusion rule, Reconstruction}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{3pt plus 1pt minus 1pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}
\newcommand{\tht}{\mathsf T}

\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\proj}{\operatorname{pr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\compref}[3]{\href{https://hexagonmath.org/pdf/2612.07761v2\#page=#2}{#3}}
\begin{document}

\shorttitle{II: Generation in the holomorphic case and reconstruction from low weights}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{II: Generation in the holomorphic case and reconstruction from low weights}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
Let $V$ be a strongly rational holomorphic vertex operator algebra of positive central charge $c$. We prove that the weights through $c/8$ generate $V$ as a vertex algebra. The lattice algebra $V_{D_c^+}$ is the unique case in which weight $c/8$ is needed. Strong generation holds through $\max(c/8,c/4-3)$. For $R_V=V/C_2(V)$ we obtain
\[
   (R_V)_n=0\quad(n>c/4),\qquad
   \dim R_V\le 1+\dim V_{c/4},\qquad
   \dim R_V\le e^{\pi c/\sqrt6}.
\]
The top weight bound is attained at every positive multiple of eight. For any strongly rational vertex operator algebra with $c\le C$ and at most $r$ inequivalent simple modules, the graded space through weight $n_0$, the vacuum and the products $a_i b$ for $a\in V_i$, $b\in V_j$ and $1\le i,j\le n_0$ determine the isomorphism class, with $n_0=O_r(1+\max(C,0))$. For rational $C$ the cutoff is computable. The proof recovers the module actions from these products.
\end{abstract}

\begin{keywords}
Holomorphic VOA \sep
Strong generation \sep
$C_2$-algebra \sep
Two-point function \sep
Vacuum character \sep
Fusion rule \sep
Reconstruction
\MSC[2020]{17B69, 11F03, 81T40}
\end{keywords}
\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type II: Generation in the holomorphic case and reconstruction from low weights},pdfkeywords={Holomorphic VOA, Strong generation, C2-algebra, Two-point function, Vacuum character, Fusion rule, Reconstruction}}

\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:c2}{The top weight and dimension of the C2-algebra}
\resultbookmark{thm:only}{Recognition of the holomorphic case}
\resultbookmark{thm:gen}{Strong generation}
\resultbookmark{thm:ordinarygen}{Sharp weight bound for generation}
\resultbookmark{thm:closed}{Families over the closure of the realized locus}
\resultbookmark{thm:onedegree}{Recovering products from modes of degree -1}
\resultbookmark{cor:closedorbit}{Closed holomorphic orbits}
\resultbookmark{thm:spectrum}{The vacuum character and the number of twists}
\resultbookmark{thm:unitary}{Positivity and four-point monodromy}
\resultbookmark{thm:fusionthermal}{A trace inequality for fusion products}
\resultbookmark{thm:barerecover}{Recognition at bounded charge and rank}
\resultbookmark{thm:shortact}{A length bound for actions in a fusion category}
\bookmarksetup{startatroot}

\section{Introduction}

At central charge $24$, a strongly rational holomorphic vertex operator algebra $V$ with $V_1=0$ is generated by $V_2$ as a vertex algebra. Yet strings of negative modes of these same states on the vacuum cannot span $V$ (\cref{cor:two}). Which weights suffice for these two kinds of generation? If all we know are products in low weights, can we recognize $V$ without a list of its defining relations?

\subsection{Generation and the quotient by negative products}

We work over $\C$. A vertex operator algebra (VOA) of CFT type has nonnegative integral grading and $V_0=\C\vac$. Strong rationality means simplicity, self-contragredience, rationality and $C_2$-cofiniteness in addition to CFT type. Rationality is complete reducibility of admissible modules. We call $V$ holomorphic if its only irreducible ordinary module up to isomorphism is $V$. Write $c$ for the central charge and $V_{\le b}$ for the sum of the weight spaces through $b$. Write $\omega$ for the conformal vector, $L(n)=\omega_{n+1}$ and $T=L(-1)$ for translation on states. All nondegenerate invariant bilinear forms on VOAs of CFT type are normalized by $(\vac,\vac)=1$.

For $c>0$ in the strongly rational holomorphic case, the two generation bounds are as follows.
\begin{itemize}
\item For strong generation, which uses strings of negative modes on the vacuum, the weights through $\max(c/8,c/4-3)$ suffice (\cref{thm:gen}).
\item For generation as a vertex algebra, the weights through $c/8$ suffice. Only the lattice VOA $V_{D_c^+}$ requires weight $c/8$ (\cref{thm:ordinarygen}). If $V_1$ is abelian and $c\ge32$, the weights through $c/8-2$ suffice (\cref{prop:near}).
\end{itemize}

Both bounds come from controlling the pairing of primary states. A preliminary estimate concerns the whole quotient by the span of $(-2)$-products. With $Y(a,z)=\sum_m a_mz^{-m-1}$ put
\[
 C_2(V)=\operatorname{span}\{a_{-2}b\mid a,b\in V\},
 \qquad R_V=V/C_2(V).
\]

\begin{theorem}\label{thm:c2}
Let $V$ be a strongly rational holomorphic VOA of central charge $c$. Then
\begin{align}
 (R_V)_n&=0\qquad(n>c/4),\label{eq:topbound}\\
 \dim R_V&\le \dim V_{\le c/4}\le \exp(\pi c/\sqrt6).\label{eq:dimbound}
\end{align}
For $c>0$ one also has $\dim R_V\le 1+\dim V_{c/4}$. The bound on the top weight of $R_V$ is attained at each positive multiple of eight.
\end{theorem}

We test a vector in $C_2(V)^\perp$ of weight $n$ at the three nonzero points of order two on the torus. At $1/2$ we can read off a single nonzero pairing, by moving one field across the invariant form. At $\tau/2$ and $(1+\tau)/2$ a trace through weights $i,j$ carries the power $q^{(i+j)/2}$ after the vacuum shift. The annihilator condition forces $i+j\ge n$. To keep this order when passing to bracket weights we modify one insertion by modular forms of weights two and four on $\Gamma_0(2)$. The valence formula then gives $n\le n/2+c/8$. This proves \eqref{eq:topbound} without any positivity assumption on the form.

The proof of \cref{thm:gen} needs the coefficients of the pairing as well. We recover the form on primary states of weight $n$ from traces with $i+j\le n/2+c/8$, with coefficients depending only on $c,n$. Liu \cite[Section 7]{Liu} uses related interpolation under additional hypotheses on modules and one-point functions. For ordinary generation the contributions with both inputs below $n$ can be retained. They detect every omitted primary state except at the boundary, where the dimension of the Lie algebra $V_1$ determines the lattice example.

\subsection{Which low products determine the algebra?}

The rank $r(V)$ is the number of isomorphism classes of simple ordinary modules. Suppose that $V$ is strongly rational, $r(V)\le r$ and $c\le C$. No holomorphicity assumption is needed here. For the bound $n_0$ of \cref{thm:barerecover} we retain only the vacuum, the grading and the maps
\[
 V_i\times V_j\longrightarrow V_{j-1},\quad
 (a,b)\longmapsto a_i b,\quad 1\le i,j\le n_0 .
\]
These data distinguish the isomorphism classes. An isomorphism of the data restricts through a possibly smaller weight $K$ to a map extending uniquely to the full VOA. The cutoffs are computable for rational $C$. The inputs here are truncations of algebras known to satisfy the stated bounds.

There are two steps. First, \cref{thm:onedegree} recovers the conformal vector, the normalized invariant form and the remaining low products except for one possible trilinear form in top weight. This step uses only self-contragredience and CFT type. Second, we recover the simple modules and the coefficients of intertwining operators. Modular inversion of the vacuum trace gives a weighted trace on the matrix blocks of all the simple modules. A nonvacuum module may contain vectors of weight zero. To isolate the vacuum in this case we first bound the length of products in a fusion category independently of weight multiplicities. Four-point functions then let us replace these products by single intertwining operators (\cref{thm:shortact,thm:vacmatrix,prop:loopdensity}).

For the trace arguments, $M^0=V,M^1,\ldots,M^{r(V)-1}$ are representatives of the simples, $h_i$ are their lowest weights, and $N_{ij}^p$ are the fusion coefficients. We put $h_{\min}=\min_i h_i$ and $c_{\rm eff}=c-24h_{\min}$. Positivity means $h_i>0$ for $i\ne0$. With $q=e^{2\pi i\tau}$ on the upper half-plane, $\chi_M=\tr_M q^{L(0)-c/24}$, and $\boldsymbol\chi_V$ retains one entry per simple module. For a simple module $M$ of lowest weight $h_M$ put $F_M(t)=\sum_{s\in\Z_{\ge0}}(\dim M_{h_M+s})e^{-ts}$ for $t>0$. The matrices $S,T$ act on the full one-point functions, with one label per simple module, even if some characters coincide. They correspond to $\sh=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and $\tht=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ in $\SL$. We use
\[
 (f|_k\gamma)(\tau)=(l\tau+d)^{-k} f(\gamma\tau)
 \quad\text{for }\gamma=\begin{pmatrix}a&b\\l&d\end{pmatrix}.
\]

\subsection{Closed orbits}

There is a geometric reason to retain the sharp generation estimates even if one is interested only in isomorphism classes. With the character fixed, they give an affine space of tensors involving only the adjoint module. The locus realized by holomorphic VOAs is closed. Each isomorphism class is itself a closed orbit in this affine space (\cref{thm:closed,cor:closedorbit}). This construction gives a second proof of the rank-one case of \compref{thm:rankintro}{3}{Theorem~I.1.1}.

\begin{theorem}\label{thm:finite}
For each central charge $c$ there are only finitely many isomorphism classes of strongly rational holomorphic VOAs of central charge $c$.
\end{theorem}

Dong and Mason \cite[Theorems 1 and 2]{DMSmall} classified these VOAs at $c=8,16$. The two at $c=16$ have the same character. At $c=24$ the uniqueness question for $V_1=0$ is addressed in \cite[Theorem 1.1]{DJJR}. Our argument uses no classification at $c=24$.

\emph{Relation to the preprint.}
This article develops Theorems~1.4--1.5, Sections~7--9 and 17--18 and the first eight results of Section~19 of the author's preprint \cite{Parent}. The bounds on product length and on the weights needed for reconstruction in \cref{sec:shortact,sec:recovertable} are smaller here. The general module-extension argument of Section~7.5 is in article~I \cite{ShenI}, from which we also use the four-point and reconstruction estimates and the comparison of fibers. A Roman prefix gives the article number in this series. The reference uses the statement and numbering of that article. In the standalone PDF the link locates the related argument in \cite{Parent}, where some bounds and hypotheses differ.

\section{Two-point functions and the \texorpdfstring{$C_2$}{C2}-algebra}\label{sec:halfperiod}

We now turn to strongly rational holomorphic VOAs. In this case we can bound the top weight of $R_V$ directly in terms of $c$. We need the bound also for limits of families of VOAs. In such a limit it will be easy to check modular identities coefficient by coefficient, whereas $C_2$-cofiniteness and rationality require proof. We therefore isolate the precise modular input.

For $a\in V_d$ put $o(a)=a_{d-1}$ and extend linearly. We use $\proj_j$ for projection onto conformal weight $j$. Use Zhu's square-bracket convention of \cite[(2.16)--(2.20)]{DLM},
\[
 Y[a,x]=Y(e^{xL(0)}a,e^x-1)=\sum_{m\in\Z}a[m]x^{-m-1},
 \quad Y[\omega-(c/24)\vac,x]=\sum_{m\in\Z}L[m]x^{-m-2}.
\]
In particular
\begin{equation}\label{eq:bracketweight}
 L[0]=L(0)+\sum_{m\ge1}\frac{(-1)^{m-1}}{m(m+1)}L(m).
\end{equation}
In the square-bracket convention $V_{[k]}$ denotes the eigenspace of $L[0]$ of eigenvalue $k$. This use of brackets is distinct from the generalized $L(0)$-weight spaces $M_{[\lambda]}$ in \compref{sec:gaps}{36}{Section~I.5.1}. For a VOA of CFT type we consider the following condition.
\begin{quote}
\textup{(M)} For every $k\ge0$ and every $a\in V_{[k]}$, the trace
$Z_V(a,\tau)=\tr_V o(a) q^{L(0)-c/24}$ converges on $\HH$ and satisfies
\begin{equation}\label{eq:scalarmod}
 Z_V(a,-1/\tau)=\tau^k Z_V(a,\tau).
\end{equation}
\end{quote}
Translation acts by $e^{-2\pi i c/24}$ by the integral grading. Under \textup{(M)} the vacuum character therefore has scalar multiplier $\rho_c$ with $\rho_c(\sh)=1$ and $\rho_c(\tht)=e^{-2\pi i c/24}$. Since $(\sh\tht)^3=\sh^2$, we get $\rho_c^3=1$ and $c\in 8\Z$ as in \compref{eq:mult}{14}{(I.2.9)}. Taking $\tau=is/(2\pi)$ in the vacuum identity gives
\[
 F_V(s)=\exp\!\left(\frac{\pi^2c}{6s}-\frac{cs}{24}\right)F_V(4\pi^2/s).
\]
As $s\downarrow0$ the factor $F_V(4\pi^2/s)$ tends to one and $F_V(s)\ge1$. Thus $c\ge0$, with $V=\C\vac$ if $c=0$.

\begin{theorem}\label{thm:converse}
A simple VOA of CFT type is strongly rational and holomorphic if and only if it satisfies \textup{(M)}.
\end{theorem}

Wang and Yang \cite[Main Theorems 1.2 and 6.22]{WY} deduce rationality for a simple $C_2$-cofinite VOA if the full vacuum trace transforms into a linear combination of full simple traces. We start with the scalar law \textup{(M)}. The main step is to deduce $C_2$-cofiniteness itself, with the weight bound \eqref{eq:topbound}. The scalar law will then determine the entire vacuum row.

The forward implication is Zhu's modular invariance theorem \cite[Theorem 5.3.2]{Zhu}, \cite[(11.5)]{DLM}. For the converse, first observe that traces of odd bracket weight vanish, by applying \eqref{eq:scalarmod} twice. For $a\in V_1$, the vector $a+\tfrac12L(1)a$ has bracket weight one by \eqref{eq:bracketweight}. Since $o(a)\vac=0$, its vanishing trace gives $L(1)a=0$ from the vacuum coefficient. Li's theorem \cite[Theorem 3.1]{LiForm} now gives a nondegenerate invariant form when $V$ is simple. We will prove $C_2$-cofiniteness before completing the argument for rationality in \cref{sec:rat}.

\subsection{The three nonzero half-periods}

The two weights in a trace control its order at a vertical half-period. The horizontal half-period will test whether the trace is nonzero. We use ordinary weights to compute the coefficients and bracket weights to transform the trace. For related interpolation at these points see \cite[Section 7, especially Lemmas 7.2--7.4]{Liu}.

Write $P_n=\{v\in V_n\mid L(m)v=0\text{ for }m>0\}$ for the space of Virasoro primary vectors. For $v\in V_r,w\in V_e$ put
\begin{equation}\label{eq:Aij}
 A_{ij}(v,w)=\tr_{V_i}\!\left(w_{e-1+j-i} v_{r-1+i-j}\right)
 \qquad(i,j\ge0)
\end{equation}
and extend bilinearly.

The first operator to act sends $V_i$ into $V_j$. The next lemma is the two-point case of Zhu's transformation law \cite[Theorem 5.3.2 and the following comment]{Zhu}, \cite[Theorem 1]{AK}. We include its derivation from \textup{(M)} to avoid any prior cofiniteness assumption and to specify the expansion at the horizontal half-period.

\begin{lemma}\label[lemma]{lem:twopoint}
Let $V$ be a VOA of CFT type satisfying \textup{(M)} and admitting a nondegenerate invariant form. Take $v,w\in V$. For $y=e^{2\pi iz}$ and $|q|<|y|<1$, the two-point trace is
\begin{align}
 H(v,w;z,\tau)
   &=\tr_V Y(w,1)Y(y^{L(0)}v,y)q^{L(0)-c/24}\notag\\
   &=q^{-c/24}\sum_{i,j\ge0} A_{ij}(v,w) q^i y^{j-i}.\label{eq:H}
\end{align}
It continues to an elliptic function of $z$ with periods $1,\tau$, holomorphic in $(z,\tau)$ away from $z\in\Z+\Z\tau$. For $v\in V_{[p]}$, $w\in V_{[s]}$ and $\gamma=\left(\begin{smallmatrix}a&b\\ l&d\end{smallmatrix}\right)\in\SL$ it satisfies
\begin{equation}\label{eq:twotrans}
 H(v,w;z/(l\tau+d),\gamma\tau)
       =\rho_c(\gamma)(l\tau+d)^{p+s}H(v,w;z,\tau).
\end{equation}
For arbitrary $v,w$ the horizontal half-period gives
\begin{equation}\label{eq:horiz}
 q^{c/24}H(v,w;1/2,\tau)=(Jv,Jw)+O(q),\qquad
 J=2^{-L(0)}e^{-L(1)/2}.
\end{equation}
In particular for $v,w\in P_n$ the constant is $4^{-n}(v,w)$.
\end{lemma}

\begin{proof}
For convergence and continuation take ordinary components $v\in V_r,w\in V_e$. Work first with formal series in $q$, retaining the common shift $q^{-c/24}$ in the notation. Put
\[
 B_m=\tr_V w_{e-1+m}v_{r-1-m}q^{L(0)-c/24},\qquad
 p(X)=\sum_{a=0}^{r+e-1}\binom{e-1+X}{a} Z_V(w_a v,\tau).
\]

The commutator formula and cyclicity between the two finite-dimensional weight spaces give
\[
 (1-q^m)B_m=p(m)\qquad(m\in\Z).
\]
Indeed the trace in reverse order is $q^m B_m$. In particular $p(0)=0$. For $m>0$, the expansions for $B_m$ and $B_{-m}$ now give
\begin{equation}\label{eq:hseries}
 H=B_0+\sum_{m>0}p(m)y^m+
          \sum_{m>0}\frac{q^m}{1-q^m}\big(p(m)y^m-p(-m)y^{-m}\big).
\end{equation}
The middle term represents the rational function $p(y\partial_y)(y/(1-y))$, whose continuation equals $-\sum_{m>0}p(-m)y^{-m}$ for $|y|>1$, since $p(0)=0$. The last sum converges normally for $|q|<|y|<|q|^{-1}$, by \textup{(M)} and polynomial growth in $m$ on compact sets.

To determine $B_0$, put $x=2\pi iz$. The expansion at $x=0$ is
\begin{equation}\label{eq:ope}
 H=\sum_{k\in\Z} Z_V(v[k]w,\tau)x^{-k-1}.
\end{equation}
At this stage the equality holds coefficientwise in $q$. Indeed, at each weight the trace is a finite sum of matrix coefficients. Commutativity continues the product to the order with $v$ on the left, and associativity at $y=1$ gives $Y(Y(y^{L(0)}v,y-1)w,1)$, whose trace is \eqref{eq:ope}. These are the genus-zero rationality and associativity identities for a VOA \cite[Chapter 3]{LL}. Taking the constant term in $x$ expresses $B_0$ as $Z_V(v[-1]w,\tau)$ minus the constant terms of the two sums in \eqref{eq:hseries}, with the middle sum continued as above. Hence $q^{c/24}B_0$ converges for $|q|<1$. Normal convergence near $y=1$ after the polar part is removed justifies the same coefficient comparison for every $k$. On the initial annulus, absolute convergence in \eqref{eq:H} follows by expanding \eqref{eq:hseries} there, using the absolute convergence of the finitely many one-point series on smaller $q$-disks.

For $1<|y|<|q|^{-1}$ the continued series in \eqref{eq:hseries} equals the original series with $y$ replaced by $qy$. This proves ellipticity and gives the stated continuation. We now use linearity to take inputs of bracket weights $p,s$. Each nonzero $v[k]w$ has bracket weight $p+s-k-1$. Comparing the Laurent coefficients in \eqref{eq:ope} under \textup{(M)} and translation proves \eqref{eq:twotrans} near zero, hence everywhere.

The term of weight zero in the trace continues to the vacuum coefficient of the iterate at $y=1$. For $v\in V_r$ and arbitrary $w$, \compref{eq:adjoint}{11}{(I.2.1)} and creation give
\begin{equation}\label{eq:oneadjoint}
 \begin{aligned}
 {}[q^0]\big(q^{c/24} H(v,w;z,\tau)\big)
    &= y^r(\vac,Y(v,y-1)w)\\
    &=\left(\frac{-y}{(y-1)^2}\right)^r
      \big(e^{L(-1)/(y-1)}e^{(y-1)L(1)}v,w\big).
 \end{aligned}
\end{equation}
The pairing uses only finitely many translates. By \eqref{eq:hseries} we may evaluate at $y=-1$ after removing the shift, also at $q=0$. Summing over $r$ gives
\[
 \big(e^{-L(-1)/2}e^{-2L(1)}4^{-L(0)}v,w\big)
 =\big(4^{-L(0)}e^{-L(1)/2}v,e^{-L(1)/2}w\big)
 =(Jv,Jw),
\]
where $[L(0),L(1)]=-L(1)$. This proves \eqref{eq:horiz}. The vacuum computation itself uses only the VOA identities and the invariant form.
\end{proof}

\subsection{The dual of the \texorpdfstring{$C_2$}{C2}-algebra}

Let $U=C_2(V)^\perp$ in $V$ for the normalized invariant form, so $U_n$ is dual to $(R_V)_n$ in each weight. The following formula is the untwisted adjoint case of the argument of \cite[(2.7)--(2.8)]{Shen}.
\begin{lemma}\label[lemma]{lem:ann}
For a VOA $V$ of CFT type with a nondegenerate invariant form,
\begin{equation}\label{eq:ann}
 U=\{x\in V\mid a_m x=0\text{ for }a\in V_d,\ m\ge2d,\ d\ge0\}.
\end{equation}
In particular $L(1)U=0$, $L(m)U=0$ for $m\ge3$, and $L(2)U\subset U$.
\end{lemma}

\begin{proof}
By translation $C_2(V)$ is spanned by $a_{-s}b$ for $s\ge2$. By \compref{eq:adjoint}{11}{(I.2.1)} the adjoint of $a_{-s}$ is
\[
 (-1)^d\sum_{i=0}^d \frac1{i!}(L(1)^ia)_{2d+s-2-i}.
\]
For $i>0$ the index is at least $2(d-i)$ and the state has lower weight. Induction on $d$ gives \eqref{eq:ann} in both directions. Translation gives $L(-1)V\subset C_2(V)$, and \eqref{eq:ann} with $a=\omega$ gives the assertion for $m\ge3$. Finally $L(-2)=\omega_{-1}$ preserves $C_2(V)$, since the latter is stable under $(-1)$-products by the commutator formula. Take adjoints to obtain the assertion for $L(2)$.
\end{proof}

\begin{proposition}\label[proposition]{prop:U}
Let $V$ be a VOA of CFT type satisfying \textup{(M)} and admitting a nondegenerate invariant form. Then $U_n=C_2(V)^\perp\cap V_n=0$ for $n>c/4$. In particular $V$ is $C_2$-cofinite.
\end{proposition}

\begin{proof}
Write $\eta(\tau)=q^{1/24}\prod_{m\ge1}(1-q^m)$ for the Dedekind eta function. Take $0\ne x\in U_n$. We will construct a modular form $f$ of weight $k=2n+c/2$ on $\Gamma_0(2)$ with
\[
 [q^0]f\ne0,\qquad f|_k\sh=O(t^n),\qquad t=q^{1/2}.
\]
Indeed the three cosets of $\Gamma_0(2)$ in $\SL$, represented on the right by $1,\sh,\sh\tht$, give the nonzero full modular form $f(f|_k\sh)(f|_k\sh\tht)$ of weight $3k$. Its order in $q$ is at least $n$ since translation replaces $t$ by $-t$. Valence then gives $n\le k/4=n/2+c/8$, as required.

First, for $a\in V_i$ and $u\in U_m$, skew symmetry and \eqref{eq:ann} give
\[
 Y(u,z)a=e^{zL(-1)}Y(a,-z)u\in z^{-2i}V[[z]] .
\]
A term of weight $j$ has power $j-i-m$. Thus
\begin{equation}\label{eq:triangular}
 \proj_j Y(u,z)V_i=0\qquad(i+j<m).
\end{equation}
In \eqref{eq:H} with $z=\tau/2$, the monomial $q^i y^{j-i}$ becomes $t^{i+j}$. An insertion of $x$ therefore gives the required order. We must keep that order when passing to bracket weights.

Put
\[
 s=\max\{j\mid L(2)^j x\ne0\},\qquad x_j=L(2)^j x,\qquad h=n-2s.
\]
Choose $w\in V_h$ with $(x_s,w)\ne0$. By \eqref{eq:bracketweight} it has a unique lift $\widehat w\in V_{[h]}$ with top component $w$, since $L[0]-h$ is triangular and invertible in weights below $h$. By \cref{lem:ann} each $x_j$ belongs to $U_{n-2j}$ and is killed by $L(1)$. Hence $Jx_j=2^{2j-n}x_j$, whereas $J\widehat w$ has top component $2^{-h}w$. The horizontal test \eqref{eq:horiz} therefore reads
\[
 (Jx_j,J\widehat w)=
 \begin{cases}
  0 & j<s,\\
  4^{-h}(x_s,w) & j=s .
 \end{cases}
\]
For $s=0$ the pair $x,\widehat w$ already gives a nonzero horizontal coefficient and $x$ has bracket weight $n$. In general the coefficient of $x_s$ must have a nonzero constant at infinity, and the coefficient of $x_j$ must make up the loss of $2j$ powers of $t$ in \eqref{eq:triangular} at the other cusp.

On $U$, \eqref{eq:bracketweight} reduces to $L[0]=L(0)-L(2)/6$. Consequently
\[
 L[0]e^{-L(2)/12}u=e^{-L(2)/12}L(0)u\qquad(u\in U)
\]
by $[L(0),L(2)]=-2L(2)$. With $E_j$ the normalized Eisenstein series, the transformation law of $E_2$ gives
\begin{equation}\label{eq:leveltwoA}
 A_2=2E_2(2\tau)-E_2(\tau)\in M_2(\Gamma_0(2)),\qquad
 A_2|_2\sh=\tfrac12 E_2(\tau/2)-E_2(\tau).
\end{equation}
Take a form $B_4$ of weight four on the same group, to be chosen below, and put
\[
 X(\tau)=\sum_{j=0}^s\frac{A_2^{s-j}B_4^j}{j!}\,e^{-L(2)/12}x_j.
\]

Each state in this sum has bracket weight $n-2j$ and scalar coefficient of modular weight $2s+2j$. Hence
\[
 f(\tau)=\eta(\tau)^c H(X(\tau),\widehat w;1/2,\tau)
\]
transforms on $\Gamma_0(2)$ with weight $n+2s+h+c/2=k$ by \eqref{eq:twotrans}. Indeed this group fixes $1/2$ modulo periods and $\eta^c$ cancels the multiplier. The transform $f|_k\sh$ uses the point $\tau/2$ and replaces $A_2,B_4$ in $X$ by $A_2|_2\sh,B_4|_4\sh$. For the two cusp expansions we collect terms by ordinary weight, using the binomial identity
\begin{equation}\label{eq:modify}
 X(\tau)=\sum_{j=0}^s\frac{A_2^{s-j}(B_4-A_2/12)^j}{j!}L(2)^j x .
\end{equation}

Write $A_2'=A_2|_2\sh=-1/2+O(t)$. After inversion we apply the same binomial identity to the transformed $A_2$ and $B_4$ separately, since $B_4-A_2/12$ mixes weights. We need $B_4|_4\sh-A_2'/12=O(t^2)$. Completing the square at $A_2'=-1/2$ gives the choice
\[
 B_4=-\frac{4A_2^2+E_4}{48},\qquad
 B_4|_4\sh-\tfrac1{12}A_2'
 =-\frac{(2A_2'+1)^2+E_4-1}{48}=O(t^2).
\]
At $\tau/2$ the coefficient of $x_j$ in the transformed insertion is therefore $O(t^{2j})$. After cancelling the character shift a trace through weights $a,b$ contributes at $t^{a+b}$, and $a+b\ge n-2j$ by \eqref{eq:triangular}. Thus $f|_k\sh=O(t^n)$. At infinity $A_2=1+O(q)$ and $B_4-A_2/12=-3/16+O(q)$. The horizontal test gives
\[
 f(\tau)=\frac{(-3/16)^s}{s!\,4^h}(x_s,w)+O(q).
\]
This verifies holomorphy at both cusps and the two required conditions.
\end{proof}

\begin{lemma}\label[lemma]{lem:tensorCtwo}
For any two VOAs $V,W$,
\[
 C_2(V\otimes W)=C_2(V)\otimes W+V\otimes C_2(W).
\]
\end{lemma}

\begin{proof}
In a $(-2)$-product the two mode indices sum to $-3$, so one is at most $-2$. Conversely, take a vacuum as one of the inputs in one factor.
\end{proof}

\begin{proof}[\hypertarget{proof-c2}{Proof} of \cref{thm:c2}]
The duality of $U_n$ and $(R_V)_n$ gives \eqref{eq:topbound}. Writing $b=c/4$, we have
\[
 \dim R_V\le \dim V_{\le b}
       \le \inf_{t>0} e^{bt} F_V(t)\le e^{\pi c/\sqrt6}
\]
by \compref{eq:thermal}{13}{(I.2.7)}.

To subtract the translates in $C_2(V)$, write $T=L(-1)$ and $E=L(1)$. We record the calculation since we will use it also on modules. Given a nonzero vector $v$ of weight $h$, let $j$ be largest with $E^jv\ne0$. Commuting $T$ to the left using $[E,T]=2L(0)$ gives
\begin{equation}\label{eq:lastlowering}
 E^j(ET)v=T E^{j+1}v+(j+1)(2h-j)E^jv=(j+1)(2h-j)E^jv .
\end{equation}
On $V_h$ with $h>0$ we have $j\le h$, so $ET$ is injective and hence invertible. In particular $T$ is injective there, and $TV\subset C_2(V)$. Subtracting the dimensions of $L(-1)V_{h}$ for $1\le h<b$ gives the additional estimate $\dim R_V\le 1+\dim V_b$ for $c>0$.

The classes of $V_{\le b}$ span $R_V$. Homogeneous lifts of algebra generators of $R_V$ strongly generate $V$ \cite[Theorem 4.11]{LiFil}. Indeed a state of weight greater than $b$ is a sum of $a_{-2}u$ with $a,u$ of smaller weights. Induction gives spanning by iterated negative products, and the cited theorem allows one to take strings of individual generators.

Finally in the holomorphic lattice VOA $V_{E_8}$ the weight-two part of $C_2$ is $L(-1)V_1$. Since $\dim V_2=4124$ and $\dim V_1=248$, we have $\dim(R_V)_2=4124-248=3876$ at $c/4=2$. Thus $\dim R_V=1+248+3876=4125=1+\dim V_2$, as also calculated in \cite[Section IV.3]{GG}. By \cref{lem:tensorCtwo}, tensor powers give equality in the top-weight bound at every positive multiple of eight.
\end{proof}

\subsection{Rationality from scalar modularity}\label{sec:rat}

\begin{proof}[Completion of the proof of \cref{thm:converse}]
We have proved self-contragredience and, by \cref{prop:U}, $C_2$-cofiniteness. To apply \cite[Main Theorem 6.22]{WY}, we compare the two conventions for inversion. The comparison will also apply to cosets.

For an ordinary module $W$ write $Z_W(v,\tau)=\tr_W o(v)q^{L(0)-c/24}$ and put $\widehat Z_W(a,\tau)=Z_W(\mathcal U(1)a,\tau)$ using the change of coordinates in \compref{sec:torusmodules}{25}{Section~I.4.2},
\[
 \mathcal U(1)=(2\pi i)^{L(0)}\exp\!\left(-\sum_{j\ge1}A_j L(j)\right),\qquad
 \exp\!\left(\sum_{j\ge1} A_j x^{j+1}\partial_x\right)x
             =\frac{\log(1+2\pi i x)}{2\pi i}.
\]
The operator $\mathcal U(1)$ takes ordinary weight $k$ onto bracket weight $k$. Indeed
\[
 \mathcal U(1)Y(\omega,x)\mathcal U(1)^{-1}
        =Y[\mathcal U(1)\omega,2\pi i x]
\]
by \cite[(1.5)]{HTor}. Here $\mathcal U(1)\omega$ is $(2\pi i)^2\omega$ plus a multiple of $\vac$, since $L(1)\omega=0$. The vacuum contributes nothing to $x^{-2}$, so comparison gives $\mathcal U(1)L(0)=L[0]\mathcal U(1)$. Thus for $a\in V_k$ and $v=\mathcal U(1)a$ the conventions of \cite[Definitions 2.27 and 2.28]{WY} give
\begin{equation}\label{eq:geomslash}
 (S \widehat Z_W)(a,\tau)=(-\tau)^{-k} Z_W(v,-1/\tau)
                  =(Z_W(v)|_k\sh^{-1})(\tau).
\end{equation}

By \textup{(M)} and the vanishing of the odd traces, $S \widehat Z_V=\widehat Z_V$ for all insertions. The cited theorem of Wang and Yang gives rationality, so $V$ is strongly rational. In our coordinates \textup{(M)} says the vacuum row of $S$ is $(1,0,\ldots,0)$, since the full simple traces are independent \cite[Theorem 8.7]{DLM}. Every entry in that row is nonzero by \cite[Theorems 3.4, 3.9 and 3.10]{DLN}. The row therefore has length one.
\end{proof}

\subsection{How many irreducible weak modules are there?}\label{sec:weak}

We give a second characterization of the VOAs of \cref{thm:finite}, this time using only modules. First consider the number of irreducible weak modules, without any rationality assumption. We allow a finite-order twist since the argument is the same once an ordinary module is available. We use the convention that the modes of an eigenvector of eigenvalue $e^{-2\pi i\alpha}$ have indices in $\alpha+\Z$. Thus in applying \cite{Shen,HS}, which use the opposite sign in the exponent, we replace the twisting automorphism there by its inverse.

We impose no grading on a weak module. If $g$ has order $m$, an admissible module is a weak module with a grading by $m^{-1}\Z_{\ge0}$ in which a mode $a_p$ shifts degree by $\wt a-p-1$. An ordinary module is a direct sum of finite-dimensional $L(0)$-eigenspaces, with weights bounded below in each coset modulo $m^{-1}\Z$. In the untwisted case take $m=1$. Regularity means that every weak untwisted module is a direct sum of irreducible ordinary modules.

\begin{theorem}\label{thm:dichotomy}
Let $V$ be a VOA. Take $g=1$, or suppose that $V$ is simple and $g$ is a finite-order automorphism for which there exists an irreducible ordinary $g$-twisted module.
\begin{enumerate}
\item If $V$ is $C_2$-cofinite, there are only finitely many irreducible weak $g$-twisted modules up to isomorphism, and all are ordinary.
\item Otherwise, for all but countably many $\lambda\in\C$ there is an irreducible weak $g$-twisted module generated by an $L(0)$-eigenvector of eigenvalue $\lambda$. As $\lambda$ varies, these modules give exactly $|\C|$ isomorphism classes, even if we count only those on which $L(0)$ is diagonalizable.
\end{enumerate}
\end{theorem}

\begin{proof}
In the cofinite case ordinariness follows from \cite[Theorem 1.2]{Shen} applied to the quotient by the annihilator, which is again $C_2$-cofinite. See also \cite[Corollary 5.7]{ABD} in the untwisted case of CFT type. Finiteness follows from \cite[Theorem 3.4 and Proposition 3.6]{DLM}.

Suppose $V$ is not $C_2$-cofinite. We first find a vector $w$ in a weak $g$-twisted module for which
\[
                         p(L(0))w\ne0\qquad(0\ne p\in\C[t]).
\]
Use $M=V$ if $g=1$. In the twisted case take $M$ to be the contragredient of the assumed irreducible ordinary module. It is irreducible ordinary for $g^{-1}$ by contragredient duality, so $M$ is not $C_2$-cofinite by \cite[Corollary 1.3]{Shen}. In either case $C_2^{g^{-1}}(M)$ is the span of $a_j u$ with $a\in V$, $u\in M$ and allowed indices $j<-1$. Its quotient has infinitely many nonzero weight spaces. Choose an algebraic linear functional $w$ on this quotient which is nonzero in infinitely many weights.

As in the proof of \cite[Theorem 2.7]{Miy}, this functional belongs to the weak module of lower-truncated functionals on $M$. For both twists this follows from \cite[Lemma 3.1]{HS}. Indeed the transpose formula for the mode of index $p$ of a state of weight $d$ involves only modes of $M$ with indices $2d-j-p-2$, $j\ge0$, all below $-1$ for $p$ sufficiently large. Since $L(0)$ acts by transposition, the infinite support gives the required property.

We now apply the construction in the proof of \cite[Lemma 6.6]{Shen}, retaining the exceptional set of eigenvalues. Compare also the argument in \cite[Corollary 15.5]{DJJR}. For each degree $d\in(\ord g)^{-1}\Z$ let $P_d$ be the span of all words of modes of total degree $d$ applied to $w$, including $w$ at degree zero. Form the \emph{external} direct sum $P=\bigoplus_d P_d$ with modes shifting the degree as prescribed. It is a weak module by homogeneity of the identities in modes. It is generated by the copy of $w$ in degree zero and has countable dimension. The operator $D=L(0)-d$ on $P_d$ commutes with the modes.

For each $\lambda$ with $P=(D-\lambda)P$, choose $w_\lambda\in P$ with $(D-\lambda)w_\lambda=w$. All these vectors are linearly independent. In fact a finite dependence $\sum_i a_i w_{\lambda_i}=0$ with distinct parameters, multiplied by $\prod_i(D-\lambda_i)$, gives
\[
             \sum_i a_i\prod_{j\ne i}(D-\lambda_j)w=0 .
\]
Since $D=L(0)$ in degree zero, the polynomial vanishes identically. Evaluating at each $\lambda_i$ proves independence. Thus only countably many parameters are excluded. For every other parameter take an irreducible quotient of the nonzero cyclic module $P/(D-\lambda)P$. Such a quotient exists by maximality, since all proper submodules omit the generator. The surviving generator is an eigenvector of weight $\lambda$, so words on it are eigenvectors as well.

Each such module has weights in one translate of $(\ord g)^{-1}\Z$. Each class therefore accounts for only countably many values of $\lambda$, so the construction gives at least $|\C|$ distinct classes. There are at most $|\C|$ since any irreducible weak module is cyclic and its action in a countable basis is specified by countably many complex coefficients.
\end{proof}

In particular $C_2$-cofiniteness is equivalent to having at most countably many isomorphism classes of irreducible weak modules, even if we count only those with diagonalizable $L(0)$. The grading here need not have a lower bound or finite multiplicities. The implication to cofiniteness in \cite[Theorem 2.7]{Miy} assumes the generalized eigenspace decomposition for \emph{all} weak modules of a nonnegatively graded VOA.

\subsection{Recognizing holomorphic VOAs}

In using the extension criterion of \compref{prop:vacext}{55}{Proposition~I.7.3} we write $T_M=L_M(-1)$ and $Y^{\rm op}(u,z)a=e^{zT_M}Y_M(a,-z)u$ for $u\in M$ and $a\in V$. We put $K(M)=\{u\in M\mid u^{\rm op}_0V=0\}$, where $u^{\rm op}_0a=\Res_zY^{\rm op}(u,z)a$. A vector of $\ker T_M$ is the image of the vacuum under a module homomorphism by \compref{eq:vactrans}{55}{(I.7.1)}.

\begin{theorem}\label{thm:only}
For a VOA $V$ of CFT type the following conditions are equivalent.
\begin{enumerate}
\item $V$ is strongly rational and holomorphic.
\item $V$ is the only irreducible weak $V$-module up to isomorphism.
\item $V$ is $C_2$-cofinite and is the only irreducible ordinary $V$-module up to isomorphism.
\item $V$ is simple and satisfies \textup{(M)}.
\end{enumerate}
\end{theorem}

\begin{proof}
The equivalence of (1) and (4) is \cref{thm:converse}. Regularity \cite[Theorem 4.5]{ABD} gives (1) $\Rightarrow$ (2), and \cref{thm:dichotomy} gives (2) $\Rightarrow$ (3). Under (3), $V$ is simple and its contragredient is irreducible ordinary, hence isomorphic to $V$. It has a nondegenerate invariant form. By \compref{prop:vacext}{55}{Proposition~I.7.3} the weak self-extension group is $(K(V)\cap V_1)/TV_0$. This vanishes by skew symmetry and \compref{lem:injectzero}{56}{Lemma~I.7.4}, since $u^{\rm op}_0=u_0$ on the adjoint module. By \compref{thm:twbottom}{38}{Theorem~I.5.4} with $g=1$, each cyclic weak module has finite length. Its simple factors are ordinary by \cref{thm:dichotomy}, hence all isomorphic to $V$. Induction on length gives complete reducibility. Since every weak module is the sum of its cyclic submodules, this proves (1).
\end{proof}

There is also a way to obtain (4) $\Rightarrow$ (3) directly from McRae's results. After \cref{prop:U} we have a strongly finite VOA with $S\widehat Z_V=\widehat Z_V$ by \eqref{eq:geomslash}. All grading-restricted generalized modules are rigid by \cite[Corollary 5.10]{McR}. For each simple $W$, apply \cite[Theorem 5.2, (5.5)]{McR} to this one-term expansion. The open Hopf link $h_{W,V}$ acts on $V$ by a scalar, so $S \widehat Z_W$ is a multiple of $\widehat Z_V$. Inverting and using \cite[Theorem 8.7]{DLM} gives $W\simeq V$. Thus the proof via (3) also gives \cref{thm:converse} independently of \cite{WY}.

The argument for (3) $\Rightarrow$ (1) applies at all central charges and allows arbitrary $V_1$. At $c=24$ with $V_1=0$, Dong, Jiang, Jing and Ren give a regularity argument in \cite[Corollary 15.5]{DJJR} and also deduce CFT type there. Our statement assumes CFT type throughout. Thus for VOAs of CFT type satisfying (2), the holomorphic conclusions of \compref{prop:poschars}{14}{Proposition~I.2.6}, \cref{thm:c2}, and \cref{thm:finite} hold without separate cofiniteness or semisimplicity hypotheses.

\begin{corollary}\label[corollary]{cor:onekernel}
Let $V$ be simple, self-contragredient, $C_2$-cofinite and of CFT type. Then $V$ is rational if and only if
\begin{equation}\label{eq:onekernel}
       \{u\in M_1\mid u^{\rm op}_0 V=0\}=T_M M_0
\end{equation}
for each irreducible ordinary module $M\not\simeq V$. In particular, $V$ is rational if no such module contains a vector of weight one.
\end{corollary}

\begin{proof}
Necessity follows from regularity and \compref{prop:vacext}{55}{Proposition~I.7.3}. Conversely \eqref{eq:onekernel} holds also for $M=V$ by \compref{lem:injectzero}{56}{Lemma~I.7.4}. In the finite abelian category of grading-restricted generalized modules, \compref{prop:vacext}{55}{Proposition~I.7.3} gives $\operatorname{Ext}^1(V,M)=0$ for all simples $M$. Induction on length shows that $V$ is projective.

By \cite[Theorem 4.5]{McRP} this category is rigid. Tensoring is exact by adjunction, so for each $X$ the functor
\[
              \operatorname{Hom}(X,-)\simeq
              \operatorname{Hom}(V,-\boxtimes X^*)
\]
is exact. Thus every object is projective. Semisimplicity extends to weak modules by taking cyclic submodules as above.
\end{proof}

Here rigidity can also be deduced from projectivity of $V$ using Etingof and Penneys \cite[Theorem 1.1]{EP}. It suffices to treat indecomposable $X\ne0$, since each object has finite length and finite direct sums of rigid objects are rigid. The nonzero evaluation $X'\boxtimes X\to V$ splits by projectivity \cite[Sections 2.3 and 3]{McR}. For fixed $X$, let $b$ bound the lengths of $X\boxtimes S$ for simple $S$. By right exactness, $X^{\boxtimes n}$ has length at most $b^n$ and hence endomorphism algebra of dimension at most $b^{2n}$, by induction on length in each variable. This is less than $n!$ for large $n$, giving the second hypothesis of the cited theorem.

For this test it suffices to use any set of vertex algebra generators in place of $V$ in \eqref{eq:onekernel}. Indeed $u^{\rm op}_0$ is a derivation into $M$ by the commutator formula in the split extension. A finite set exists by $C_2$-cofiniteness. Thus the test uses only finitely many linear maps once the simple modules are available.

\section{Generators in low weights}\label{sec:gen}

For strongly rational holomorphic VOAs the top weight of $R_V$ is at most $c/4$. For $c>0$ its algebra generators can be taken in strictly smaller weights. We obtain a bound for strong generation, retaining explicit expressions for the primary pairings for use in \cref{sec:moduli}. We then prove a sharp bound for generation as a vertex algebra by using the full two-point function in \cref{thm:ordinarygen}.

\begin{theorem}\label{thm:gen}
Let $V$ be a strongly rational holomorphic VOA of positive central charge $c$. Set
\begin{equation}\label{eq:gen}
 g=\begin{cases}
       c/8 & c=8,16,24,\\
       c/4-3 & c\ge32 .
    \end{cases}
\end{equation}
Then $V_{\le g}$ strongly generates $V$. If $c\ge32$ and $V_1=0$, one can replace $g$ by $c/4-4$.
\end{theorem}

Here strong generation means spanning by strings of negative modes of the generators applied to $\vac$. Generation as a vertex algebra allows modes of arbitrary index. In particular $V_2$ can generate without strongly generating, as in \cref{cor:two}.

\subsection{The form on primary vectors}

We record the Virasoro decomposition in a form that will also give projections independent of the VOA. For a partition $\alpha=(a_1,\ldots,a_s)$ with $a_1\ge\cdots\ge a_s\ge1$, put $D_\alpha=L(-a_1)\cdots L(-a_s)$ and $|\alpha|=\sum a_i$. Write $\mathcal I_h(m)$ for the partitions of $m$, omitting parts equal to one when $h=0$. The empty partition gives the identity.

\begin{lemma}\label[lemma]{lem:vir}
Let $V$ be a VOA of CFT type with a nondegenerate invariant form and integral central charge $c\ge2$. The form on each $P_k$ is nondegenerate and
\begin{equation}\label{eq:virsum}
 V_k=\bigoplus_{0\le h\le k}\ \bigoplus_{\alpha\in\mathcal I_h(k-h)} D_\alpha P_h.
\end{equation}
Summands with different $h$ are mutually orthogonal. The orthogonal projection $\Pi_k:V_k\to P_k$ is a linear combination of products of Virasoro operators depending only on $c,k$. In particular the dimensions of the $P_k$ are determined by the character.
\end{lemma}

\begin{proof}
For $u,v\in P_h$ the relations give
\[
 (D_\alpha u,D_\beta v)=G_{h,m}(\alpha,\beta)(u,v),
 \qquad \alpha,\beta\in\mathcal I_h(m),
\]
with a matrix determined by $c,h,m$. We recall a direct verification of its invertibility in the range used here. In the rank-$c$ Heisenberg Fock space take a real momentum $\mu$ with $\mu\cdot\mu=2h$. Write $x_j$ for the $c$ creation variables of frequency $j>0$. Positive modes act by $j\partial_{x_j}$ and the usual free boson Virasoro operators are
\[
 L(-a)=\mu\cdot x_a+\frac12\sum_{j=1}^{a-1}x_j\cdot x_{a-j}
             +\sum_{j>0} j x_{a+j}\cdot\partial_{x_j}\qquad(a\ge1).
\]
The constant vector has highest weight $h$, and $L(a)$ is adjoint to $L(-a)$ for the positive definite real oscillator form (see \cite[Chapter 6]{LL} for the Heisenberg construction).
The leading terms by total polynomial degree of $D_\alpha 1$ are the corresponding monomials in
\[
 \mu\cdot x_1\quad(h>0),\qquad
 Q_a=\tfrac12\sum_{j=1}^{a-1}x_j\cdot x_{a-j}\quad(a\ge2).
\]
Here $L(-1)$ acts first whenever it occurs. These polynomials are algebraically independent. For $h>0$, the gradients of $\mu\cdot x_1$ and $Q_2$ are independent at $x_1$ not parallel to $\mu$. For $h=0$ choose $x_1\ne0$. For $a\ge3$ the new variable $x_{a-1}$ enters $Q_a$ with nonzero gradient $x_1$ and occurs in none of the earlier polynomials. Thus the leading monomials of a given degree are linearly independent, and descending in degree proves independence of the $D_\alpha 1$. Their real Gram matrix is $G_{h,m}$, proving invertibility.

Now proceed by induction on $k$ starting with $P_0=V_0$. For different $h$ the indicated descendants are orthogonal, by moving positive modes to the right and using primarity. The summands with $h<k$ are independent and have nondegenerate sum by the matrices just considered and induction. They span $\sum_{a=1}^k L(-a)V_{k-a}$ by the Virasoro relations and $L(-1)\vac=0$. The orthogonal complement is exactly $P_k$. Its projection is
\begin{equation}\label{eq:projection}
 \Pi_k=1-\sum_{h<k}\ \sum_{\alpha,\beta\in\mathcal I_h(k-h)}
 (G_{h,k-h}^{-1})_{\alpha\beta}D_\alpha \Pi_h D_\beta^* .
\end{equation}
Indeed, pairing the sum with any $D_\gamma v$ for $v\in P_h$ cancels the Gram matrix of that block. This also gives the required recursion starting with $\Pi_0=1$.
\end{proof}

\subsection{Recovering the primary pairing}

The bound in \cref{prop:U} used only the order at a cusp. We now keep the individual coefficients. This gives a universal formula for the form on $P_n$ in terms of \eqref{eq:Aij} and makes it possible to remove the terms involving the vacuum.

\begin{proposition}\label[proposition]{prop:metric}
Fix $c\in 8\Z_{\ge0}$ and an integer $n\ge1$. There are rational constants $\lambda^{c,n}_{ij}$, computable from $c,n$ and depending on $i,j$ only through $i+j$, such that
\begin{equation}\label{eq:metric}
 (v,w)=\sum_{\substack{i,j\ge0\\ i+j\le n/2+c/8}}
          \lambda^{c,n}_{ij} A_{ij}(v,w)
\end{equation}
for all $v,w\in P_n$ whenever $V$ is a VOA of CFT type of central charge $c$ satisfying \textup{(M)} and admitting a nondegenerate invariant form.
\end{proposition}

\begin{proof}
Let $k=2n+c/2$ and $D=\lfloor k/4\rfloor$. Multiply $H$ by $\eta^c$ to cancel its multiplier and specialize $z$ to
\[
 \tfrac12,\qquad \tfrac{\tau}{2},\qquad \tfrac{\tau+1}{2},
\]
respectively. The three functions are permuted transitively by the weight-$k$ slash action of $\SL$, by \eqref{eq:twotrans} and ellipticity. The first, denoted by $f$, is invariant under $\Gamma_0(2)$, the stabilizer of the horizontal half-period. The other two are $f|_k\sh$ and $f|_k\sh\tht$. Their expansions are
\[
 \prod_{l\ge1}(1-q^l)^c
       \sum_{i,j\ge0}(\pm1)^{j-i} A_{ij}(v,w)q^{(i+j)/2}
\]
by \eqref{eq:H}. All three are holomorphic at infinity, so $f\in M_k(\Gamma_0(2))$. Its constant term is $4^{-n}(v,w)$ by \eqref{eq:horiz}.

We use a basis triangular at the second cusp. For a nonzero $g\in M_k(\Gamma_0(2))$ the product $g(g|_k\sh)(g|_k\sh\tht)$ has level one and weight $3k$, as in \cref{prop:U}. Valence bounds its order at infinity by $k/4$. In particular the first $D+1$ coefficients at infinity determine the form, so the dimension is at most $D+1$.

Using $A_2$ from \eqref{eq:leveltwoA} put
\[
 C_4=(4A_2^2-E_4)/3,\qquad
 W_{k,j}=A_2^{k/2-2j} C_4^j \quad(0\le j\le D).
\]
Then $A_2=1+24q+\cdots$, $C_4=1-16q+\cdots$, and $C_4|_4\sh=16t+O(t^2)$ for $t=q^{1/2}$. In particular
\begin{equation}\label{eq:cuspstairs}
 \begin{aligned}
 W_{k,j}|_k\sh&=(-1/2)^{k/2-2j}16^j t^j+O(t^{j+1}),\\
 W_{k,j}&=1+(12k-64j)q+O(q^2).
 \end{aligned}
\end{equation}
The distinct orders in $t$ prove that these $D+1$ forms are a basis. The first line recovers the coordinates of $f$ in this basis successively from $[t^j](f|_k\sh)$ for $0\le j\le D$. The second line gives the constant term of $f$ by adding the coordinates. All series used have rational coefficients. Multiplying the resulting constant by $4^n$ gives \eqref{eq:metric}, since $k/4=n/2+c/8$.
\end{proof}

\begin{example}\label[example]{ex:trace}
Take a strongly rational holomorphic VOA of charge $24$ with $V_1=0$, and let $v,w\in P_2$. For $n=2$ the calculation in \cref{prop:metric} gives $D=4$ and
\[
 \lambda_{ij}^{24,2}=
 \begin{cases}
 -15/256 & i+j=2,\\
 -1/512 & i+j=3,\\
 1/4096 & i+j=4.
 \end{cases}
\]
For example these numbers can be obtained by expanding the five basis elements $W_{16,j}$ after $\sh$ through $q^2$. The terms with $i+j<2$ vanish. By \eqref{eq:oneadjoint} and cyclicity, $A_{0j}=A_{j0}=\binom{j+1}{3}(v,w)$ for $j\ge2$. Thus
\[
 (v,w)=\left(-\frac{30}{256}-\frac{8}{512}+\frac{20}{4096}\right)(v,w)
               +\frac1{4096}\tr_{V_2}(w_1 v_1).
\]
Thus $\tr_{V_2}(w_1v_1)=4620(v,w)$. The inputs are primary, and the trace is over all of $V_2$. This recovers the corresponding term in Norton's trace formula for the moonshine module \cite[Corollary 4.1]{Matsuo}. See also \cite[(3.8)--(3.9)]{DMSmall}.
\end{example}

\subsection{Removing the vacuum terms}

For a finite-dimensional space with nondegenerate symmetric form we write its inverse form as a tensor $\sum e\otimes e^\vee$ using any basis and its dual. Denote the tensors for $V_k$ and $P_k$ by $\Omega_k$ and $\Omega_k^P$, respectively. A sum indexed by $\Omega_k$ runs over such pairs. In particular
\[
 x=\sum_{\Omega_k}(x,e)e^\vee \qquad(x\in V_k).
\]

For homogeneous $a\in V_i,t\in V_j$ put
\begin{equation}\label{eq:Bstate}
 B_n(a,t)=(-1)^i\,\proj_n Y(e^{-L(1)}a,-1)e^{L(1)}t \ \in V_n ,
\end{equation}
where $\proj_n$ takes weight $n$. The notation for substitution in this formula always means projection to the indicated weight, so it uses only finitely many modes. Skew symmetry and \compref{eq:adjoint}{11}{(I.2.1)} give
\begin{align}
 (t,v_{n+i-j-1}a)
  &=(t,Y(v,1)a)=(e^{L(1)}t,Y(a,-1)v)\notag\\
  &=(B_n(a,t),v) \qquad(v\in V_n).\label{eq:transpose}
\end{align}
With the same convention, $Y(v,1)$ is used only between fixed weights.

For $v,w\in P_n$ the adjoint formula and cyclicity give $A_{ij}(v,w)=A_{ji}(v,w)$, and expanding the trace using \eqref{eq:transpose} gives
\begin{equation}\label{eq:tracerep}
 A_{ij}(v,w)=\sum_{\Omega_i,\Omega_j}
      (B_n(a,t^\vee),v)(B_n(t,a^\vee),w),
\end{equation}
where $a\otimes a^\vee$ and $t\otimes t^\vee$ run through $\Omega_i$ and $\Omega_j$. For $i,j>0$ and $i+j\le n$, the two $B_n$ in this formula involve only negative products of states of positive weights less than $n$, since $L(1)V_1=0$.

\begin{lemma}\label[lemma]{lem:lowmetric}
Let $V$ be strongly rational and holomorphic of positive charge $c$, and put $b=c/4$. For $n\ge 2$ with $n\ge b-1$, the form on $P_n$ is a linear combination of the $A_{ij}$ with $i,j\ge1$ and $i+j\le n$. The coefficients are rational and computable from $c,n$.
\end{lemma}

\begin{proof}
The vacuum computation of \cref{lem:twopoint} gives
\begin{equation}\label{eq:vaclegs}
 A_{0j}=0\quad(j<n),\qquad
 A_{0j}=(-1)^n\binom{j+n-1}{2n-1}(\ ,\ )\quad(j\ge n)
\end{equation}
on $P_n$. If $n>b$, this removes all vacuum terms in \eqref{eq:metric}. For $n=b,b-1$ we have $D=\lfloor n/2+c/8\rfloor=n$, so it suffices to show that
$2(-1)^n\lambda_{0n}^{c,n}\ne1$.

Only $W_{k,n}$ in \eqref{eq:cuspstairs} is needed for the contribution of $[t^n]$ to the horizontal constant. Here $k=2n+c/2$, and the Euler product has constant one. Hence
\[
 \lambda_{0n}^{c,n}=\frac{4^n}{(-1/2)^{k/2-2n}16^n}
 =\begin{cases}
   4^{-n} & n=b,\\
   -2\cdot 4^{-n} & n=b-1 .
 \end{cases}
\]
The required inequality holds for $n\ge2$. Dividing by $1-2(-1)^n\lambda_{0n}^{c,n}$ proves the lemma.
\end{proof}

\subsection{The coefficient of \texorpdfstring{$q$}{q} at the other cusp}

There is one more unknown in the next two cases. Suppose $k=4n+4$ or $4n+6$. If $F\in M_k(\Gamma_0(2))$ has constant $X$ and $F|_k\sh=Yt^n+O(t^{n+1})$, then only $W_{k,n}$ and $W_{k,n+1}$ occur. By \eqref{eq:cuspstairs} the first has coefficient $B=Y/((-1/2)^{k/2-2n}16^n)$ and the second has coefficient $X-B$. Thus
\begin{equation}\label{eq:twocoeff}
                   [q]F=(12k-64(n+1))X+64B .
\end{equation}
We will use this calculation modulo the trace terms already available from lower weights. It works in any finite-dimensional coefficient space.

\begin{lemma}\label[lemma]{lem:evenmetric}
Let $V$ be strongly rational and holomorphic of charge $c=4n+8$, with $n\ge4$ even. Write $I_n$ for the form on $P_n$ and $\mathcal L_n$ for the span of the $A_{ij}$ with $i,j\ge1$ and $i+j\le n$. Then
\begin{equation}\label{eq:dyadic}
 \left(\dim V_1-12n+8-\frac{512(4n^2-n+1)}{4^n}\right)I_n\in\mathcal L_n .
\end{equation}
The coefficients expressing this form in $\mathcal L_n$ are rational and computable from $n$.
\end{lemma}

\begin{proof}
All functions in the proof take values in bilinear forms on $P_n$. In congruences we work modulo $\mathcal L_n$. Put $\partial=y\partial_y$ and consider the two forms
\[
 F_j(\tau)=4^n\eta(\tau)^c
          \big(\partial^j H\big)(1/2,\tau),\qquad j=0,2 .
\]
The half-period here is the additive coordinate $z=1/2$, so $y=-1$. These have weights $4n+4+j$ on $\Gamma_0(2)$ by \eqref{eq:twotrans}. By the vacuum formula of \cref{lem:twopoint}, their constant terms are $I_n,-nI_n/2$. At the other cusp, in $t=q^{1/2}$, their expansions are
\[
 F_j|_{4n+4+j}\sh
       \equiv 2\cdot4^n n^j I_n t^n+O(t^{n+1})
\]
by \eqref{eq:vaclegs}. Indeed every trace term $A_{ab}$ with $a,b>0$ and $a+b\le n$ vanishes modulo $\mathcal L_n$. The two remaining pairs $(0,n)$ and $(n,0)$ have the same multiplier $n^j$ under the even derivatives used here.

The two values of $B$ in \eqref{eq:twocoeff} are $\alpha I_n,\beta I_n$ with $\alpha=8/4^n$ and $\beta=-16n^2/4^n$. Consequently
\begin{align}
 [q]F_0 &\equiv (-16n-16+64\alpha) I_n,\notag\\
 [q]F_2 &\equiv \big((-n/2)(-16n+8)+64\beta\big) I_n .\label{eq:qfirst}
\end{align}

To read off the character coefficient, let
\[
              P(y)=y^{-n}(1-y)^{2n}[q]\big(\eta^c H\big).
\]
This is a symmetric Laurent polynomial in $y,y^{-1}$. Indeed each fixed $q$-coefficient is rational with no poles on $\C^\times$ except possibly at $1$, of order at most $2n$, and invariance under $y\mapsto y^{-1}$ follows from \eqref{eq:twotrans} with $-\id$. At zero the coefficient before multiplication is
\[
 \sum_{j\ge0} A_{1j} y^{j-1}-c\sum_{j\ge0} A_{0j}y^j
                          \equiv O(y^{n-1}).
\]
Thus $P(y)\equiv P_0+P_1(y+y^{-1})$, so
\[
 P(1)\equiv P(-1)-2(\partial^2 P)(-1)
       =(1-n)[q]F_0-2[q]F_2 .
\]
For the last equality, $y^{-n}(1-y)^{2n}$ has value $4^n$, first derivative zero and second derivative $(n/2)4^n$ at $-1$ with respect to $\partial$. At $1$, the leading pole in \eqref{eq:ope} gives $P(1)=(\dim V_1-c)I_n$. Substitution of \eqref{eq:qfirst} now gives \eqref{eq:dyadic}.

To recover the coefficients in $\mathcal L_n$, first subtract the terms $W_{k,j}$ for $j<n$ by the triangular rule \eqref{eq:cuspstairs}, then use \eqref{eq:twocoeff} on the remainder. In $P$ the coefficients below power $-1$ are explicit linear combinations of the $A_{1j}$ and determine those above power one by symmetry. This gives a rational calculation throughout.
\end{proof}

\begin{lemma}\label[lemma]{lem:oddmetric}
Let $V$ be strongly rational and holomorphic with $V_1=0$ and $c=4n+12$, where $n\ge5$ is odd. Then $I_n\in\mathcal L_n$ in the notation of \cref{lem:evenmetric}, with rational coefficients computable from $n$.
\end{lemma}

\begin{proof}
Here $F_0=4^n\eta^c H(1/2,\tau)$ has weight $4n+6$ and constant $I_n$. At the other cusp it starts modulo $\mathcal L_n$ with $-2\cdot4^n I_n t^n$ by \eqref{eq:vaclegs}. Thus $B=(16/4^n)I_n$ in \eqref{eq:twocoeff} and
\[
                   [q]F_0\equiv(-16n+8+1024/4^n)I_n.
\]

On the other hand, $V_1=0$ gives $[q]F_0=-cI_n$ directly from the trace. Thus $(12n-20-1024/4^n)I_n\equiv0$. The scalar is positive, and the coefficients are computed by the same linear system as before.
\end{proof}

\subsection{The weight bounds for generators}

\begin{proposition}\label[proposition]{prop:recurrence}
For a strongly rational holomorphic VOA of positive charge $c$, take $g=\max(c/8,c/4-3)$, or $g=c/4-4$ if $c\ge32$ and $V_1=0$. For every $n>g$ the form on $P_n$ admits an expression
\begin{equation}\label{eq:pairrec}
 (v,w)=\sum_\nu r_\nu(U_\nu,v)(W_\nu,w)\qquad(v,w\in P_n)
\end{equation}
with the following properties.
\begin{enumerate}
\item The index $\nu$ runs over finitely many choices of operations and over pairs of summands of two inverse forms $\Omega_i,\Omega_j$ with $1\le i,j<n$ and $i+j\le n$. From one entry of each form we obtain $U_\nu$, and from the other entries $W_\nu$, by applying powers of $L(1),L(-1)$ and taking one negative product. The product inputs have positive weights less than $n$. The intermediate weights do not exceed $n$.
\item The coefficients $r_\nu\in\Q$ and the operations are computable from $n,c,\dim V_1$, independently of the VOA and the bases in the inverse forms.
\end{enumerate}
\end{proposition}

\begin{proof}
For $n\ge c/4-1$, use \cref{lem:lowmetric} and \eqref{eq:tracerep}. For $n=c/4-3$ with $c\ge32$ and $V_1=0$ use \cref{lem:oddmetric}. In the remaining case $n=c/4-2\ge4$ apply \cref{lem:evenmetric}. For $n\ge6$ the scalar in \eqref{eq:dyadic} is nonzero since $4n^2-n+1$ is odd and $4^n>512$.

For $n=4$ we have $c=24$, and vanishing of that scalar would give $\dim V_1=162$. Then $V_1$ would be semisimple, and for each simple factor the ratio of dual Coxeter number to level would be $(162-24)/24=23/4$ by \cite[Theorem 3, Corollary 2.3 and (3.5)--(3.6)]{DMSmall}. Each level is a positive integer by \cite[Theorem 3.1]{DMInt}. This would force a dual Coxeter number divisible by $23$, whereas all simple Lie algebras of dimension at most $162$ have dual Coxeter number at most $18$, by the classification. Thus the scalar is nonzero.
\end{proof}

\begin{proof}[Proof of \cref{thm:gen}]
Write $V_+=\bigoplus_{i>0}V_i$. A vector of weight $n>2$ orthogonal to
\[
 C_2(V)+\operatorname{span}\{a_{-1}u\mid a,u\in V_+\}
\]
is primary by \cref{lem:ann}, since also $L(-2)V_{n-2}=\omega_{-1}V_{n-2}$ is in this subspace. If $n>g$, all the $U_\nu$ in \eqref{eq:pairrec} lie in that subspace. Thus the vector vanishes by nondegeneracy on $P_n$. This shows that the commutative algebra $R_V$ is generated by the images of $V_{\le g}$ for $c\ge16$. It gives strong generation by \cite[Theorem 4.11]{LiFil}. At $c=8$ the VOA is the $E_8$ lattice VOA by \cite[Theorem 1]{DMSmall}, strongly generated in weight one as an affine VOA.
\end{proof}

\subsection{A coefficient bound for Jacobi forms}

For strong generation we used the triangular region $i,j>0$, $i+j\le n$ in the traces $A_{ij}$. For generation as a vertex algebra the two inputs may have \emph{any} weights below $n$, since the product may use any mode. To exploit the whole square $i,j<n$ we keep the elliptic variable. After clearing poles, missing the products from this square imposes the vanishing conditions \eqref{eq:gap} below. First we determine which Jacobi forms can satisfy them.

For a positive multiple $l$ of eight put
\[
 D_l=\{x\in\Z^l\mid \textstyle\sum x_i\in2\Z\},\qquad
 s_l=(1/2,\ldots,1/2),\qquad D_l^+=D_l\cup(s_l+D_l).
\]
This is an even unimodular overlattice of the root lattice $D_l$. For $n\ge1$ define
\begin{equation}\label{eq:spinortheta}
 \Theta_n(z,\tau)=\sum_{x\in D_{8n}^+}q^{(x,x)/2}y^{(x,s_{8n})},
                  \qquad y=e^{2\pi iz}.
\end{equation}
It is a Jacobi form of weight $4n$ and index $n$, by the lattice theta transformation.

\begin{lemma}\label[lemma]{lem:thetagap}
Let $\Phi(z,\tau)=\sum_{a\ge0,\,b\in\Z} c(a,b)q^a y^b$ be a nonzero weak Jacobi form for the full Jacobi group with trivial character, of even weight $k$ and index $n\in\Z_{>0}$. Suppose
\begin{equation}\label{eq:gap}
                   c(a,-r)=0\qquad(0\le a<r\le n).
\end{equation}
Then $k\ge4n$. At weight $4n$ the form is $c(0,0)\Theta_n$. More generally, write $\mathbf h$ and $\mathbf f$ for the vectors of even theta coefficients of $\Phi$ and $\Theta_n$, respectively. Then there is a unique expansion
\begin{equation}\label{eq:gapbasis}
          \mathbf h=\sum_{j=0}^n g_j\mathcal D^j\mathbf f,
        \qquad g_j\in M_{k-4n-2j}(\SL),
\end{equation}
where $\mathcal D$ is the modular derivative, starting in weight $4n-1/2$. Conversely all such choices give forms satisfying \eqref{eq:gap}.
\end{lemma}

\begin{proof}
For $r$ modulo $2n$ put
\[
 \theta_r(z,\tau)=\sum_{j\equiv r\ (2n)}q^{j^2/(4n)}y^j,\qquad
 \Phi=\sum_{r\bmod 2n} h_r(\tau)\theta_r(z,\tau).
\]
The elliptic law gives this expansion with $h_r=q^{-r^2/(4n)}[y^r]\Phi$ and $h_{-r}=h_r$ by evenness. Use $\mathbf h=(h_r)_{0\le r\le n}$, and define $f_r,\mathbf f$ in the same way. These column vectors transform in weights $k-1/2,4n-1/2$ with the same matrices, by the theta transformation \cite{EZ}. The gap condition is exactly
\[
       \ord_q h_r\ge b_r:=r-\frac{r^2}{4n}
                          \qquad(0\le r\le n).
\]
We will use that $\mathbf f$ attains all these orders simultaneously. For $x\in D_{8n}$ one has $(x,x)/2\ge|(x,s_{8n})|$ since $x_i^2\ge |x_i|$ in each coordinate. On the other coset $(x,x)/2\ge n$. The vector with $2r$ entries one and all others zero gives a positive contribution for $a=b=r$. This proves $\ord_q f_r=b_r$.

Write $\mathcal D_w=q\,d/dq-wE_2/12$, increasing $w$ by two after each application. The columns $\mathcal D^j\mathbf f$ transform by the same matrices with weights $4n-1/2+2j$. Their determinant $W$ for $0\le j\le n$ is nonzero and has order $\sum_r b_r$, since the leading determinant is the product of the leading coefficients times the Vandermonde in the strictly increasing $b_r$. Its weight is
\[
       (n+1)(5n-1/2)=12\sum_{r=0}^n b_r .
\]
A positive power of $W$ is an ordinary modular form of level one. Indeed the determinant multipliers on the two generators are roots of unity, by the Fourier and diagonal matrices for the theta series. The valence formula gives no zeros on $\HH$.

Cramer's rule now gives \eqref{eq:gapbasis}. The coefficient $g_j$ has the stated transformation law because the determinant multipliers cancel. It is holomorphic on $\HH$ by nonvanishing of $W$, and also at infinity since the $r$th entry of the replacement column has order at least $b_r$. Conversely the resulting theta vector has these order bounds and the requisite transformation law, so the corresponding sum against the $\theta_r$ is a weak Jacobi form with the gap. This proves the expansion. The weight bound and equality statement follow since negative weights give no holomorphic forms and $f_0$ has constant term one.
\end{proof}

\subsection{What the square of lower weights determines}

We compute once the three cases needed below. The first gives the generating bound, the second detects equality, and the third computes the action of the current Casimir.

\begin{lemma}\label[lemma]{lem:squareforms}
Let $V$ be strongly rational and holomorphic of positive charge $c$, put $d=\dim V_1$ and take $n\ge3$. Write $I_n$ for the form on $P_n$ and work modulo
\begin{equation}\label{eq:squaregap}
                  \mathcal T_n=\operatorname{span}\{A_{ij}:1\le i,j<n\}.
\end{equation}
Then
\begin{equation}\label{eq:squarethree}
 \begin{array}{ll}
 c<8n & I_n\equiv0,\\[2pt]
 c=8n & (d-c(2c-1))I_n\equiv0,\\[2pt]
 c=8(n+1) &\displaystyle (-1)^n A_{1n}\equiv
       \frac{(n-1)d+64n^2-252n+248}{2(2n-1)} I_n .
 \end{array}
\end{equation}
In each line the coefficients expressing the difference in $\mathcal T_n$ can be computed over $\Q$ from $c,n$ and the character.
\end{lemma}

\begin{proof}
We regard the two-point functions as bilinear forms on $P_n$. For $y=e^{2\pi iz}$ set
\[
 E(z,\tau)=(y^{-1/2}-y^{1/2})
      \prod_{m\ge1}\frac{(1-q^m y)(1-q^m/y)}{(1-q^m)^2},\qquad
 \Phi(z,\tau)=(-1)^n\eta^c E(z,\tau)^{2n} H(v,w;z,\tau).
\]
By the Jacobi triple product, $E$ is the odd theta function divided by $\eta^3$ up to a constant. Its square has weight $-2$ and index one with trivial multiplier. Thus \cref{lem:twopoint} gives weight $c/2$ and index $n$ for $\Phi$. The possible poles of $H$ at the period lattice have order at most $2n$ by \eqref{eq:ope}, so $\Phi$ is holomorphic there. At $z=0$ the leading terms of $E$ and $H$ are $-2\pi iz$ and $(-1)^n(2\pi iz)^{-2n}I_n\chi_V$, respectively. Hence
\begin{equation}\label{eq:thetavac}
                \Phi(0,\tau)=I_n\eta(\tau)^c\chi_V(\tau).
\end{equation}

Use $u=q/y$ and $y$ as independent variables in the ordered region. By \eqref{eq:H},
\[
 y^n\Phi=(-1)^n(1-y)^{2n}
    \prod_{m\ge1}(1-q^m)^{c-4n}(1-q^m y)^{2n}(1-q^m/y)^{2n}
            \sum_{i,j\ge0} A_{ij}(v,w)u^i y^j .
\]
All factors have only nonnegative powers of $u,y$, proving the weak Fourier condition. For $0\le a<r\le n$, the coefficient of $q^a y^{-r}$ in $\Phi$ is that of $u^a y^{n+a-r}$ in $y^n\Phi$. Both indices are below $n$. Since $A_{0j}=A_{j0}=0$ for $j<n$ by \eqref{eq:vaclegs}, these coefficients belong to $\mathcal T_n$.

Thus \cref{lem:thetagap} applies modulo $\mathcal T_n$, by taking scalar components. If $c<8n$ then $\Phi\equiv0$, so $I_n\equiv0$ by \eqref{eq:thetavac}. Put $R=\binom{8n}{2}$. Since $n\ge3$ the spinor coset has no roots, and counting the roots in $D_{8n}$ gives
\[
                   [q]\Theta_n=R(2+y+y^{-1}).
\]
If $c=8n$ then $\Phi\equiv I_n\Theta_n$. At $z=0$ the coefficient of $q$ gives $(d-c)I_n\equiv4R I_n$, with $c+4R=c(2c-1)$. This proves the second line.

\emph{The next weight.}
Let $c=8(n+1)$. In weight $4n+4$ only $j=0,2$ occur in \eqref{eq:gapbasis}, since $M_4=\C E_4$, $M_2=0$ and $M_0=\C$. Use the two columns in that expansion directly. Alongside $E_4\Theta_n$ take the Jacobi form $\Xi_n$ whose theta coefficients are
\[
        \mathcal L\mathbf f=
             \left(\mathcal D_{w+2}\mathcal D_w
                         -\frac{w(w+2)}{144}E_4\right)\mathbf f,
                    \qquad w=4n-\tfrac12 .
\]
The subtraction kills the constant term. To compute the next coefficient use $E_2=1-24q+\cdots$ and $E_4=1+240q+\cdots$, so
\[
   \mathcal L q^x=q^x\left(
       x\left(x-\frac{w+1}{6}\right)
           +2(w+1)(2x-w)q+O(q^2)\right).
\]
In the theta expansion of $\Theta_n$, the terms contributing through $q$ are $1+2R q$ in $f_0$ and $R q^{1-1/(4n)}$ in $f_1=f_{-1}$. Restoring the theta factors gives
\[
   [q]\Xi_n=-\frac{(4n-1)(8n-3)(8n-1)}{12n}
               \big(2n+(n-1)(y+y^{-1})\big).
\]
Thus $\Xi_n$ is nonzero. Comparing constant terms gives, for some bilinear form $b$ modulo $\mathcal T_n$,
\begin{equation}\label{eq:nearform}
 \Phi\equiv I_n E_4\Theta_n+b\Xi_n,\qquad
        \frac{[q y]\Xi_n}{[q]\Xi_n(0,\tau)}
            =\frac{n-1}{2(2n-1)} .
\end{equation}

The ordered expansion gives
\[
                  [q y^{-1}]\Phi\equiv -2n I_n+(-1)^n A_{1n}.
\]
Indeed the first term comes from $(1-q/y)^{2n}$ acting on the vacuum term, and only $j=n$ remains from the trace on $V_1$. In \eqref{eq:nearform} eliminate $b$ by using $[q]\Phi(0,\tau)=(d-c)I_n$. Since the coefficients at $y$ and $y^{-1}$ agree, this gives
\[
    (-1)^n A_{1n}\equiv
        \left(2n+R+\frac{n-1}{2(2n-1)}(d-c-240-4R)\right)I_n ,
\]
which is the third line of \eqref{eq:squarethree}.

\emph{Computing the coefficients.}
For the linear computation one may use the ring of weak Jacobi forms \cite[Theorem 9.3]{EZ}. In the present weights one can also obtain a rational basis directly. Use $E$ above and $D=E^2P(2\pi iz)$ with $P$ the Weierstrass function for the periods $2\pi i,2\pi i\tau$, normalized by $P(x)=x^{-2}+O(x^2)$ as in \compref{eq:KP}{81}{(I.8.8)}. This is a weak Jacobi form of weight zero and index one with $D(0,\tau)=1$. Subtract $\Phi(0,\tau)D^n$ and divide by $E^2$. Evenness and the elliptic law give removability at every zero of $E$, and expansion at generic $z$ gives no negative powers of $q$. At each index the value at zero recovers the coefficient of the corresponding power of $D$. Recursion down to index zero, where the elliptic function is constant in $z$, gives a basis using $E^2,D$ and monomials in $E_4,E_6$. Their series are rational by the products and \compref{eq:k}{81}{(I.8.7)}--\compref{eq:KP}{81}{(I.8.8)}. On this basis use Gaussian elimination to express each functional which vanishes under \eqref{eq:gap} as a linear combination of the gap coefficients. In this calculation we use just $[q^0]$ and $[q]$ at $z=0$, and in the last case $[qy^{-1}]$ as well. The ordered expansion then gives rational coefficients on the $A_{ij}$, common to all the stated VOAs.
\end{proof}

\subsection{The sharp bound for generation as a vertex algebra}

\begin{theorem}\label{thm:ordinarygen}
Let $V$ be a strongly rational holomorphic VOA of positive charge $c$. Then $V_{\le c/8}$ generates $V$ as a vertex algebra. The subspace $V_{<c/8}$ generates $V$ if and only if $V\not\simeq V_{D_c^+}$. In particular the bound is attained at every positive multiple of eight.
\end{theorem}

\begin{proof}
Suppose $n\ge3$ and the subalgebra generated by $V_{<n}$ misses some of $V_n$. Choose $0\ne v\in V_n$ orthogonal to its weight-$n$ part. It is primary because the subalgebra contains all $L(-j)V_{n-j}$ for $j>0$. Take $w\in P_n$ with $(v,w)=1$ by \cref{lem:vir}. Every form in $\mathcal T_n$ vanishes on $(v,w)$ by \eqref{eq:tracerep}, since $B_n(a,t^\vee)$ belongs to the subalgebra for $i,j<n$. The first two lines of \eqref{eq:squarethree} give
\[
          n\le c/8,\qquad n=c/8\ \Longrightarrow\ \dim V_1=c(2c-1).
\]
Thus for $c\ge24$ we have generation through $c/8$ by induction. We show that in this range $\dim V_1=c(2c-1)$ forces the lattice example.

By \cite[Theorems 1 and 2]{DMRank}, $V_1$ is reductive of rank at most $c$. For a simple Lie algebra of rank $r\le c-1$, the ratio of its dimension to its rank is at most $2c-1$, with equality only for $B_{c-1},C_{c-1}$. Indeed for the classical types the ratios are $r+2,2r+1,2r+1,2r-1$, and the exceptional ratios are at most $31$. If all simple factors had rank at most $c-1$, equality would require total rank $c$ with every factor of rank $c-1$ and no center, which is impossible. In rank $c$ only $D_c$ has the required dimension. Consequently $V$ is a unimodular lattice VOA by \cite[Corollary 4]{DMRank}, and its root lattice is $D_c$. The two even unimodular overlattices are interchanged by a coordinate sign change. Indeed one adjoins an order-two coset in $D_c^*/D_c$, and of the three nonzero cosets only the two spinor cosets have even norm. Hence $V\simeq V_{D_c^+}$. Conversely the spinor coset has minimum squared norm $c/4$, so all states of weight less than $c/8$ lie in the proper vertex subalgebra $V_{D_c}$.

For $c=8,16$ use \cite[Theorems 1 and 2]{DMSmall}. At $8$ the only algebra is $V_{D_8^+}=V_{E_8}$ and at $16$ the two are $V_{E_8}^{\otimes 2}$ and $V_{D_{16}^+}$. The $E_8$ factors are generated in weight one. The spinor minimum again gives the lower bound at $16$, and generation through weight two follows from \cref{thm:gen}.
\end{proof}

\subsection{The weight just below the bound}\label{sec:neargap}

The derivative expansion also tests whether one can omit the weight $c/8-1$ when generating $V$ from low weights. We use the current form $\langle a,b\rangle\vac=a_1b$ on $V_1$, so $\langle a,b\rangle=-(a,b)$ for the normalized invariant form of the VOA. Write
\[
                       C=\sum_i (a^i)_0(a_i)_0
\]
for the Casimir operator with respect to the current form, where the two bases are dual for $\langle\ ,\ \rangle$.

\begin{proposition}\label[proposition]{prop:near}
Let $V$ be strongly rational and holomorphic of charge $c=8(n+1)$ with $n\ge3$. Let $C$ be the Casimir for the current form as above. Write $d=\dim V_1$ and let $U$ be the vertex subalgebra generated by $V_{<n}$. Put
\[
 X_n=\{v\in V_n\mid\proj_j Y(v,z)V_i=0\text{ for }i,j<n\}.
\]
On $X_n$, which contains $U_n^\perp$ in $V_n$, one has
\begin{equation}\label{eq:nearcas}
             C=\frac{(n-1)d+64n^2-252n+248}{2(2n-1)}\,\id .
\end{equation}
If $X_n\ne0$, in particular if $U_n\ne V_n$, then $V_1$ is nonabelian and
\begin{equation}\label{eq:neardim}
                         d\ge96n^2-504n+504 .
\end{equation}
In particular, if $V_1$ is abelian, including $V_1=0$, then $V_{\le c/8-2}$ generates $V$ as a vertex algebra. For $c=32$ and $V_1=0$ this means that $V_2$ generates $V$.
\end{proposition}

\begin{proof}
By \eqref{eq:transpose}, $X_n$ is the orthogonal complement in $V_n$ of the span of the $B_n(a,t)$ with $a,t$ of weights less than $n$. These span exactly the projections to weight $n$ of all products of two such states. Indeed the exponentials in \eqref{eq:Bstate} are invertible on $V_{<n}$, as is the weight sign. Thus $U_n^\perp\subseteq X_n$, and each $v\in X_n$ is primary by testing against $L(-j)V_{n-j}$ for $j>0$. For $v\in X_n$ and $w\in P_n$, every $A_{ij}$ with $i,j<n$ vanishes by definition. Use the last line of \eqref{eq:squarethree} on $(v,w)$. It remains to identify its left side with $(Cv,w)$.

Every $a\in V_1$ satisfies $a_jv=0$ for $j\ge1$, since $a_j^*=-a_{-j}$ and $a_{-j}V_{n-j}$ is in the span to which $X_n$ is orthogonal. Hence $v_0a=-a_0v$ by skew symmetry. Moreover $a_0v$ is primary. Thus with dual bases for the current form,
\[
 (-1)^n A_{1n}(v,w)
   =-\sum_i(v_0a_i,w_0a^i)
   =-\sum_i((a_i)_0v,(a^i)_0w)=(Cv,w).
\]
Here the first minus sign converts the inverse form to that for $(\ ,\ )$. In the second equality the translated terms in $w_0a^i$ are orthogonal to primaries. Since $Cv$ is primary, nondegeneracy on $P_n$ proves \eqref{eq:nearcas}.

We record the upper estimate for this Casimir. In any nonzero $V_1$-submodule of $V_n$ annihilated by the positive current modes choose a highest weight vector of Cartan weight $\mu$. The Cartan action is semisimple by \cite[Proposition 2.14]{MR}. Let $\lambda_i$ be the corresponding dominant weights for the simple ideals $\mathfrak g_i$ of $V_1$, with positive integer levels $k_i$. With long roots of squared length two, $(\lambda_i,\theta_i)\le k_i$ for the highest roots $\theta_i$ by integrability \cite[Theorem 3.1]{DMInt}. The Casimir eigenvalue is
\begin{equation}\label{eq:chargecas}
          \|\mu\|^2+\sum_i (2\rho_i,\lambda_i)/k_i,\qquad
          \|\mu\|^2\le 2n .
\end{equation}
Indeed the Cartan norm uses the inverse current form, accounting for the central directions and $(\lambda_i,\lambda_i)/k_i$. The remaining terms use the half sums $\rho_i$ of positive roots. For the norm inequality use the lattice and Heisenberg commutant decomposition of \cite[Proposition 2.14]{MR}. The lattice part has weight at least $\|\mu\|^2/2$ and the other part belongs to a simple current of a strongly rational VOA, hence has nonnegative weight by \cite[Theorem 3]{DSW}.

For each simple factor of rank $r$ one has
\[
              (2\rho,\lambda)/k\le
              \max_j\frac{m_j}{b_j}\le\frac{\dim\mathfrak g+r}{4},
              \qquad 2\rho=\sum m_j\alpha_j,\quad
              \theta=\sum b_j\alpha_j
\]
in the simple roots. The first inequality uses dominance. The maxima for the classical root systems (taking $D_r$ for $r\ge4$) are
\[
\begin{array}{c|cccc}
 &A_r&B_r&C_r&D_r\\ \hline
 \max m_j/b_j&\lfloor(r+1)^2/4\rfloor&
 \max(2r-1,r^2/2)&r(r+1)/2&r(r-1)/2
\end{array}
\]
and $10/3,11,16,27,46$ for $G_2,F_4,E_6,E_7,E_8$. They follow by solving $\sum_j m_j\langle\alpha_j,\alpha_i^\vee\rangle=2$ for each $i$ and dividing by the highest root coefficients. For instance in $D_r$ the coefficients are $j(2r-j-1)$ for $1\le j\le r-2$ and $r(r-1)/2$ at the two spinor nodes. The denominators are two except at the three end nodes.

Assume $X_n\ne0$. Apply \eqref{eq:chargecas} on $X_n$, which is stable under the zero modes of $V_1$ since these act by graded derivations. For abelian $V_1$ the eigenvalue is at most $2n$, whereas the scalar in \eqref{eq:nearcas} is greater than $2n$ for $n\ge3$. In general, $\rank V_1\le c$ by \cite{DMRank}, so the scalar is at most $2n+(d+c)/4$. Rearranging gives \eqref{eq:neardim}. Thus if $V_1$ is abelian, $X_n=0$, so $U_n=V_n$. Since $V$ is then different from $V_{D_c^+}$, \cref{thm:ordinarygen} shows that $V_{\le n}$ generates $V$. It follows that $U=V$.
\end{proof}

\begin{corollary}\label[corollary]{cor:two}
If $V$ is strongly rational and holomorphic of central charge $24$ with $V_1=0$, then $V_2$ generates $V$ as a vertex algebra and does not strongly generate it.
\end{corollary}

\begin{proof}
Since $(V_{D_{24}^+})_1\ne0$, generation follows from \cref{thm:ordinarygen}. Here $\dim V_2=196884$ and $\dim V_3=21493760$ by the character. In weight three the negative mode strings in $V_2$ span only $L(-1)V_2$.
\end{proof}

For the moonshine module, generation by $V_2$ is classical, see \cite[p.~2]{DGL}. The corollary applies without identifying the algebra $(V_2,\cdot)$, $a\cdot u=a_1u$, with the Griess algebra. See \cite[Theorem 1]{DGL} for the corresponding uniqueness criterion and \cite[Theorem 1.1]{DJJR} for uniqueness without this hypothesis.

\section{An affine parameter space}\label{sec:moduli}

Fix $c\in8\Z_{>0}$ and a character $\chi$ realized by a strongly rational holomorphic VOA of charge $c$. Put
\[
 g\ \text{as in \eqref{eq:gen}},\qquad N=\max(2,g),\qquad \chi=q^{-c/24}\sum_{k\ge0}d_k q^k .
\]
We record the conformal vector and trilinear forms through $N$. The choice $N\ge2$ includes $\omega$ even when weight one suffices for strong generation. We must control the spaces of states in every weight in terms of these data, including under infinitesimal changes of the tensors.

For $0\le k\le N$ fix $E_k=\C^{d_k}$ with the standard symmetric bilinear form. Identify $E_0$ with $\C\vac$. Choose orthonormal bases, that is, isometries $E_k\to V_k$ sending $\vac$ to the vacuum for $k=0$. In these bases we record the conformal vector in $E_2$ and the forms
\begin{equation}\label{eq:triple}
 C_{ijk}(a,u,t)=(t,a_{i+j-k-1}u),\qquad
 a\in E_i,\quad u\in E_j,\quad t\in E_k,\qquad 0\le i,j,k\le N .
\end{equation}
We suppress the isometries in all evaluations. Write
\[
 \mathcal A=E_2\oplus\bigoplus_{0\le i,j,k\le N}
              (E_i\otimes E_j\otimes E_k)^*,\qquad
 G=\prod_{k=1}^N\mathrm O(E_k).
\]
Let $X\subset\mathcal A$ consist of all the data just described for all such VOAs with character $\chi$ and all choices of orthonormal bases. It is stable under change of basis by $G$.

\begin{theorem}\label{thm:closed}
For fixed $c\in 8\Z_{>0}$ and a realized holomorphic character $\chi$, two strongly rational holomorphic VOAs of character $\chi$, with orthonormal bases through weight $N$, give the same point of $X$ precisely when there is an isomorphism preserving the chosen bases. Over the Zariski closure $\overline X$ there is a family of VOAs realizing the given tensors, with a vector bundle of rank $d_k$ in each weight and a nondegenerate invariant form. In fact $X=\overline X$.
\end{theorem}

\subsection{Recovering states and inverse forms}

We use words formed from the vacuum, the conformal vector and the basis vectors of the $E_i$ by taking modes repeatedly, with any parenthesization. A word of negative weight is set to zero, as is any word containing one. All sums of words below are finite. A polynomial expression in words means a linear combination of words with polynomial coefficients on $\mathcal A$. Only its values on $X$ are prescribed at first.

\begin{lemma}\label[lemma]{lem:casimir}
For any strongly rational holomorphic VOA of positive charge $c$, let $g$ be as in \eqref{eq:gen}. Then for $n>g$
\begin{equation}\label{eq:primarycas}
 \Omega_n^P=\sum_\nu r_\nu\,\Pi_n U_\nu\otimes\Pi_n W_\nu
\end{equation}
with the notation of \cref{prop:recurrence}. Every $\Omega_k$ is a polynomial expression in pairs of words, uniform over $X$.
\end{lemma}

\begin{proof}
Pair the right side of \eqref{eq:primarycas} with $v\otimes w\in P_n\otimes P_n$. By \eqref{eq:pairrec} the value is $(v,w)$, proving the identity by nondegeneracy. To recover the whole inverse form, \cref{lem:vir} gives
\begin{equation}\label{eq:fullcas}
 \Omega_k=\Omega_k^P+\sum_{h<k}
 \sum_{\alpha,\beta\in\mathcal I_h(k-h)}
 (G_{h,k-h}^{-1})_{\alpha\beta}
 (D_\alpha\otimes D_\beta)\Omega_h^P .
\end{equation}
For $k\le N$ we write $\Omega_k$ in the chosen orthonormal basis and apply $\Pi_k\otimes\Pi_k$ to get $\Omega_k^P$. For $k>N$ use \eqref{eq:primarycas} and then \eqref{eq:fullcas}. By \cref{prop:recurrence} the former uses only $\Omega_i,\Omega_j$ with $i,j<k$. Thus both recursions use only already constructed tensors, and \eqref{eq:projection} expresses all projections by Virasoro operators.
\end{proof}

\subsection{Recovering products by the Jacobi identity}\label{sec:jacobicut}

A product of two states in the initial table can have weight above the cutoff, even for a singular mode. We want its matrix coefficients against a spanning list. This is the same problem of three possible intermediate weights as in \compref{lem:wr4}{19}{Lemma~I.3.3}. Here all the fields are vertex operators, so a single mode identity gives the required coefficient.

\begin{lemma}\label[lemma]{lem:four}
In a VOA of CFT type let $x,a,b$ be homogeneous of weights $d,i,j$. Consider the following three types of products with prescribed final weight $t$,
\[
      x_m(a_n b),\qquad (x_m a)_n b,\qquad a_m(x_n b).
\]
In each type call the weight of the product in parentheses the intermediate weight. Fix integer cutoffs $q_{ab},q_{xa},q_{xb}$ for the three types respectively. If
\begin{equation}\label{eq:lowerorder}
                    q_{ab}+q_{xa}+q_{xb}>d+i+j+t ,
\end{equation}
each product at its cutoff is an integral linear combination of products strictly below their respective cutoffs. The coefficients depend only on the weights and cutoffs. The same formulas apply after pairing the output with any linear functional on $V_t$.
\end{lemma}

\begin{proof}
Use the mode Jacobi identity
\begin{equation}\label{eq:lowerfour}
\begin{aligned}
 \sum_{\ell\ge0}\binom r\ell (x_{p+\ell}a)_{r+s-\ell}b
   =\sum_{\ell\ge0}(-1)^\ell\binom p\ell
   \big(&x_{r+p-\ell}(a_{s+\ell}b)\\[-2pt]
     &{}-(-1)^p a_{s+p-\ell}(x_{r+\ell}b)\big).
\end{aligned}
\end{equation}
Write $h_{ab},h_{xa},h_{xb}$ for the three intermediate weights at $\ell=0$, in the order of the statement. They are
\[
             i+j-s-1,\qquad d+i-p-1,\qquad d+j-r-1 .
\]
Thus we may prescribe them independently. The final weight is $t=d+i+j-p-r-s-2$ exactly when
\[
              h_{ab}+h_{xa}+h_{xb}=d+i+j+t-1 .
\]
By \eqref{eq:lowerorder} the sum of the cutoffs exceeds this by at least two. Keep the desired intermediate weight at its cutoff and distribute the excess between the other two, lowering each by at least one. The desired term has coefficient $\pm1$. All remaining terms lie strictly below their cutoffs since the intermediate weights decrease by $\ell$ in each sum. Lower truncation makes the sums finite.
\end{proof}

We apply \cref{lem:four} first to compute polynomial pairings in families and then to compare two individual VOAs from their singular products.

\begin{lemma}\label[lemma]{lem:scalars}
For any two fixed words $u,v$ in the chosen basis vectors, the vacuum and the conformal vector, their pairing $(u,v)$ on $X$ is the restriction of a polynomial on $\mathcal A$. The polynomial is computable over $\Q$ from the weights, the words, $c$ and the dimensions through weight $N$.
\end{lemma}

\begin{proof}
In weights $k\le N$ use as lists $\mathcal S_k$ the chosen bases of $E_k$. For $k>N$ take the finite list of words given by
\begin{equation}\label{eq:spanning}
 \mathcal S_k=\big\{a_{i+j-k-1}b\mid a\in\mathcal S_i,\ b\in\mathcal S_j,\
          i,j<k,\ i+j\le k\big\}.
\end{equation}
It spans by strong generation, since a string of negative modes of weight $k>N$ starts with a generator of weight at most $N$ applied to a shorter string of lower weight. We need no independence in these lists.

Compute the triples $(v,x_m w)$ and the tensors $\Omega_k$ in the lists by induction on $k$. Through $N$ we have \eqref{eq:triple} and orthonormal bases. Knowing the triples and inverse forms through any weight gives the products there by contraction.

Fix $k>N$. As in \compref{lem:recoverall}{34}{Lemma~I.4.7}, count the entries of weight $k$ in a triple. We first compute the triples with one or two such entries. These will give $\Omega_k$ before we need it for three entries.

\emph{One or two entries.}
Put the new entry last. Keep $w$ if possible, exchange $x,w$ by skew symmetry if $x$ has weight $k$, and use adjointness \compref{eq:adjoint}{11}{(I.2.1)} if only $v$ has weight $k$. For one new entry this operates by $L(1)$ only on lower weights. For two new entries we may use all the lowering operators obtained in the one-entry case. Indeed for $p>0$ the coefficients of $L(p)w$ against lower lists are among those triples since $\wt\omega=2<k$.

Write $w=a_{i+j-k-1}b$ as in \eqref{eq:spanning}. Apply \cref{lem:four} to $x,a,b$ with the output paired against $v$. All three cutoffs may be taken equal to $k$, since
\[
             \wt x+i+j+\wt v<3k
\]
by $i+j\le k$ and at least one of $x,v$ having weight below $k$. Each term needed contracts two triples through some $\Omega_h$ with $h<k$. Both triples have fewer entries of weight $k$ since $a,b$ have lower weights. This proves the first two steps in order.

\emph{The inverse form.}
We now know the positive Virasoro modes on the new list. To raise to weight $k$, use $a_{-2}\vac$ for $L(-1)a$ and $\omega_{1-p}a$ for $L(-p)a$ with $p\ge2$. For $a$ on a lower list these are entries of \eqref{eq:spanning} or linear combinations thereof, after expanding $\omega$ in the given basis. Thus we can evaluate the projections \eqref{eq:projection}. In \eqref{eq:primarycas} the products use negative modes on lower weights by \cref{prop:recurrence}, and the Virasoro operators never exceed weight $k$. Consequently \eqref{eq:primarycas} and \eqref{eq:fullcas} give $\Omega_k$ in pairs of list entries.

\emph{Three entries.}
Again expand $w$ and use \cref{lem:four}, now with
\[
                  q_{ab}=k,\qquad q_{xa}=q_{xb}=k+1.
\]
The sum is $3k+2>2k+i+j$. Intermediate weight $k$ can now occur when $x$ is paired with $a$ or $b$. Each triple then has at most two entries of weight $k$, and the required $\Omega_k$ is available. This calculation works also in the boundary case $i+j=k+1$.

To pair any fixed words, take $k$ at least the largest weight of all their subwords. Expand the words from the innermost products outwards by the computed triples and inverse forms. The last pairing is itself a triple using the vacuum. Every step uses only polynomial operations and fixed rational linear maps.
\end{proof}

\subsection{Comparison from singular products}

For an individual VOA we can dispense with the polynomial expressions for the inverse forms. The maps to lower weights detect the relations among a spanning list. To calculate these maps we use \cref{lem:four} directly on vectors, without assuming self-contragredience.

\begin{theorem}\label{thm:singulartrunc}
Let $V,W$ be VOAs of CFT type. Let $V$ be simple and strongly generated through weight $N\ge2$. Suppose a graded linear isomorphism $V_{\le L}\to W_{\le L}$, $L\ge N$, preserves the vacuum and the products
\[
        a_p b\qquad(p\ge0,\quad
            \wt a,\ \wt b,\ \wt a+\wt b-p-1\le L).
\]
Then it preserves all products with inputs and output through $L$.

For extension to a VOA isomorphism assume in addition that $W$ is simple and strongly generated through $N$, or that $\dim W_k\le\dim V_k$ for all $k>L$. The extension exists and is unique in either of the following cases.
\begin{enumerate}
\item Both VOAs are self-contragredient.
\item The map preserves the conformal vector and $L\ge\lfloor(3N-1)/2\rfloor$.
\end{enumerate}
In \textup{(1)} it even suffices to preserve, besides the grading and vacuum, the modes of strictly negative degree ($p\ge\wt a$) through $L$ and the two products of degree zero
\[
              V_i\times V_i\longrightarrow V_i,\qquad
              (a,b)\longmapsto a_{i-1}b,\qquad i=2,L .
\]
No bilinear form need be specified.
\end{theorem}

\begin{proof}
Choose a homogeneous basis $S$ of the positive weights through $N$. For $k>0$ a vector in $V_k$ is determined by the maps
\begin{equation}\label{eq:lowerrows}
      x_{d+k-t-1}\colon V_k\longrightarrow V_t,\qquad
      x\in S,\quad d=\wt x,\quad 0\le t<k.
\end{equation}
Indeed a nonzero vector generates the adjoint module by simplicity. By strong generation and \compref{eq:iterate}{43}{(I.5.12)} we need only words in modes of $S$. By \compref{lem:negativewords}{43}{Lemma~I.5.10}\textup{(2)} we can move all modes of negative degree to the right. If these killed the vector, its cyclic submodule could never reach the vacuum.

\emph{A singular mode applied to a negative product.}
We will use one specialization of \cref{lem:four} three times. Suppose $a,b,x$ have weights $i,j,d$ at most $K$. First multiply $a,b$ to weight $q\ge i+j$, by the mode of index $i+j-q-1<0$. Multiply the result and $x$, in either order, to weight $t\le K$ by a mode of index $d+q-t-1\ge0$. For the order $x_m(a_{i+j-q-1}b)$ use \cref{lem:four} as stated. For $(a_{i+j-q-1}b)_m x$ apply it to the ordered inputs $a,b,x$. In either order assign cutoffs by the pair multiplied first, as follows.
\begin{equation}\label{eq:singularcuts}
     q_{ab}=q,\qquad q_{xa}=\min(K+1,d+i),\qquad
                      q_{xb}=\min(K+1,d+j).
\end{equation}
Without either cap, \eqref{eq:lowerorder} says exactly $t<d+q$. If a cutoff is $K+1$, it exceeds $t$, the other is at least $d$ and $q\ge i+j$. Thus we can replace the proposed product by terms in which $a,b$ multiply to weight below $q$ or one of the other two pairs multiplies by a singular mode with output through $K$.

\emph{Products through $L$.}
Induct on the output weight $k\le L$, starting with the given vacuum and singular products. To identify a negative product of weight $k$, test by \eqref{eq:lowerrows} and use \eqref{eq:singularcuts} with $q=k$, $K=L$. Each inner product is either known by induction or among the given singular products. Each outer product has output weight $t<k$. Hence all tests agree, and they are jointly injective on $V_k$.

\emph{Identifying the next space.} Suppose all products through $k-1$ agree, $k>L$. List the vectors
\[
       a_{i+j-k-1}b,\qquad i,j<k,\qquad i+j\le k,
\]
using corresponding bases. They span $V_k$ by strong generation. Form the matrix of their images under \eqref{eq:lowerrows}, using bases in each target. It is the same on both sides. Indeed use \eqref{eq:singularcuts} with $q=k$, $K=k-1$. Now every intermediate weight on the right is below $k$.

The rank is $\dim V_k$. On the other side the same argument gives rank $\dim W_k$ if $W$ is simple and strongly generated through $N$. Under the dimension assumption the rank lies between $\dim V_k$ and $\dim W_k\le\dim V_k$, so again the list spans and the tests are injective. Thus the common kernel on the lists identifies the two spaces and matches all the maps \eqref{eq:lowerrows}.

\emph{Products of two letters.} For $a,b\in S$ and output $k$, apply the tests \eqref{eq:lowerrows} using all three cutoffs equal to $k$ in \cref{lem:four}. In \textup{(2)} we have
\[
             d+i+j+t\le3N+k-1<3k.
\]
In \textup{(1)} keep only the tests with $d+t\le k$. These still separate points on $V_k$. Indeed the negative strings span, and a string of weight $k$ begins with $y_{-s}$, $y\in S$, $s\ge1$, on a state of weight $t\le k-\wt y$. Its pairing with a vector of weight $k$ uses, by \compref{eq:adjoint}{11}{(I.2.1)}, the modes of $L(1)^l y$ from weight $k$ to $t$. These are among the retained tests by linearity, with a vacuum term necessarily zero. Now $d+i+j+t\le k+2N<3k$. This proves agreement of the products in both cases.

\emph{All remaining products.}
For inputs and output through $k$, induct on the sum $m$ of the input weights. We already have the cases $m\le k$ by the lists and the vacuum rules, and all pairs of letters. If $m>k$, the desired mode is singular. Split an input of weight $q>N$ into negative products of weights $i,j<q$ with $i+j\le q$. Let $d$ be the weight of the other input. Apply \eqref{eq:singularcuts} with $K=k$.

Each first multiplication now has input sum below $m=d+q$. If $a,b$ multiply first, the outer sum is also below $d+q$ since their output has weight below $q$. If $x,a$ multiply first, their output has weight below $d+i$ and the outer sum is below $d+i+j\le m$. The same holds for $x,b$. Thus both products in every term are known, even when the original inputs and output all have weight $k$.

This proves extension whenever the singular products and the conformal vector are preserved. Uniqueness follows from generation. It remains to check the reduced data in \textup{(1)}.

The conformal vector is characterized among $x\in V_2$ by $x_1|_{V_2}=2\id$ and $x_2 V_1=0$. Indeed $L(1)V_1=0$ by adjointness. If $y=x-\omega$, skew symmetry gives $0=y_1\omega=2y-TL(1)y$. Thus $y=Tu$ with $u\in V_1$, and $0=y_2|_{V_1}=-2u_1|_{V_1}$ forces $u=0$ by nondegeneracy. Hence the map preserves $\omega$ and $L(1)=\omega_2$. The normalized forms in positive weights through $L$ are now determined by \compref{eq:contract}{11}{(I.2.2)}. Every mode of strictly positive degree through the cutoff is then determined by its adjoint. Indeed for $a$ of positive weight $i$ and $p<i-1$,
\[
             (u,a_p b)=(-1)^i\sum_{l=0}^i
                     \frac{((L(1)^l a)_{2i-p-l-2}u,b)}{l!}
\]
by \compref{eq:adjoint}{11}{(I.2.1)}. The modes on the right have strictly negative degree. This includes the recovery of translation through weight $L$.

It remains to recover the degree-zero modes. On weights less than $L$ use
\[
              i a_{i-1}=[L(1),a_{i-2}]-(L(1)a)_{i-2} .
\]
This is an induction on $i$, starting with the known vacuum action. Neither composition in the commutator exceeds the cutoff. On $b\in V_L$ the product is supplied for $i=L$. For $i<L$ use skew symmetry
\[
 a_{i-1} b=\sum_{l\ge0}\frac{(-1)^{i+l}}{l!}
                         T^l b_{i-1+l}a.
\]
The reversed modes of degree zero here act below weight $L$, and the others have already been determined. We have recovered the full table through $L$ and the conformal vector, as required.
\end{proof}

\begin{proposition}\label[proposition]{prop:generalrecon}
Let $V,W$ be VOAs of CFT type with nondegenerate invariant forms, and suppose $V$ is strongly generated through weight $N\ge2$. Assume either that $W$ is strongly generated through $N$ or that $\dim W_k\le\dim V_k$ for all $k>N$. A graded linear isomorphism $V_{\le N}\to W_{\le N}$ preserving the invariant forms, the vacuum, the conformal vector and all the three-point tensors \eqref{eq:triple} through weight $N$ extends uniquely to a VOA isomorphism.
\end{proposition}

\begin{proof}
A nondegenerate invariant form implies simplicity here. Indeed any proper ideal has zero vacuum component and so is orthogonal to the whole VOA by \compref{eq:contract}{11}{(I.2.2)}. Nondegeneracy also recovers the products through $N$ from the given tensors. Apply \cref{thm:singulartrunc}\textup{(1)} with $L=N$.
\end{proof}

For a family, the independent columns selected in \cref{thm:singulartrunc} may depend on the point. The primary pairing formula supplies polynomial inverse forms uniformly over $X$.

\subsection{One mode for each state}\label{sec:onedegree}

How much of the multiplication is needed to compare two truncations? We can replace the full table through $L$ by just one mode for each state through $L+1$. We describe precisely where a discrepancy can occur in the last weight itself. We need neither a generation hypothesis nor the character for this comparison.

For a VOA $V$ of CFT type put
\[
 D_N(V)=\operatorname{span}\{a_{-s}b\in V_N:
      s\ge0,\ a,b\text{ homogeneous of weights }<N\},
 \qquad G_N(V)=V_N/D_N(V).
\]
In addition to the negative products we have divided out the products $a_0b$ of states of lower weights. Thus $G_N(V)$ is the weight-$N$ part of the Poisson algebra $R_V$ modulo products and brackets of positive classes of lower weights. It is a $V_1$-module by the zero-mode action.

\begin{theorem}\label{thm:onedegree}
Let $V,W$ be self-contragredient VOAs of CFT type and $N\ge4$ an integer. Suppose a graded linear isomorphism through weight $N$ preserves the vacuum and the products
\begin{equation}\label{eq:onedegree}
            V_i\times V_j\longrightarrow V_{j-1},\qquad
             (a,b)\longmapsto a_i b,\qquad 1\le i,j\le N .
\end{equation}
Then it preserves the conformal vector, the normalized invariant form and every product with inputs and output through $N$ except possibly $(V_N)_{N-1}V_N$. After identifying the spaces, the difference
\begin{equation}\label{eq:lastcubic}
                  (a_{N-1}b,v)_V-(a_{N-1}b,v)_W
                       \qquad(a,b,v\in V_N)
\end{equation}
descends to a $V_1$-invariant trilinear form on $G_N(V)$, symmetric for even $N$ and alternating for odd $N$. Here each product is taken in the indicated VOA.

In particular the table through $N-1$ is determined. If $V$ is strongly generated through $N$ and either $W$ is too or $\dim W_j\le\dim V_j$ for $j>N$, the given isomorphism extends uniquely to a VOA isomorphism whenever \eqref{eq:lastcubic} is zero. This is automatic if the indicated space of invariant forms is zero, in particular if $G_N(V)=0$ or if $N$ is odd and $\dim G_N(V)\le2$.
\end{theorem}

\begin{proof}
Identify the given spaces and products. We may suppose the VOAs nontrivial since a nontrivial VOA has $\omega\ne0$.

\emph{Translation and the conformal vector.}
For $r\ge1$ a state $u\in V_r$ is determined by $u_r$ on weights through $r+1$. Indeed if this operator is zero then
\[
       0=u_rT^{r-1}\omega
          \equiv r!\,u_1\omega\equiv r!\,r u\pmod{TV_{r-1}} .
\]
The first congruence uses $[T,u_p]=-p u_{p-1}$ and the second uses skew symmetry. Thus $u=Tv$. If $r=1$ we are done. Otherwise $u_r=-r v_{r-1}$ and induction applies on weights through $r$. Consequently $(Ta)_{i+1}=-(i+1)a_i$ identifies $T$ on weights through $N-2$. For $x\in V_2$ it follows that $x_1=-[T,x_2]/2$ on $V_2$ is known. As in \cref{thm:singulartrunc}, $x_1|_{V_2}=2\id$ and $x_2 V_1=0$ characterize $\omega$. Thus $L(1)$ is known throughout.

Put $Q_i=V_i\cap\ker L(1)$. In either VOA we have the orthogonal decomposition
\[
                   V_i=\bigoplus_{j=1}^i T^{i-j}Q_j\qquad (i\ge1).
\]
For $i>1$ subtract $T(L(1)T)^{-1}L(1)v$ from $v\in V_i$, using \eqref{eq:lastlowering}. This gives $V_i=Q_i\oplus TV_{i-1}$. Iterate down to $Q_1=V_1$. Distinct summands are orthogonal by moving $T$ to the opposite side as $L(1)$ and using $L(1)T^s a=s(2j+s-1)T^{s-1}a$ for $a\in Q_j$.

\emph{Translation at the upper boundary.}
For $b\in V_{N-1}$ let $z$ be the difference between the two values of $Tb$. In both VOAs $(Tb)_N=-N b_{N-1}$, and the right side is one of the given modes. Thus $z_N$ kills $V_{\le N}$. Also $z\in Q_N$ by $[L(1),T]=2L(0)$, since $T$ is already known on $L(1)b$. The preceding test for $z$ would use weight $N+1$. Take the adjoint in $V$ instead. By \compref{eq:adjoint}{11}{(I.2.1)} the adjoint of $z_N\colon V_N\to V_{N-1}$ is $(-1)^N z_{N-2}$. Hence
\[
       0=z_{N-2}T^{N-3}\omega
          \equiv (N-2)!\,N z\pmod{TV_{N-1}} .
\]
The direct sum gives $z=0$. We now know $T$ through $V_{N-1}\to V_N$.

\emph{Singular products with output strictly between $0$ and $N$.}
Take positive input weights $i,j\le N$ and output weight $0<k<N$. Write $p=i+j-k-1$ and suppose $p\ge0$. We recover $a_p b$ by induction on $i+j$. At each sum take $i\ge j$ first. This order gives exactly the range we need,
\begin{equation}\label{eq:singularband}
                     0\le p\le 2i-2 .
\end{equation}
Starting with the given $a_i$, move in either direction.
\begin{itemize}
\item For $p<i$ use $[T,a_s]=-s a_{s-1}$. The largest input weight needed is $j+i-p=k+1\le N$.
\item For $p>i$ use
\[
 [L(1),a_s]-(L(1)a)_s=(2i-2-s)a_{s+1},
                         \qquad i\le s<p .
\]
The coefficient never vanishes by \eqref{eq:singularband}. The term with $L(1)a$ has smaller input sum and the same output weight as $a_{s+1}b$. Every mode in the commutator lowers weight, and its positive outputs stay below $N$.
\end{itemize}
For $i<j$ use skew symmetry. The reversed products with positive output have just been found and any vacuum term is killed by a positive power of $T$.

\emph{One functional determines the form.}
Put $\ell_V(x)=(\omega,x)_V$ for $x\in V_2$ and similarly for $W$. Both functionals vanish on $TV_1$. Neither vanishes identically on $Q_2$, since $\omega$ is nonzero and $V_2=Q_2\oplus TV_1$ has a nondegenerate form. This holds even when $c=0$. For $a,b\in Q_i$, $2\le i\le N$, we have
\begin{equation}\label{eq:onefunctional}
        i(a,b)_V=(a_1\omega,b)_V=(-1)^i\ell_V(a_{2i-3}b).
\end{equation}
The first equality uses skew symmetry modulo $TV_{i-1}$, the second adjointness. The product on the right is known since it is singular of output weight two. Thus it remains to determine $\ell_V$. We will also use the converse observation in weight four. A vector $z\in Q_4$ is determined by $z_5|_{Q_4}$, since $z_5 Q_4=0$ implies $(z,Q_4)_V=0$.

\emph{The square of the conformal vector.}
Put $u=\omega_{-1}\omega$. This negative product is not part of the given data. We first recover $u$ using its mode $u_5$, then read off $\ell_V$ using $u_3$. The linear maps sending a weight-four state $x$ to $x_5|_{Q_4}$ and $x_3|_{Q_2}$ are known, since both products are singular with output in $V_2$.

We have $L(1)u=3T\omega$. For $x\in Q_4$ we have $2L(4)x=[L(3),L(1)]x=0$ since $L(1)V_1=0$. Thus \compref{eq:iterate}{43}{(I.5.12)} gives
\[
 \begin{aligned}
    u_5 x
       &=\big(L(3)T+L(2)L(0)+L(0)L(2)+T L(3)\big)x\\
       &=10L(2)x+2T L(3)x .
 \end{aligned}
\]
Here $L(2)$ and $L(3)$ take $V_4$ into $V_2$ and $V_1$, respectively, so the right side uses only known operators. Consequently the two candidates for $u$ differ by a vector $z\in Q_4$ with $z_5 Q_4=0$. Hence they agree.

For $y\in Q_2$ the same iterate formula now gives
\begin{equation}\label{eq:fourcalibration}
 u_3 y=\big(L(1)T+L(0)^2+2L(-2)L(2)\big)y
          =8y+2\ell_V(y)\omega .
\end{equation}
Since $\omega\ne0$, this determines $\ell_V$ on $Q_2$ even if $(\omega,\omega)_V=0$. We obtain $\ell_W=\ell_V$ and hence equality of the forms on all $Q_i$ for $i\ge2$ by \eqref{eq:onefunctional}. In weight one use $a_1 b$. The orthogonal decomposition and adjointness of $T,L(1)$ give agreement throughout.

\emph{Completing the table.}
For $a\in V_i$, $b\in V_j$ we obtain all vacuum outputs from
\[
        (\vac,a_{i+j-1}b)=(-1)^i(b,e^T e^{L(1)}a).
\]
Only the weight-$j$ projection is needed. This completes the strictly lowering modes, so their adjoints give the strictly raising ones by \compref{eq:adjoint}{11}{(I.2.1)}. Degree-zero actions below $N$ are known. For $a\in V_i$ with $i<N$ acting in degree zero on $V_N$, use skew symmetry as at the end of \cref{thm:singulartrunc}.

\emph{The last trilinear form.}
Skew symmetry shows that exchanging $a,b$ in \eqref{eq:lastcubic} multiplies the difference by $(-1)^N$. The terms with positive powers of $T$ involve only known products. By adjointness, exchanging $b,v$ has the same effect since every term involving $L(1)^l a$ with $l>0$ is known. All products defining $D_N(V)$ are common. It remains to check vanishing on this subspace in one slot.

Write $b=y_{-s}u$ with $s\ge0$ and input weights $i,j<N$, so $i+j=N+1-s$. Use the last case of the calculation in \cref{lem:scalars}. More explicitly apply \cref{lem:four} to $a,y,u$ with $q_{yu}=N$, $q_{ay}=q_{au}=N+1$, and pair the output with $v$. We have $3N+2>2N+i+j$ even for $s=0$. Every term used is a contraction of two triples each having a slot below $N$. Hence the terms agree for $V,W$ and so does the requested triple.

For $x\in V_1$ the operator $x_0$ is a derivation and is skew-adjoint by $L(1)x=0$. Its action agrees throughout the truncation, so both trilinear forms are invariant. The extension assertion follows from \cref{thm:singulartrunc}\textup{(1)}.
\end{proof}

\begin{example}\label[example]{ex:lastcubic}
The lower bound four is necessary to recover the form. In the simple Virasoro VOAs at $c=1/2$ and $7/10$ the positive weights through three have just the two basis vectors $\omega,T\omega$. Here $\omega_2=L(1)$ and $(T\omega)_3=-3L(1)$ agree in these bases, whereas $(\omega,\omega)=c/2$.

The exception in the last weight of \cref{thm:onedegree} is needed even for a strongly rational VOA. Take the fixed points of lattice negation on $V_{\sqrt{10}\Z}$, using the standard lift. Strong rationality follows from \cite[Example 2.4]{MR} and \cite[Corollary 5.25]{CM}. The first nonzero lattice momenta have weight five. Through weight four we have just the even part of one free boson with $[h_m,h_n]=m\delta_{m+n,0}$ and $\omega=h_{-1}^2\vac/2$.

In weight four the two Virasoro descendants of the vacuum have a complementary primary line spanned by
\[
        J=\big(h_{-1}^4-2h_{-3}h_{-1}+\tfrac32 h_{-2}^2\big)\vac .
\]
Indeed $L(1)J=L(2)J=0$ by $[L(m),h_n]=-n h_{m+n}$. Change the sign of $J$ alone. This preserves \eqref{eq:onedegree} through $N=4$. In that table each product with exactly one input $J$ vanishes, since its output lies in the Virasoro module generated by $J$ and has weight below four. Products with two inputs $J$ are unchanged, and products of vacuum descendants stay in the vacuum Virasoro module. But the sign change does not preserve $J_3 J$. Directly, using $Y(h_{-r}\vac,z)=\partial_z^{r-1}h(z)/(r-1)!$ and normal ordering,
\[
        J_3 J=\big(24h_{-1}^4+384h_{-3}h_{-1}-126h_{-2}^2\big)\vac ,
        \qquad (J_3J,J)=-3240 .
\]
\end{example}

\subsection{Construction over the closure}

The lists $\mathcal S_k$ need not be bases. We will use \compref{lem:listbundle}{34}{Lemma~I.4.6} to construct the family and then check the modular identities on every fiber.

We also need a finite-dimensional description of \textup{(M)}. For $k\ge0$ let $\mathcal L_{c,k}$ be the space of series $q^{-c/24}\sum_{j\ge0}a_j q^j$ that converge on $\HH$ and transform there with weight $k$ and multiplier $\rho_c$. Then
\begin{equation}\label{eq:eta}
 \mathcal L_{c,k}=\eta^{-c} M_{k+c/2}(\SL),
\end{equation}
by the transformation laws of the Dedekind eta function and $8\mid c$. Thus this is a finite-dimensional subspace of the space of formal series with the indicated shift, with a basis of series with rational coefficients by the description of level-one modular forms in terms of $E_4,E_6$. Membership is given by a possibly infinite set of rational linear equations, each involving just finitely many series coefficients. Indeed, choose finitely many coordinates on which the basis has full rank. They determine the linear combination, and one tests each remaining coordinate against that combination.

\begin{proof}[Proof of \cref{thm:closed}]
Use \compref{lem:listbundle}{34}{Lemma~I.4.6} with $Z=\overline X$ in each weight $k$. The vectors are the list $\mathcal S_k$ and the covectors are given by the same list under the invariant form. Formula \compref{eq:reproduce}{34}{(I.4.11)} is contraction with $\Omega_k$. The proof of \cref{lem:scalars} supplies its coefficients, the pairings and the triples on the lists. Thus we obtain vector bundles of ranks $d_k$ and regular maps for every mode. Evaluation identifies their fibers on $X$ with the given VOAs in the chosen bases.

All coefficient identities extend by density. For the mode Jacobi identity the three sums are finite on homogeneous inputs by the common lower weight bound. This also gives the vacuum, creation, translation, grading and Virasoro identities and invariance of the form. The form remains nondegenerate since contraction with the inverse tensor remains the identity. In the initial weights the Gram matrices remain the identity and the tensors \eqref{eq:triple} and conformal vector are exactly the given coordinates. This proves the family and uniqueness assertions.

Each fiber $V(x)$ is simple. A proper ideal has zero vacuum component and therefore pairs to zero with every state by \compref{eq:contract}{11}{(I.2.2)}.

For each word $a$ the trace of its zero mode in each weight is regular on $\overline X$, since we may compose with the projection of \compref{lem:listbundle}{34}{Lemma~I.4.6} and trace on the full list. The same holds for the bracket-homogeneous parts of $a$, since \eqref{eq:bracketweight} is triangular and the projection onto bracket weight $j$ on weights through $k$ is the Lagrange polynomial in $L[0]$ for $j$ among $0,\ldots,k$. For each such part the linear equations in \eqref{eq:eta} hold on $X$, hence on $\overline X$. It follows that all these series at $x$ converge and satisfy \textup{(M)}. The coordinates of the conformal vector and the forms \eqref{eq:triple} are exactly $x$, again by polynomial identities.

Finally \cref{thm:converse} implies that every $V(x)$ for $x\in\overline X$ is strongly rational and holomorphic, so $X=\overline X$.
\end{proof}

\begin{remark}\label[remark]{rem:closure}
The construction of the family up to the last paragraph uses only the polynomial identities on $X$. The finiteness proof will use the family just at points of $X$, so it is independent of the rationality criterion in \cref{sec:rat}. Closedness is needed for the assertion about individual orbits in \cref{cor:closedorbit}.
\end{remark}
\subsection{Holomorphic finiteness and closed orbits}

\begin{proof}[\hypertarget{proof-finite}{Proof} of \cref{thm:finite}]
For $c=0$ use \compref{cor:thermal}{13}{Corollary~I.2.5}. For $c>0$ fix a character by \compref{prop:poschars}{14}{Proposition~I.2.6}. Apply \compref{lem:commonfiber}{24}{Lemma~I.4.1} to the family over $\overline X$ in \cref{thm:closed}, using only points of $X$. This proves finiteness.
\end{proof}

\begin{corollary}\label[corollary]{cor:closedorbit}
For the fixed positive central charge and realized holomorphic character of \cref{thm:closed}, the isomorphism classes in $X$ are precisely the $G$-orbits. Each is open and closed in $X$ and Zariski closed in the ambient affine tensor space $\mathcal A$.
\end{corollary}

\begin{proof}
Use $X=\overline X$ from \cref{thm:closed}. The points giving isomorphic VOAs form exactly one $G$-orbit, since a VOA isomorphism preserves the normalized invariant form. By \compref{lem:commonfiber}{24}{Lemma~I.4.1}, all points on any one irreducible component of $X$ give isomorphic VOAs. Each orbit is therefore a union of irreducible components. It is open and closed in $X$ and closed in the ambient tensor space.
\end{proof}

\section{Vacuum characters, positivity and monodromy}\label{sec:small}

We first ask how much the vacuum character remembers when the other characters are unknown. We then examine how positivity, or the failure of positivity, is reflected in the monodromy of the simple modules.

We keep the notation of \compref{lem:twistlevel}{21}{Lemma~I.3.5}. Write $s(n)$ for the number of squares in $(\Z/n\Z)^\times$. Let $L(b)$ be the least common multiple of the prime powers $p^a\le8b$ with $s(p^a)\le b$, and put $J(m,A)=(m-1)(A+m/12)$.

\subsection{The vacuum character with a bound on the number of twists}

We first explain how to use \compref{lem:twistlevel}{21}{Lemma~I.3.5} when the number of distinct twists is bounded but the number of modules is unknown. In this case \compref{cor:thermal}{13}{Corollary~I.2.5} still controls the vacuum character if we have an upper bound for $c_{\rm eff}$.

The following lemma computes expansions at other cusps by linear algebra. It applies to each function separately and requires no linear independence of the characters.

\begin{lemma}\label[lemma]{lem:cuspcompute}
Let $N\ge3$, $k\in\Z_{\ge0}$, $m\in\Z_{\ge0}$ and put $\Delta=\eta^{24}$. Suppose $f$ is of weight $k$ on $\Gamma(N)$ with $\Delta^m f$ holomorphic on $\HH$ and at every cusp. Assume that the expansion of $f$ in powers of $q^{1/N}$ is given over a number field $K$ through order
\[
             \frac{\mu k}{12}+(\mu-1)m\quad\text{in }q,\qquad
             \mu=[\SL:\{\pm\id\}\Gamma(N)].
\]
Then for every $g\in\SL$ one can compute any specified coefficient of $f|_k g$ over $K(e^{2\pi i/N})$.
\end{lemma}

\begin{proof}
Write $G=\SL/(\{\pm\id\}\Gamma(N))$ and $F=\Delta^m f$, of weight $h=k+12m$. We know $F$ through order $h\mu/12$. This determines it uniquely by \compref{eq:cusporders}{17}{(I.3.10)} applied to the line spanned by a nonzero difference, with subgroup $\{\pm\id\}\Gamma(N)$. All the other orders are nonnegative. We will recover $F$ by a finite linear system.

\emph{Two torsion points distinguish the translates.}
For $v=(a,b)\ne0$ modulo $N$ use the torsion values
\[
 A_v(\tau)=(2\pi i)^{-2}\wp\big((a\tau+b)/N,\tau\big),\qquad
 B_v(\tau)=(2\pi i)^{-3}\wp'\big((a\tau+b)/N,\tau\big)
\]
for the lattice $\Z+\Z\tau$. They have weights two and three, with slash action $v\mapsto vg$ by scaling the lattice. They are holomorphic at every cusp. Indeed for $0\le a<N$ and $x=e^{2\pi ib/N}q^{a/N}$ the partial fraction expansion, summed along the integer period first, gives
\[
 A_v=\frac1{12}+\frac{x}{(1-x)^2}
     +\sum_{l\ge1}\left(\frac{q^l x}{(1-q^l x)^2}
               +\frac{q^l/x}{(1-q^l/x)^2}-\frac{2q^l}{(1-q^l)^2}\right).
\]
Apply $x\partial_x$ before substitution for $B_v$. Thus every translate has an effective expansion over $\Q(e^{2\pi i/N})$.

Take $u=(1,0)$ and $v=(0,1)$. Write $\mathcal R$ for the rows of order $N$ in $(\Z/N\Z)^2$, taken up to sign. The values $A_r$, $r\in\mathcal R$, are distinct at every $\tau\in\HH$ because $\wp$ separates points up to sign. Moreover the only $g\in G$ fixing both $u$ and $v$ modulo sign is the identity. Indeed the determinant forces the two signs to agree since $N>2$. Put
\[
          L_r(X)=\prod_{s\in\mathcal R,\ s\ne r}(X-A_s),
                      \qquad d=|\mathcal R|-1 .
\]
For even $h$ set $J=1$ and for odd $h$ set $J=B_v$. In the latter case $J$ has no zero in $\HH$ since $v$ has order greater than two. Let $w$ be the even weight of $JF$.

\emph{Interpolation.}
Form the polynomial
\[
        P(X,Y)=\sum_{g\in G} ((JF)|_w g)\,L_{ug}(X)L_{vg}(Y).
\]
Its coefficient of $X^iY^j$ is a holomorphic level-one form of weight $w+2(2d-i-j)$, since a modular transformation acts by right multiplication on the summation index. At $(A_u,A_v)$ only the identity contributes. Hence
\[
        F=\frac{P(A_u,A_v)}{J\,L_u(A_u)L_v(A_v)} .
\]

We do not need to know any translate of $F$ to find such a formula. For $0\le i,j\le d$ use unknown linear combinations of the monomials in $E_4,E_6$ of the indicated weights as coefficients of $P$. Every trial quotient is modular on $\Gamma(N)$ and holomorphic on $\HH$. At each cusp relabel the torsion points and expand. Require all negative powers to vanish, and at infinity match the given series of $F$ through order $h\mu/12$. These are finite linear conditions since each denominator is known and nonzero as a series, so its leading power can be found.

The displayed construction gives consistency over $\C$, hence a solution over $K(e^{2\pi i/N})$ by row reduction. Every solution gives $F$ by the order bound. To compute $f|_k g$, relabel the torsion points by $g$ and divide by $\Delta^m$. For odd $h$ use the actual row $vg$ in the factor $B_{vg}$, since $B_{-r}=-B_r$.
\end{proof}

\begin{theorem}\label{thm:spectrum}
Fix a nonnegative rational number $C$ and a positive integer $b$. Among strongly rational VOAs with $c_{\rm eff}\le C$ and at most $b$ distinct lowest weights of simple modules modulo $\Z$, there are only finitely many vacuum characters. From $C,b$ one can compute a common cutoff and a finite list containing the vacuum characters truncated to this cutoff. Different vacuum characters have different truncations. Given also a rational exponent, one can compute a finite list containing all possible values of the corresponding Fourier coefficient of $\chi_V(-1/\tau)$.
\end{theorem}

\begin{proof}
The number of distinct residues is the number of distinct eigenvalues of $T$. Put $L=L(b)$ and $A=C/24$. By \compref{lem:twistlevel}{21}{Lemma~I.3.5} it suffices to keep the powers from $-A$ through $J(2b^3,A)$ of reduced denominator at most $30b^2$. The first nonzero coefficient determines $c$. The coefficients in any bounded interval admit computable integral upper bounds by \compref{cor:thermal}{13}{Corollary~I.2.5} and \compref{eq:twistspread}{21}{(I.3.20)}. This proves finiteness and gives the lists for the vacuum character.

To compute a list for a Fourier coefficient after inversion, use \cref{lem:cuspcompute} with $N=L$, $k=0$ and $m=\lceil A\rceil$. The required longer truncations are bounded by the same estimates. For each, discard it if the finite linear system in that lemma is inconsistent. Otherwise choose one solution and record the desired coefficient of the resulting quotient after inversion. For a truncation coming from an actual character this calculation is exact. For the other truncations the division still makes sense as a Laurent series, and extra values in the finite list are allowed.
\end{proof}

\subsection{The vacuum character and positivity}\label{sec:positivity}

The next result uses the vacuum character alone. It allows negative nonintegral lowest weights and categorical dimensions of either sign.

\begin{corollary}\label[corollary]{cor:onechar}
Fix a vacuum character $f$. Among strongly rational VOAs for which no simple module other than the vacuum module has a vector of conformal weight zero, there are only finitely many isomorphism classes with $\chi_V=f$. In particular this holds among positive strongly rational VOAs.
\end{corollary}

\begin{proof}
We may suppose $f$ occurs. Its lowest exponent gives $c$. By hypothesis, in the expansion at infinity of $f(-1/\tau)$ the coefficient of $q^{-c/24}$ is precisely $S_{00}$. Thus $f$ determines the algebraic number
\[
                  \beta=S_{00}^{-2}=\sum_i d_i^2,
                  \qquad d_i=S_{0i}/S_{00}.
\]
Here we used symmetry and $S^2$ equal to charge conjugation. Each $d_i$ is a nonzero totally real algebraic integer. Indeed the dimension character makes $d_i$ an eigenvalue of the integral fusion matrix $N_i$. Since $d_i=d_{i^\vee}$ and $N_{i^\vee}=N_i^t$ by rigidity, $2d_i$ is an eigenvalue of the real symmetric integral matrix $N_i+N_i^t$. All its conjugates are therefore real.

In a number field containing all the $d_i$, the average of $\sigma(d_i)^2$ over all embeddings $\sigma$ is at least one. This follows from the arithmetic and geometric mean inequality and the nonzero integral norm. Summing over $i$ gives the rank bound
\[
 \rank\operatorname{Rep}(V)\le
 \frac{\operatorname{Tr}_{\Q(\beta)/\Q}(\beta)}{[\Q(\beta):\Q]},
\]
since averaging the conjugates of $\beta$ is independent of the field used. Apply \compref{thm:rankintro}{3}{Theorem~I.1.1}.
\end{proof}

\begin{corollary}\label[corollary]{cor:fewtwists}
Fix $C\in\Q_{\ge0}$ and $b\in\Z_{>0}$. Up to isomorphism there are only finitely many strongly rational VOAs such that
\begin{enumerate}
\item $c_{\rm eff}\le C$ and at most $b$ distinct twists occur on the simple modules,
\item the vacuum module is the only simple module containing a vector of conformal weight zero.
\end{enumerate}
There are computable bounds for the rank and the fusion multiplicities and a computable finite list of truncations containing and distinguishing the character vectors. For positive strongly rational VOAs one can just bound $c$ and the number of distinct twists.
\end{corollary}

\begin{proof}
Finiteness follows from \cref{thm:spectrum,cor:onechar}. For effectivity, compute a finite list containing the possible values of $S_{00}$ by \cref{thm:spectrum}, using the possible values of $c$ given by the first term of the vacuum character. Discard zeros. Take an integer $B\ge1$ bounding the absolute values of all conjugates of the resulting numbers $\beta=S_{00}^{-2}$. The rank is at most $B$ by the trace bound above. Also $|\sigma(d_i)|\le\sqrt B$ for all embeddings, since $\sigma(\beta)=\sum_i \sigma(d_i)^2$ with real summands before squaring. Each $d_i$ has degree at most $L=L(b)$ by \compref{lem:twistlevel}{21}{Lemma~I.3.5}. Its nonzero integral norm gives $|d_i|\ge B^{-(L-1)/2}$, whence $|S_{0i}|\ge B^{-L/2}$. The fusion matrices are unitarily diagonalized by $S$ with eigenvalues $S_{ji}/S_{0i}$ by the Verlinde formula \cite{HVer,DLN}. Thus every fusion multiplicity is at most $B^{L/2}$. Apply \compref{prop:effchars}{23}{Proposition~I.3.7}. For positive $V$ the second condition holds and $c_{\rm eff}=c$.
\end{proof}

\subsubsection{A test on any one Galois orbit}

Recall from \compref{lem:minprimary}{22}{Lemma~I.3.6} that $o$ denotes the label whose column gives the positive dimension character. For the VOA application put $p_i=\dim M^i_{h_{\min}}$. Then $S^2p=p$ by contragredience and $Sp>0$ by that lemma. We allow ties at the minimum weight.

A fusion category is \emph{pseudo-unitary} if its global dimension equals its Frobenius--Perron dimension. This does not specify a spherical structure. It is \emph{weakly integral} if its Frobenius--Perron dimension is an integer. For the sign and size of the categorical dimensions in this case see \cite[Remark 6.3 and Lemma 6.4]{DLN}. Write $\widehat\sigma$ for the permutation of the simple labels determined by $\sigma(S_{ij})=\pm S_{\widehat\sigma(i),j}$ with a sign depending only on $\sigma,i$, for $\sigma$ in the Galois group of the cyclotomic field of \compref{lem:twistlevel}{21}{Lemma~I.3.5}.

We first separate the part of a possible tie that comes from a weakly integral subcategory. We formulate the argument so that it also applies when the contragredient of the vacuum is not the vacuum.

\begin{lemma}\label[lemma]{lem:integralties}
Suppose the fusion coefficients of a braided fusion category are given by the Verlinde formula for a symmetric unitary matrix $S$ with nonzero vacuum row entries. Let $p$ be a column of nonnegative integers with $Sp>0$ and $S^2p=p$. Use $O=M^o$ for the simple corresponding to the Frobenius--Perron character, $f_i=\operatorname{FPdim}M^i$ and $F=\sum_i f_i^2$. Then $S_{io}=f_i/\sqrt F$, and
\[
              p_o=\sum_i f_i(Sp)_i/\sqrt F>0 .
\]
If $p_o=1$ and $X$ is a nonunit simple with $(\operatorname{FPdim}X)^2\in\Z$, then
\begin{equation}\label{eq:integralties}
                  \sum_i [X\boxtimes O:M^i]\,p_i=0 .
\end{equation}
For $p_o=1$ there is a largest fusion subcategory $\mathcal E$ in which \eqref{eq:integralties} holds for every nonunit simple. A fusion subcategory is contained in $\mathcal E$ as soon as its adjoint subcategory is.
\end{lemma}

\begin{proof}
The column ratios give $S_{io}=f_i S_{0o}$ and unitarity gives $|S_{0o}|=1/\sqrt F$. The sign follows from
\[
            p_o=(S^2p)_o=S_{0o}\sum_i f_i(Sp)_i .
\]
The sum is strictly positive and $p_o\ge0$, so $S_{0o}>0$.

Put $P=\bigoplus_i p_i M^i$. Fusion by $P\boxtimes O^\vee$ has positive definite matrix. Indeed $N_O^{\mathsf T}=N_{O^\vee}$ and its product with $N_P$ is unitarily diagonalized by $S$ with eigenvalues
\[
                       (Sp)_j S_{oj}/|S_{0j}|^2>0 .
\]
For any fusion subcategory $\mathcal E$ take the sum $R$ of the summands of $P\boxtimes O^\vee$ in $\mathcal E$, with their multiplicities. Fusion by $R$ in $\mathcal E$ is a principal submatrix by rigidity. In particular every character of the fusion ring of $\mathcal E$ takes $R$ to a totally positive algebraic integer.

Suppose $p_o=1$. The coefficient of the unit in $P\boxtimes O^\vee$ is one. Equation \eqref{eq:integralties} for $X$ says that the coefficient of $X$ is zero. Write $A$ for the fusion matrix of $P\boxtimes O^\vee$. We use the following observation. Its entries satisfy
\[
                     A_{ii}=A_{jj}=1,\quad i\ne j
                          \quad\Longrightarrow\quad A_{ij}=0.
\]
Indeed $|A_{ij}|<1$ by positive definiteness and the entries are integral. If two fusion subcategories have the stated property, every simple $i$ of the first and $j$ of the second has diagonal entry one by rigidity. Thus every nonunit summand of $M^i\boxtimes(M^j)^\vee$ has coefficient zero. These summands and the unit exhaust the simple objects of the join by the braiding. This proves existence of the largest subcategory. If the adjoint subcategory has the property, the diagonal entries throughout the original subcategory are one, giving the last assertion by the same observation with $j=0$.

Now let $\mathcal E$ be weakly integral. Its Drinfeld center is nondegenerate and weakly integral, and the braiding gives a fully faithful tensor embedding of $\mathcal E$ into it \cite[Section 2.3]{DMNO}. Take the positive spherical structure on the center \cite[Propositions 8.23 and 8.24]{ENO1}. Let $w_j$ be the squares of the entries of its normalized vacuum row. They are positive rationals of sum one \cite[Lemma 6.4]{DLN}. The Verlinde characters of the center restrict to characters of $\mathcal E$. Writing $\lambda_j$ for their values on $R$, we obtain
\[
                 \sum_j w_j\lambda_j=[R:\mathbf1]=p_o=1 .
\]
Average over the Galois group of a splitting field. Every $\lambda_j$ has average at least one by the arithmetic and geometric mean inequality and its nonzero integral norm. Equality requires $\lambda_j=1$. Thus all the $\lambda_j$ are one and $R=\mathbf1$.

Finally $X$ as in the statement generates a weakly integral subcategory. Indeed every simple $Y$ in it is a summand of a word in $X,X^\vee$. Under a field embedding the Frobenius--Perron dimension of the word changes at most by a sign, since $f_X^2\in\Z$. Each conjugate of a summand's dimension has modulus at most that dimension by the spectral radius of its fusion matrix. Equality in the triangle inequality therefore forces every summand's dimension to acquire the same sign as the whole word. Thus $(\operatorname{FPdim}Y)^2$ is a rational algebraic integer. Apply the preceding argument to this subcategory and use rigidity to read off the multiplicity of $X$ in $R$.
\end{proof}

\begin{lemma}\label[lemma]{lem:galtest}
In \cref{lem:integralties} suppose $p_o=1$, $S$ is cyclotomic with Galois acting by signed permutations of the rows, and $O$ is a unit of the integral fusion ring. Choose any one Galois orbit $\mathcal O$ of simple labels. Then $P=\sum_i p_i[M^i]$ equals $[O]$ if and only if $p_i=0$ for each $i\ne o$ with positive coefficient in at least one of the virtual classes
\[
              [M^a][(M^a)^\vee][O^\vee]^{-1},
                        \qquad a\in\mathcal O .
\]
The unit hypothesis means $\det N_O=\pm1$. It holds in particular if $o$ is a Galois translate of a simple current.
\end{lemma}

\begin{proof}
The eigenvalues $\lambda_j=(Sp)_j/S_{oj}$ of fusion by $P[O]^{-1}$ are positive, hence totally positive algebraic integers since the matrix is integral. Its diagonal entry at $a$ is the scalar product of $P$ with the indicated virtual class in the orthonormal simple basis. The term at $o$ contributes one. Under the test the remaining terms are nonpositive. Thus
\begin{equation}\label{eq:galmean}
 \sum_j w_j\lambda_j\le1,\qquad
            w_j=\frac{1}{|\mathcal O|}\sum_{a\in\mathcal O}|S_{aj}|^2 .
\end{equation}
The weights sum to one and are rational since Galois commutes with complex conjugation. Some can vanish, but $w_o>0$. Averaging as in \cref{lem:integralties} gives $\lambda_o=1$. Since $\lambda_o=\sum_i p_i f_i/f_o$ and $p_o=1$, this proves $P=[O]$. The converse is immediate.

Finally the determinant is the product of $S_{oj}/S_{0j}$. For a simple current the numerator row has entrywise the same absolute values as the vacuum row, by the permutation fusion matrix. Taking a Galois translate permutes these absolute values by symmetry and the column signs. Thus the integral determinant has absolute value one in the asserted case.
\end{proof}

\begin{proposition}\label[proposition]{prop:weakint}
Let $V$ be strongly rational with pseudo-unitary module category. Then all its categorical dimensions of simple modules are positive and $h_{\min}=0$. Every nonvacuum simple with integral squared Frobenius--Perron dimension has strictly positive lowest weight. There is a largest fusion subcategory whose nonvacuum simples all have strictly positive lowest weights. It contains every fusion subcategory with this property on its adjoint subcategory.

Choose any one Galois orbit $\mathcal O$ of simple labels. For positivity of $V$ it is necessary and sufficient to check strict positivity just for the simples of nonintegral squared Frobenius--Perron dimension occurring in
\[
               M^a\boxtimes(M^a)^\vee,\qquad a\in\mathcal O .
\]
In particular every strongly rational VOA with weakly integral fusion rules is positive.
\end{proposition}

\begin{proof}
Write $f_i=\operatorname{FPdim} M^i$. With $d_i$ as in \cref{cor:onechar}, $|d_i|\le f_i$ by the spectral radius of the fusion matrix, hence $|d_i|=f_i$ for every $i$ by equality of the sums of squares. Comparing the norms of columns $0,o$ of $S$ gives $|S_{0o}|=|S_{00}|$. Thus $f_o=1$ and $M^o$ is a simple current. By \compref{lem:minprimary}{22}{Lemma~I.3.6} its lowest weight is $h_{\min}\le0$. Dong, Sun and Wang \cite[Theorem 3]{DSW} show that any nonvacuum simple current has strictly positive lowest weight. Consequently $o=0$ and $p_o=1$ by CFT type. Now \cref{lem:integralties} excludes every nonvacuum simple with integral squared Frobenius--Perron dimension from the minimum. Since $O=V$, the largest subcategory in the lemma is exactly the one asserted here. The weakly integral case follows by \cite[Propositions 8.23 and 8.24]{ENO1} and \cite[Lemma 6.4]{DLN}.

Apply \cref{lem:galtest} with $O=V$, using \cite[Theorem II]{DLN}. We have already excluded the nonvacuum simples of integral squared Frobenius--Perron dimension, so this gives exactly the stated test.
\end{proof}

\subsubsection{Unitarity of four-point monodromy}

We next give a sufficient condition on the braided category alone which uses no arithmetic hypotheses. M\"oller and Rayhaun \cite[Proposition 3.10 and the discussion preceding it]{MR} give a condition on the modular data and ask about the implications of unitarity of the category. Dong, Sun and Wang \cite[Theorem 3 and Proposition 5.2]{DSW} prove strict positivity for nonvacuum simple currents, using four-point functions with a single channel. We use all the channels with external labels of minimum weight in a fusion subcategory. The argument works even when the ambient category has simple modules of negative weight.

\begin{theorem}\label{thm:unitary}
Let $V$ be strongly rational and let $\mathcal C$ be any fusion subcategory of $\operatorname{Rep}(V)$. Write $h_{\mathcal C}$ for the minimum of the lowest conformal weights in $\mathcal C$, including that of the vacuum module. The following conditions are equivalent.
\begin{enumerate}
\item Every nonvacuum simple object of $\mathcal C$ has strictly positive lowest weight.
\item The monodromy representations on the four-point channel spaces of \compref{sec:fusion}{15}{Section~I.3} are unitarizable whenever the four external labels belong to $\mathcal C$ and all have lowest weight $h_{\mathcal C}$.
\end{enumerate}
In particular \textup{(1)} holds if $\mathcal C$ is braided equivalent to a unitary braided fusion category or is weakly group-theoretical.
\end{theorem}

Here unitarizable means that there exists a positive definite Hermitian form preserved by continuation around $0$ and $1$ in the cross-ratio variable. We make no assumption on a Hermitian form on the VOA or its modules.

\begin{proof}
The monodromy condition holds for a unitary braided category, since the action on the morphism spaces is given by associativity and braid isomorphisms, and passing to dual spaces preserves unitarizability. It also holds under \textup{(1)}, when the only external label in question is the tensor unit.

Suppose the monodromy condition holds and put $h=h_{\mathcal C}\le0$. Take external states of weight $h$ at $1,z,0,\infty$, with labels in $\mathcal C$, and let $F(z)$ be the column of four-point functions over all channels as in \compref{eq:modulefour}{16}{(I.3.8)}. Since all intermediate weights are at least $h$, its orders at $0,1,\infty$ are at least $-h,-h,h$, respectively, by the expansions in \compref{lem:wr4}{19}{Lemma~I.3.3}. Now
\[
                         z^h(1-z)^h F(z)
\]
has nonnegative orders at $0,1$ and order at least $-h$ at infinity. Its squared norm in an invariant Hermitian form is single-valued, subharmonic and bounded at the three punctures. It therefore extends to a constant on the sphere. Some column is nonzero by taking two dual pairs with nonzero vacuum coefficient in the channel at $1$, using \compref{eq:pairingio}{15}{(I.3.3)}. Thus $h<0$ is impossible. With $h=0$ every column has constant norm and hence is locally constant, since the Laplacian of its squared norm is four times the squared norm of its derivative.

We use this constancy to construct a commutative algebra in $\mathcal C$. For an object $X$ put $H(X)=X_0$, the subspace of conformal weight zero. The universal intertwining operator for $X,Y$ gives a natural map
\[
       \mu_{X,Y}:H(X)\otimes H(Y)\longrightarrow H(X\boxtimes Y)
\]
by projection to weight zero. Explicitly, composition with $H(f)$ for $f:X\boxtimes Y\to M^i$ gives the coefficient of $z^0$ in the intertwining operator corresponding to $f$. This also defines the map by semisimplicity. The vacuum is a unit by the module and creation properties. Exchange of the two inputs is compatible with the braiding by \compref{eq:skewio}{15}{(I.3.2)}, since $e^{zL(-1)}$ does not change the weight-zero projection on nonnegatively graded outputs. To check associativity, compose the two iterated maps with all morphisms from the triple tensor product to simples, identifying the two bracketings by the associator. Pair the outputs with weight-zero vectors in the dual modules. On the interval $0<z<1$ these two evaluations are the limits of the same four-point function at $0$ and $1$. Indeed the terms of positive intermediate weight tend to zero in the respective expansions. The limits agree by constancy, proving associativity.

For simple objects in $\mathcal C$ write $p_i=\dim H(M^i)$ and put
\[
                 P=\bigoplus_i H(M^i)^*\otimes M^i .
\]
Under $H(X)=\operatorname{Hom}_{\mathcal C}(P,X)$, the maps $\mu_{X,Y}$ are induced by a coproduct $\Delta:P\to P\boxtimes P$. Namely $\Delta=\mu_{P,P}(\id_P,\id_P)$ and naturality gives $\mu_{X,Y}(f,g)=(f\boxtimes g)\Delta$. The unit of $H$ supplies a counit. Thus $P$ is a coassociative cocommutative coalgebra and $A=P^\vee$ a commutative associative algebra. The multiplicities of $A$ are $p_i$, since $p_{i^\vee}=p_i$. In particular it is connected, meaning $\dim\operatorname{Hom}_{\mathcal C}(V,A)=1$, and has trivial twist.

The pairing on $A$ given by multiplication followed by projection to the unit is nondegenerate. Indeed, dually consider $\Delta$ on the unique unit summand of $P$. Testing its component in the $i,i^\vee$ summands against $f:P\to M^i$, $g:P\to M^{i^\vee}$ and the evaluation to $V$ gives exactly the vacuum coefficient of the intertwining operator $\mathcal B_i$ of type $\binom{V}{M^i\,M^{i^\vee}}$ on the corresponding weight-zero vectors, up to a nonzero scalar. By \compref{eq:pairingio}{15}{(I.3.3)} this is a perfect pairing of the two multiplicity spaces. These are all the blocks of the copairing.

\emph{Why the weight-zero algebra is semisimple.}
The algebra object $A$ is simple. An ideal containing the unit is all of $A$. Any other ideal has zero projection to the unit by semisimplicity and connectedness, contradicting nondegeneracy unless the ideal is zero. Hence $A$ is exact by \cite[Theorem 7.1]{CSZ}. Since the tensor unit is projective, all $A$-modules are projective. Thus the module category is semisimple and so is the category of $A$-bimodules by \cite[Proposition 2.7]{DMNO}.

Write $\eta,m$ for the unit and product. The corresponding extension $B$ of $V$ is nonnegatively graded by construction, using \cite[Theorem 3.2 and Remark 3.3]{HKL} allowing a larger space in weight zero. With the $(-1)$-product we have
\begin{equation}\label{eq:freezero}
           B_0=H(A)=\operatorname{Hom}(P,A)
        \simeq \operatorname{End}_{A\text{-}A}(A\boxtimes A)^{\rm op}.
\end{equation}
Indeed the free bimodule on the unit is $A\boxtimes A$. An endomorphism is determined by its value on $\eta\boxtimes\eta$, which we write as
\[
        \widetilde f=(f\boxtimes\id_A)\operatorname{coev}_P
          \qquad(f:P\longrightarrow A).
\]
The corresponding endomorphism is $T_f=(m\boxtimes m)(\id_A\boxtimes\widetilde f\boxtimes\id_A)$. For the product $f*g=m(f\boxtimes g)\Delta$ in $B_0$, dualizing $\Delta$ reverses its two factors, so
\[
        \widetilde{f*g}=(m\boxtimes m)
             (\id_A\boxtimes\widetilde g\boxtimes\id_A)\widetilde f
              =T_g\widetilde f .
\]
This gives $T_{f*g}=T_gT_f$ and proves \eqref{eq:freezero}.

\emph{Why only the vacuum remains.}
An idempotent $b\in B_0$ satisfies $Tb=2b_{-1}Tb$ by translation and skew symmetry. Indeed $b_jb=b_jTb=0$ for $j\ge0$ by the weight bound and translation. Thus the iterate formula gives $b_{-1}^2Tb=(b_{-1}b)_{-1}Tb=b_{-1}Tb$, forcing $Tb=0$. By \compref{eq:vactrans}{55}{(I.7.1)} and connectedness, $\ker T$ in $B$ is the vacuum line.

Thus $0,\vac$ are the only idempotents of $B_0$. By semisimplicity choose a bimodule section $s$ of $m:A\boxtimes A\to A$. The nonzero idempotent $sm$ must be the identity by \eqref{eq:freezero}. Hence $m$ is an isomorphism, so $\operatorname{FPdim}A=1$ and $A=V$. This rules out every nonvacuum weight-zero summand in $\mathcal C$.

Finally, for a weakly group-theoretical braided fusion category the braid group images are finite by Green and Nikshych \cite[Theorem 7.2]{GNik}. Apply this to a direct sum of the external labels. The pure braid actions on the three input factors preserve the corresponding summands, and passage to the channel spaces and their duals preserves finiteness. Averaging gives the required invariant Hermitian forms.
\end{proof}

\section{Trace bounds for fusion products}\label{sec:fusiontemp}

For finiteness the values in \compref{eq:twovalues}{20}{(I.3.16)} sufficed. In applications to fusion subcategories we need the dependence on the temperature, with no constant factor in the trace inequality. We use the tensor power argument of \compref{prop:thermal}{12}{Proposition~I.2.3}. The difficulty is that the number of four-point channels can grow exponentially with the tensor power. The next estimate makes the loss in the order bound only linear. For unitarizable monodromy the estimate follows immediately from the maximum principle in \compref{lem:wr4}{19}{Lemma~I.3.3}, since tensor products preserve unitarity.

We recall the channel conventions of \compref{sec:fusion}{15}{Section~I.3}. Write $M^i_s$ for the space of conformal weight $s$, $i^\vee$ for the label of the contragredient and $\mathcal I_{ij}^p$ for the space of intertwining operators with inputs $M^i,M^j$ and target $M^p$. For homogeneous $a,b$ we index the coefficients by output weight as in \compref{eq:weightout}{15}{(I.3.1)},
\[
     \mathcal Y(a,z)b=\sum_s z^{s-\wt a-\wt b}\mathcal Y_s(a,b).
\] A nonzero vacuum intertwining operator $\mathcal B_i\in\mathcal I_{i\,i^\vee}^0$ fixes the contragredient pairing between the two modules by \compref{eq:pairingio}{15}{(I.3.3)}. We write $Y_i$ for the action on $M^i$ and $\vac^*$ for the vacuum coefficient on $V$.

For the four labels $i^\vee,i,j,j^\vee$ at $1,z,0,\infty$ put
\[
\begin{aligned}
 m_{ij}&=\sum_p(N_{ij}^p)^2, & m_4&=\max_i m_{ii},\\
 a_{ij}&=\min\{h_p\mid N_{i^\vee i}^pN_{jj^\vee}^p>0\},&
 b_{ij}&=\min\{h_p\mid N_{i^\vee j}^p>0\}.
\end{aligned}
\]
Thus $a_{ij}$ and $b_{ij}$ are the least intermediate weights at $1$ and $\infty$. For a channel system of dimension $d$, let $e_P$ be the order of the local monodromy at $P$ modulo scalars. The order estimate \compref{eq:channelcost}{18}{(I.3.12)} uses
\[
 \eta=\frac{d-1}{2}\max\left(0,1-\sum_{P=0,1,\infty}e_P^{-1}\right).
\]
One may take $\eta=0$ for a unitarizable system. Write $\eta_{ij}$ for the chosen constant of the four labels above and $\eta_4$ for the maximum over all quadruples.

\subsection{Orders for tensor powers of a monodromy representation}

For a multivalued column $F$ on the sphere punctured at $0,1,\infty$, let $\ord_P F$ be the least order of its entries at $P$. We use columns holomorphic away from the punctures with constant monodromy and Laurent series in a root of a local parameter, bounded below. Order is measured in the parameter itself. The least order is independent of the choice of constant basis.

\begin{lemma}\label[lemma]{lem:tensororder}
Let $\rho_1,\ldots,\rho_n$ be finite-dimensional representations of the fundamental group of $\mathbb P^1\setminus\{0,1,\infty\}$ whose local monodromy matrices have finite order. For $\rho_\nu$ use the number $\eta_\nu$ of \compref{eq:channelcost}{18}{(I.3.12)}. One may replace it by the maximum of the same numbers for its irreducible subquotients, using zero for unitarizable ones. Every nonzero column $F$ as above transforming by $\bigotimes_\nu\rho_\nu$ satisfies
\begin{equation}\label{eq:tensororder}
                       \sum_{P=0,1,\infty}\ord_P F
                                   \le\sum_{\nu=1}^n\eta_\nu .
\end{equation}
\end{lemma}

\begin{proof}
If using the refinement by irreducible subquotients, filter each representation and take the induced filtration of the tensor product. Pass to the first graded piece in which $F$ has nonzero image. This can only raise its orders.

\emph{A single cover.}
Choose $N\ge3$ divisible by the orders of all the local monodromy matrices. On the smooth projective Fermat curve $X$ use the map
\[
            x^N+y^N=1,\qquad z=x^N .
\]
This is a Galois cover of degree $D=N^2$, with $N$ points of ramification index $N$ over each puncture and no other ramification. Each pulled-back representation now gives a flat bundle $E_\nu$ on all of $X$, since the local monodromies have become trivial. The deck group acts on these bundles preserving their connections.

\emph{Where the projective orders enter.}
Fix one factor of rank $m$, write $E=E_\nu$, and let $e_P$ be its projective local order at $P$. We claim that the largest slope of a subbundle of $E$ is at most $D\eta_\nu$. Here the slope is degree divided by rank. In the unitary case $E$ is semistable of degree zero by Narasimhan--Seshadri \cite{NarSes}.

In general, every step $S$ of the Harder--Narasimhan filtration is invariant under the deck group by uniqueness. At a point $Q$ over $P$ the subgroup of inertia of order $N/e_P$ acts by scalars in a flat frame, since an inertia generator acts by local monodromy or its inverse. Thus the map to the Grassmannian describing $S$ in that frame depends only on $t^{N/e_P}$ in a parameter $t$ with inertia acting by rotations. Its derivative vanishes to order at least $N/e_P-1$. In other words the second fundamental form takes values in
\[
  (E/S)\otimes K_X(-B),\qquad
  B=\sum_P\sum_{Q\mid P}(N/e_P-1)Q .
\]
Riemann--Hurwitz gives
\[
 \deg K_X(-B)=N(N-3)-N\sum_P(N/e_P-1)
                      =D\left(1-\sum_P1/e_P\right).
\]

If the drop in slope at a proper nonzero step $S$ exceeded this degree, the displayed target would have largest slope less than the smallest slope of $S$. The second fundamental form would vanish. Then $S$ would be flat, impossible since every such step has positive degree in a bundle of degree zero. Listing the slopes with multiplicities, consecutive drops are therefore at most $\max(0,\deg K_X(-B))$. Subtracting their average, which is zero, from the first slope gives the claimed bound $(m-1)\max(0,\deg K_X(-B))/2$.

\emph{The section.}
The largest slope of $\bigotimes_\nu E_\nu$ is at most the sum of the largest slopes. Indeed refine the filtrations to stable factors. By \cite[Theorem 6.1]{Nitsure}, a stable factor is the extension of a unitary flat bundle off a common point with scalar residue minus its slope. Tensoring adds these scalar residues. Each irreducible summand of rank $r$ has the same scalar monodromy $e^{2\pi i\mu}$ around the point, where $\mu$ is the sum of the slopes. Thus $r\mu\in\Z$ by taking determinants around the puncture. The extensions with scalar residue $-\mu$ split accordingly and each has slope $\mu$ and is stable by part~\textup{(1)} of that theorem. This bounds each graded piece of the tensor filtration.

The pullback of $F$ is a meromorphic section of this tensor product. The degree of the saturated line it spans is the sum of its orders on $X$. Over $P$ the orders sum to $D\ord_P F$, and there are no other poles. Hence
\[
                D\sum_P\ord_P F\le D\sum_\nu\eta_\nu ,
\]
as asserted.
\end{proof}

In \compref{eq:channelcost}{18}{(I.3.12)} and throughout \compref{lem:wr4}{19}{Lemma~I.3.3}, \compref{prop:ioinj}{19}{Proposition~I.3.4}, and \cref{thm:fusionthermal} one may use the smaller of the original constant and the sum in \cref{lem:tensororder} for any tensor factorization of the channel representation. In particular a Deligne product of braided categories gives such factorizations even when the VOA itself is not a tensor product. When making this choice take the maximum defining $\eta_4$ after the same improvements.

\subsection{The trace inequality and its consequences}

\begin{proposition}\label[proposition]{prop:tensorio}
For any two simple modules $M^i,M^j$ of a strongly rational VOA set $E_{ij}=\eta_{ij}-a_{ij}-b_{ij}$. For every $n\ge1$ and total weights $u,v$, the map
\begin{equation}\label{eq:ioinj}
 ((M^i)^{\otimes n})_u\otimes ((M^j)^{\otimes n})_v\longrightarrow
 \bigoplus_{\boldsymbol p,\boldsymbol{\mathcal Y}}
      \bigoplus_{l\le 2u+2v+n E_{ij}}
                     \left(\bigotimes_{\nu=1}^n M^{p_\nu}\right)_l
\end{equation}
taking the output components of all tensor products of basis operators $\mathcal Y^\nu\in\mathcal I_{ij}^{p_\nu}$ at a common coordinate $1$ is injective.
\end{proposition}

\begin{proof}
Apply \compref{prop:ioinj}{19}{Proposition~I.3.4} with the tensor product of the channel systems. The intermediate weights at one and infinity are at least $na_{ij}$ and $nb_{ij}$, respectively. The continuation matrices for sums with fixed total external weights are the tensor products of the original ones, since weights in each label differ by integers. By \cref{lem:tensororder} the sum of the three orders of a nonzero column is at most $n\eta_{ij}$. Thus the proof of \compref{prop:ioinj}{19}{Proposition~I.3.4} applies with these three bounds. In the last step take the vacuum channel in each factor and use the tensor product of \compref{eq:pairinverse}{15}{(I.3.4)}, with $L(1)$ the sum over the factors.
\end{proof}

\begin{theorem}\label{thm:fusionthermal}
Let $M^i,M^j$ be simple modules of a strongly rational VOA and $Q_i(t)=\tr_{M^i} e^{-tL(0)}$. For every $t>0$,
\begin{equation}\label{eq:fusionthermal}
       Q_i(t)Q_j(t)\le
          e^{t(\eta_{ij}-a_{ij}-b_{ij})/2}
                                    \sum_p N_{ij}^p Q_p(t/2).
\end{equation}
\end{theorem}

\begin{proof}
For fixed total input weights $u,v$, every output weight $l$ in \eqref{eq:ioinj} satisfies
\[
                   e^{-t(u+v)}\le e^{ntE_{ij}/2}e^{-tl/2}.
\]
Thus the dimension of the source times $e^{-t(u+v)}$ is at most
\[
             \left(e^{tE_{ij}/2}\sum_pN_{ij}^p Q_p(t/2)\right)^n .
\]
As in \compref{eq:finitepowers}{13}{(I.2.5)}, first keep levels $0,\ldots,L$ in each input factor. The possible totals lie in $nh_i+\{0,\ldots,nL\}$ and $nh_j+\{0,\ldots,nL\}$, whatever the signs of the lowest weights. Summing costs at most $(nL+1)^2$. Taking $n$th roots and letting first $n$ and then $L$ tend to infinity gives \eqref{eq:fusionthermal}.
\end{proof}

By \compref{lem:unitaction}{25}{Lemma~I.4.2}, $\eta_{ij}=0$ as soon as either label belongs to a unitarizable fusion subcategory. Then also $a_{ij}=0$ by \cref{thm:unitary}, since $a_{ij}$ is taken over common summands. With $i=0$ this gives \compref{eq:modulethermal}{12}{(I.2.4)} for simple modules. With $i=j$ a simple current it gives $Q_i(t)^2\le Q_{i^2}(t/2)$, since both other intermediate labels are the vacuum. We will use the full inequality in \cref{prop:localcoeff}.

\begin{proposition}\label[proposition]{prop:localcoeff}
Let $V$ be strongly rational, $\mathcal D\subseteq\operatorname{Rep}(V)$ a fusion subcategory, and $f_i=\operatorname{FPdim}M^i$. Put
\[
               B=\max_{i\in\mathcal D}(\eta_{ii}-2a_{ii}),
\]
taking the maximum over simple labels. For every such $i$ and $t>0$,
\begin{equation}\label{eq:localtemp}
        Q_i(t)\le f_i\exp\left(\frac{\pi^2 c_{\rm eff}}{6t}
                                                   +\frac{Bt}3\right).
\end{equation}
In particular $h_i\ge-B/3$. For every weight $s$ occurring in $M^i$ we have
\begin{equation}\label{eq:localcoeff}
      \dim M^i_s\le\dim M^i_{\le s}
                \le f_i\exp\!\left(2\pi\sqrt{c_{\rm eff}(s+B/3)/6}\right).
\end{equation}
If $\mathcal D$ is unitary up to braided equivalence, one can take $B=0$. In general, if $h$ is a lower bound on the lowest weights in $\mathcal D$ and $m$ bounds $\sum_p(N_{ii}^p)^2$ there, one can take $B=(m-1)/2-2h$.
\end{proposition}

\begin{proof}
Let $P(t)$ be the maximum of $Q_i(t)/f_i$ over these simple labels. Since $a_{ii}=b_{ii}$ and $\sum_p N_{ii}^p f_p=f_i^2$, \eqref{eq:fusionthermal} gives
\[
      P(t)^2\le e^{Bt/2}P(t/2),\qquad
      \left(e^{-Bt/3}P(t)\right)^2\le e^{-B(t/2)/3}P(t/2).
\]
The second inequality has the form used for \compref{cor:thermal}{13}{Corollary~I.2.5}. Indeed $t\log P(t)-Bt^2/3$ can only increase on replacing $t$ by $t/2$, and its upper limit at zero is at most $\pi^2 c_{\rm eff}/6$ by \compref{eq:sasym}{13}{(I.2.6)}. This proves \eqref{eq:localtemp}. Letting $t$ tend to infinity gives the bound on $h_i$. Minimize $e^{ts}$ times the right side of \eqref{eq:localtemp}, taking a limit at an endpoint if necessary, to obtain \eqref{eq:localcoeff}.

In a unitary braided fusion category all the monodromies are unitarizable. By \cref{thm:unitary} every nonvacuum simple of $\mathcal D$ then has positive lowest weight. Hence $a_{ii}=0$. The general choice follows from $a_{ii}\ge h$ and \eqref{eq:tensororder}.
\end{proof}

For example, with $\mathcal D$ the whole category and $h=h_{\min}$ we can use $B=(m_4-1)/2-2h$. At $s=h+x$ this gives $s+B/3=x+(m_4-1)/6+h/3\le x+(m_4-1)/6$. Thus the estimate for $\dim M^i_{\le h+x}$ in \eqref{eq:localcoeff} holds with $x+(m_4-1)/6$ in place of $s+B/3$.

\section{Reconstruction from products in the VOA alone}\label{sec:bare}

In \compref{lem:recoverall}{34}{Lemma~I.4.7} we supplied a labeled ribbon category and the coefficients of intertwining operators. We now recover these data as well. A full table consists of the graded spaces of the VOA, the vacuum, the conformal vector and the products with both inputs and output in the indicated weights. An isomorphism of full tables respects all this structure. We use \cref{thm:onedegree} to start with fewer data.

\begin{theorem}\label{thm:barerecover}
Fix a real number $C$ and an integer $r\ge1$. Among strongly rational VOAs of central charge at most $C$ and rank at most $r$, the graded vector space, vacuum and degree $-1$ modes \eqref{eq:onedegree} of the VOA through weight
\[
                    n_0(C,r)=O_r(1+\max(C,0))
\]
determine the VOA up to isomorphism. There is a cutoff $K\le n_0$, depending only on $C,r$, with the following property. For any two VOAs in this class, every isomorphism of the indicated data through $n_0$ restricts through $K$ to a map extending uniquely to a VOA isomorphism. For rational $C$ both bounds are computable.
\end{theorem}

Modular inversion of the vacuum trace will give a weighted trace on the matrix blocks of all simple modules. To recover these modules we need low-weight states whose modes span the blocks. We prove the required density statement in \cref{sec:loopdensity} using a single coefficient of the four-point function \eqref{eq:alltest}. The obstacle is that a nonvacuum module may also have vectors of weight zero.

For a positive VOA read \cref{lem:pairedvac} and the coefficient test \eqref{eq:alltest}--\eqref{eq:onetest}, then the direct case of \cref{prop:loopdensity}. One can pass from there to \cref{sec:recovertable} with $u=0$. If the vacuum component in \eqref{eq:unittensor} is the only one with weight zero, the full proof of \cref{prop:loopdensity} still allows $u=0$. In the remaining case \cref{sec:shortact,sec:internalend} supply the additional pair of states used in \cref{prop:loopdensity}. The sharper bounds in \cref{lem:densitytwo} will be used separately.

\subsection{Simultaneous matrix coefficients on simple modules}

Two density arguments will use the same coefficient of a four-point function. The first separates the vacuum by its exponent. The second, in \cref{sec:loopdensity}, uses an extra pair of insertions when exponents overlap. We give the common test first.

\begin{lemma}\label[lemma]{lem:pairedvac}
Let $M^i,M^j$ be simple modules of a strongly rational VOA. Consider the vacuum iterate at $1$,
\begin{equation}\label{eq:crossvac}
 \big(v,Y_i(\mathcal B_{j^\vee}(a',1-z)b,z)a\big),
 \qquad a\in M^i,\quad a'\in M^{j^\vee},\quad
                   b\in M^j,\quad v\in M^{i^\vee}.
\end{equation}
On expanding at zero we may choose bases
\[
        I_\alpha^k\in\mathcal I_{ji}^k,\qquad
        J_\alpha^k\in\mathcal I_{j^\vee k}^i
\]
so that the resulting sum has coefficient one on $J_\alpha^k I_\alpha^k$ for every $k,\alpha$ and zero on the other pairs. Conversely the coefficient of the vacuum channel on returning from a product $JI$ through $k$ to $1$ is a nondegenerate bilinear pairing of these two fusion spaces.
\end{lemma}

\begin{proof}
Under the adjunction
\[
  \operatorname{Hom}(j^\vee\boxtimes(j\boxtimes i),i)
                   \simeq\End(j\boxtimes i)
\]
the vacuum contraction corresponds to a nonzero scalar multiple of the identity by the duality triangle. The products through $k$ give its matrix block on the $k$-multiplicity space, with $I$ giving a row and the morphism corresponding to $J$ under rigidity giving a column. This proves the first assertion. In the other direction precompose with the coevaluation in $j^\vee\boxtimes j$ and take the trace on $i$. This picks out just the vacuum coefficient times a nonzero constant. Under adjunction it takes the categorical trace on $j\boxtimes i$, hence on each block the ordinary trace times the nonzero categorical dimension of $k$. In the bases of the first assertion $J_\beta^k I_\alpha^k$ gives a matrix unit up to a common nonzero scalar. Its trace on the multiplicity space is therefore that scalar times $\delta_{\alpha\beta}$. This gives the second assertion. In particular on each block the two tensors are inverses up to a nonzero scalar.
\end{proof}

\emph{Testing one component.}
Fix an output label $k$ and take a nonzero tensor
\[
        X=\sum I\otimes b\otimes u,\qquad
       I\in\mathcal I_{ji}^k,\quad b\in M^j_s,\quad u\in M^i_t ,
\]
in the direct sum over labels $j,i$ and weights $s,t$. Take the $I$ from fixed bases. Choose a nonzero component with labels $j_*,i_*$ and weights $s_*,t_*$, with $s_*$ maximal for these labels. For $a'\in M^{j_*^\vee}_A$, $A\le s_*$, $v\in M^{i_*^\vee}_{t_*}$ and $J\in\mathcal I_{j_*^\vee k}^{i_*}$ use
\begin{equation}\label{eq:alltest}
                 f_J(z)=\sum z^{s+t}
                       \big(v,J(a',1)I(b,z)u\big).
\end{equation}
At zero the coefficient of $z^l$ is $\big(v,J(a^\prime,1)\sum I_l(b,u)\big)$, with $I_l$ denoting projection of the product at $1$ to weight $l$. At one consider just the channel in which $a',b$ fuse through the vacuum label. Its coefficient of $(1-z)^{-A-s_*}$ is
\begin{equation}\label{eq:onetest}
       \sum c(J,I)\,\vac^*\mathcal B_{j_*^\vee}(a',1)b\,(v,u)
\end{equation}
on the chosen component, with $c(J,I)$ the pairing in \cref{lem:pairedvac}. Indeed the vacuum label forces $j=j_*$ and $i=i_*$. Maximality of $s_*$ then forces $s=s_*$ and intermediate weight zero. The pairing with $v$ forces $t=t_*$.

For some choice of $J,a',v$ this coefficient is nonzero. Varying $J$ selects any one basis element $I$ by nondegeneracy. Taking $a'=L(1)^q a_0$ for $a_0\in M^{j_*^\vee}_{s_*}$ and $q\ge0$ recovers the pairing with $a_0$ by \compref{eq:pairinverse}{15}{(I.3.4)}. This tests the chosen tensor against all dual vectors.

\emph{Transposing the test.}
We use the rotation isomorphism $\mathcal R:\mathcal I_{ji}^k\to\mathcal I_{i\,k^\vee}^{j^\vee}$ of \compref{eq:rotatetest}{16}{(I.3.7)}. In our notation, for $v'\in M^{k^\vee}$ and $E=L(1)$ it gives
\[
 (v',I(b,1)u)
 =e^{\pi i(\wt v'-\wt b)}
   \big((\mathcal R I)(e^E u,1)e^{-E}v',b\big).
\]
Thus transposing the map from $b$ to the matrix of $I(b,1)$ gives the product on $u,v'$ up to independent invertible changes on the three vectors. These changes preserve each space of weights at most a given cutoff, since $E$ lowers weights.

\emph{The rank-two case.}
Suppose $M$ is the only simple module other than $V$, and put $\theta=e^{2\pi i h_M}$. By self-duality $M^2=V+l M$ for a nonnegative integer $l$. For $d_M=S_{M0}/S_{00}$ we have $d_M^2=1+ld_M$, $S_{MM}=-S_{00}$ by $S^2=1$, and the balancing equation below. Together they give
\begin{equation}\label{eq:ranktwist}
             l\in\{0,1\},\qquad -\theta^2=1+ld_M\theta
\end{equation}
with $\theta$ of order four or five, respectively. Indeed every conjugate of $ld_M$ has absolute value at most two. For $l\ge1$ the discriminant $l^2+4$ is not a square and the positive root for $d_M$ is greater than $l$. Thus $l=0$ or $1$. For $l=0$ we have $\theta^2=-1$. For $l=1$, substituting $d_M=-\theta-\theta^{-1}$ gives $1+\theta+\theta^2+\theta^3+\theta^4=0$.

For any fixed finite list of simple ordinary modules, \compref{lem:traceweight}{37}{Lemma~I.5.2} gives all matrix blocks at once by evaluation at $1$. We now bound the weights of the states needed to do this.

\begin{lemma}\label[lemma]{lem:densitytwo}
Let $V$ be strongly rational with minimum weight $h=h_{\min}$. Let $I$ be a nonempty set of simple labels and put
\[
             d=\max_{i\in I}\sum_{j\in I,k}N_{j j^\vee}^k N_{i^\vee k}^{i^\vee}.
\]
For $a\ge h$ the map
\begin{equation}\label{eq:uniformdensity}
 V_{\le B(a)}\ \longrightarrow\ \bigoplus_{i\in I}\End(M^i_{\le a}),\qquad
 w\longmapsto \big(\proj_{\le a}Y_i(w,1)|_{M^i_{\le a}}\big)_{i\in I}
\end{equation}
is onto with the following cutoffs by conformal weight.
\begin{enumerate}
\item Suppose for $i,j\in I$ every nonvacuum summand $p$ of $i^\vee j$ satisfies
\begin{equation}\label{eq:separatevac}
                    h_p>0\qquad\text{or}\qquad h_p+h_i-h_j\notin\Z .
\end{equation}
Then take $B(a)=4d(a-h)+\binom d2$.
\item In particular for positive $V$ take $B(a)=4da+\binom d2$, with any $I$, including all labels.
\item If $V$ has exactly two simple modules we may take both labels and $B(a)=12(a-h)+3$.
\end{enumerate}
\end{lemma}

\begin{proof}
By duality it suffices to show injectivity of
\begin{equation}\label{eq:vacprod}
  \bigoplus_{i\in I} M^i_{\le a}\otimes (M^i)'_{\le a}
     \ \longrightarrow\ V_{\le B(a)},\qquad
       b\otimes u\longmapsto \proj_{\le B(a)}\mathcal B_i(b,1)u .
\end{equation}
This is \compref{eq:rotatetest}{16}{(I.3.7)} for the module actions, since each $\mathcal I_{i\,i^\vee}^0$ has basis $\mathcal B_i$ up to scalar.

Assume there is a nonzero kernel tensor. In \textup{(1)} and \textup{(2)} take the largest first weight $s_*$ in it and choose a label $i$ and second weight $t_*$ giving a nonzero component there. In \textup{(3)} choose $i=M$ whenever the tensor has a nonzero component in the $M$ summand of \eqref{eq:vacprod}, and $i=0$ otherwise. Then maximize $s_*$ within label $i$ and choose $t_*$ as before. For $a'\in(M^i)'_A$, $A\le s_*$, and $v\in M^i_{t_*}$ the test \eqref{eq:alltest} becomes
\begin{equation}\label{eq:singlevac}
             f(z)=\sum_{b,u}z^{s+t}
                \big(v,Y_{(M^i)'}^{\rm op}(a',1)\mathcal B_j(b,z)u\big).
\end{equation}
Here $j$ is the label of $b$, and the opposite action takes $(M^i)'\times V$ to $(M^i)'$. At zero all powers through $B(a)$ vanish by \eqref{eq:vacprod}.

For each fixed $j$, include all the channels of \compref{eq:modulefour}{16}{(I.3.8)} in the sum with the same multipliers $z^{s+t}$. These sums transform by constant matrices under monodromy. Indeed the two generating loops see only the labels, since within each label the weights differ by integers, and the extra multipliers have the same monodromy for fixed $j$. Thus $f$ belongs to a continuation-stable space of dimension at most $d$ by counting the channels at zero. In \textup{(3)} this is at most three by \eqref{eq:ranktwist}, one for $j=0$ and at most two for $j=M$. With $h=h_{\min}$ every branch has orders at least
\[
                   h,\qquad h-2a,\qquad h-2a
\]
at $0,1,\infty$, respectively. In particular the order bound at infinity uses $h+s-t_*-(s+t)$. If $f\ne0$, include it in a basis of this space of dimension $p\le d$. The sum of the basis orders at the three punctures minus $\binom p2$ is at most zero by \compref{eq:sphereorders}{17}{(I.3.9)}, but strictly greater than
\[
             B(a)+(3p-1)h-4pa-\binom p2\ \ge\ -(p+1)h\ge0 .
\]
Here $a-h\ge0$ and $h\le0$. Thus $f=0$.

We now isolate \eqref{eq:onetest} at $1$. In \textup{(1)} and \textup{(2)} a contribution through label $p$ would require
\[
              h_p+n=s-s_*\le0,\qquad
              s-s_*\equiv h_j-h_i\pmod{\Z}
\]
for some integer $n\ge0$, including the Taylor orders of the regular factors. Thus \eqref{eq:separatevac} excludes every nonvacuum label.

In \textup{(3)} with $i=M$, terms with $j=0$ have integral powers, whereas $-A-s_*\equiv-2h_M$ is nonintegral by \eqref{eq:ranktwist}. For $j=M$ the nonvacuum channel misses the desired power by $h_M$ modulo $\Z$. If $i=0$ only $j=0$ occurs. In every case the coefficient is exactly \eqref{eq:onetest}, nonzero for suitable $a',v$ since the space of choices of $J$ is spanned by the opposite action. This contradicts $f=0$.
\end{proof}

\subsection{Separating the vacuum in the full matrix problem}\label{sec:loopdensity}

Return to the tensor $X$ used in \eqref{eq:alltest}, with arbitrary fixed output label $k$. We want one cutoff that works for all the input labels and multiplicities at once. Put $f_i=\operatorname{FPdim}M^i$ and $F=\operatorname{FPdim}\operatorname{Rep}(V)=\sum_i f_i^2$ and fix $H\ge\max(2,\max_i|h_i|)$. We will have either three or five punctures. For $s=3,5$ take integers $D_s$ and functions $L_s$ as follows.
\begin{equation}\label{eq:shortiter}
  D_s\ge F^{s/2},\qquad
  L_s(a)=(3sD_s+1)a+(s-2)\binom{D_s}{2} .
\end{equation}
Here and through the end of this paper $L$ denotes an affine function of a weight cutoff. The level bound denoted by $L(b)$ in \cref{sec:small} will no longer be needed in this notation.
Here and below write $L=L_5$, with the option of taking $L=L_3$ when $V$ is positive. The bound on $D_s$ comes from a trace in the fusion ring. For a label $x$ let $N_x$ denote multiplication by its class. For $s\ge2$,
\[
       \tr(N_{x_1}\cdots N_{x_s})\le F^{s/2}.
\]
Indeed, by commutativity take $f_{x_1}$ largest. The diagonal entry at $i$ is the multiplicity of $x_1^\vee$ in $x_2\boxtimes\cdots\boxtimes x_s\boxtimes i\boxtimes i^\vee$ by rigidity. It is at most $f_i^2 f_{x_2}\cdots f_{x_s}/f_{x_1}\le f_i^2 F^{(s-2)/2}$. Sum over $i$.

We use the following consequence of \compref{eq:sphereorders}{17}{(I.3.9)} in the density and reconstruction arguments. Consider a function as in \compref{lem:orders}{17}{Lemma~I.3.2}\textup{(1)} with at most $s$ punctures, $s=3$ or $5$, and scalar continuation space of dimension $d\le D_s$. For $a\ge0$ suppose every branch has order at least $-3a$ at every puncture. Then a branch of order greater than $L_s(a)-4a$ at any one puncture forces vanishing. Indeed, include this branch in the basis at that puncture. If it were nonzero the sum of all the basis orders would be greater than
\begin{equation}\label{eq:loopcost}
              L_s(a)-4a-3a(sd-1)\ge (s-2)\binom d2 ,
\end{equation}
contradicting \compref{eq:sphereorders}{17}{(I.3.9)}.

\emph{What is needed at weight zero.}
Let $\mathcal Y_{k^\vee,k}$ denote the product with one component for each simple output and each basis intertwining operator. For a number $a_*\ge H$ consider the condition
\begin{equation}\label{eq:unittensor}
 \mathbf1\ \in\
 \operatorname{span}\{\proj_{0}\mathcal Y_{k^\vee,k}(x',1)x:
        x'\in M^{k^\vee}_{\le a_*},\ x\in M^k_{\le a_*}\},
\end{equation}
where the projection keeps weight zero in \emph{all} outputs. The vector on the left is the vacuum in the component $\mathcal B_{k^\vee}$ and zero in every other component. If no nonvacuum summand of any $k^\vee\boxtimes k$ contains vectors of weight zero, dual lowest vectors suffice with $a_*=H$. We construct the required pairs in general in \cref{sec:internalend}.

\begin{theorem}\label{prop:loopdensity}
Let $V$ be strongly rational and take $D_s,L_s,L,H$ as in \eqref{eq:shortiter}. For positive $V$ take any $a\ge H$. In general take $a\ge a_*\ge H$ where \eqref{eq:unittensor} holds for every label. One such $a_*$ is given in \eqref{eq:unitall}. Put $B(a)=L(a)-4a$. For every simple output $M^k$ the map
\begin{equation}\label{eq:allinput}
 \bigoplus_{j,i}\mathcal I_{ji}^k\otimes M^j_{\le a}\otimes M^i_{\le a}
       \longrightarrow M^k_{\le B(a)},\qquad
 I\otimes b\otimes u\longmapsto\proj_{\le B(a)}I(b,1)u
\end{equation}
is injective. Equivalently, for each $j$ and any choice of bases of the intertwining spaces the map
\begin{equation}\label{eq:alldensity}
 \begin{aligned}
 M^j_{\le B(a)}&\longrightarrow
   \bigoplus_{i,k,\alpha}\operatorname{Hom}_{\C}
                   (M^i_{\le a},M^k_{\le a}),\\
 b&\longmapsto\big(\proj_{\le a}I_\alpha^k(b,1)|_{M^i_{\le a}}\big)_{i,k,\alpha}
 \end{aligned}
\end{equation}
is surjective, where $\alpha$ ranges over a basis of $\mathcal I_{ji}^k$ for each $i,k$. In particular \eqref{eq:uniformdensity} holds for all simples with this cutoff.
\end{theorem}

Here one fixes a single output module in \eqref{eq:allinput}, allowing cancellation across all input weights, labels and fusion multiplicities. In \compref{prop:ioinj}{19}{Proposition~I.3.4} one uses all outputs, with the smaller cutoff used in \cref{prop:tensorio,thm:fusionthermal}.

\begin{proof}
By \compref{eq:rotatetest}{16}{(I.3.7)} the transpose of \eqref{eq:alldensity} is \eqref{eq:allinput} with output $j^\vee$, up to the indicated invertible changes. Taking $j=0$ gives \eqref{eq:uniformdensity}. We need only prove injectivity of \eqref{eq:allinput}.

Take a nonzero kernel tensor. In \eqref{eq:alltest} choose $s_*$ maximal over all labels, then $J,a',v$ making \eqref{eq:onetest} nonzero. Write $f_{J,p}$ for the contribution to $f_J$ through label $p$ at $1$. We shall show that $f_J$ vanishes. For positive $V$ this already leads to a contradiction. In general we show in addition that its vacuum part $f_{J,0}$ vanishes separately.

\emph{The direct test.}
At zero the initial branch of $f_J$ has order greater than $B(a)$ by the kernel hypothesis, since the coefficient at $z^l$ only uses the sum of the output vectors of weight $l$. By \compref{eq:modulefour}{16}{(I.3.8)} every branch has order at least $-3a$ at each puncture. The lower bounds are $h_{\min}$ at zero, $h_{\min}-s-A$ at one and $h_{\min}-t_*-t$ at infinity, term by term.

For fixed $j,i$ and basis element $I$, all the terms with these data start in the same channel $J,I$. The multipliers $z^{s+t}$ have common monodromy since the levels are integers. Counting all possible continuations of each such sum gives the dimension bound
\[
  \sum_{j,i}N_{ji}^k\dim\operatorname{Hom}
           (j_*^\vee\boxtimes j\boxtimes i,i_*)
  \ =\ \tr(N_{k^\vee}N_{j_*}N_{i_*})\ \le\ F^{3/2} .
\]
Indeed, for fixed $i$ the sum over $j$ is the dimension of the Hom space from $k\boxtimes i^\vee$ to $j_*\boxtimes i_*\boxtimes i^\vee$, by rigidity. This gives the stated diagonal sum. Apply \eqref{eq:loopcost} with the $s$ used in $L=L_s$. There are at most $s$ punctures and $F^{3/2}\le D_s$ in either case, giving $f_J=0$.

For positive $V$ the proof ends here. Indeed a contribution to $(1-z)^{-A-s_*}$ would require an intermediate weight at most $s-s_*\le0$. Only the vacuum contributes, in contradiction to \eqref{eq:onetest}.

\emph{Separating channels with the same exponent.}
If several channels can contribute to that power we will use two more fields to separate them. The multipliers we need are
\[
                   \sigma_{mp}=\frac{S_{mp}S_{00}}{S_{m0}S_{0p}} .
\]
To obtain row $m$, use \eqref{eq:unittensor} with $k=m^\vee$. Thus $x^\prime$ has label $m$ and $x$ has label $m^\vee$. For each homogeneous pair $x^\prime,x$ apply to the output of $J$ the module operator
\begin{equation}\label{eq:extraprobe}
           Y_{i_*}\big(\mathcal B_m(x',y'-y)x,y\big)
\end{equation}
initially with $y'>y$ larger than the finite positions and $y'-y$ small. The resulting function of $z$ still vanishes. Indeed, for $l\le B(a)$ the sum $\sum I_l(b,u)$ is already zero in $M^k_l$ before applying $J$ or either additional field. Thus the initial branch at zero still has order greater than $B(a)$. At either new puncture $y,y'$ the bound $-3a$ follows from the same collision estimate, since the new weights are at most $a$. The other three bounds are unchanged. In particular, at infinity put the field at $z$ outermost. If the remaining fields have output weight $l$, its matrix coefficient has power $z^{t_*-s-l}$ before multiplication by $z^{s+t}$. The order is therefore $l-t_*-t\ge-3a$, independently of the two extra weights. In the preceding count the Hom space now has two additional source factors $m\boxtimes m^\vee$ on the left. The trace now contains two more factors $N_m N_{m^\vee}$, giving a bound $F^{5/2}\le D_5$. Apply \eqref{eq:loopcost} with five punctures. Since $y,y'$ vary in an open set the vanishing persists under continuation in all positions.

For the continuation with two additional fields, we use convergence and associativity for products of intertwining operators \cite[Theorems 3.5, 3.7 and Remark 3.8]{HDiff}. More explicitly, pass to an ordered product by reassociation. Each exchange of adjacent insertions uses the four-point change of basis on the two adjacent operators of \compref{sec:fusion}{15}{Section~I.3}. One can first make it with the other intermediate weights fixed and the remaining positions outside the exchange disk, then sum by convergence and continue. Thus continuation acts on the channels independently of the input vectors. The expansions at collisions and at infinity have rational powers, so the local determinant multipliers used for the Wronskian have finite order.

With $1,z$ close together, move $y$ once around a disk containing just these points and return. Choose the direction giving the double braiding $c_{p,m^\vee}c_{m^\vee,p}$ when the disk has label $p$. For each homogeneous pair extract the coefficient of $(y'-y)^{-\wt x'-\wt x}$ with $y$ fixed. This selects weight zero in the collision at $y$. Combine the coefficients as in \eqref{eq:unittensor} to retain precisely the vacuum, even if other labels contain weight zero.

Before the motion the additional pair also fused through the unit. Thus by naturality and the hexagons the resulting endomorphism of $p$ is the partial trace of the double braiding, normalized to give the identity without motion. It acts by the same scalar in every multiplicity slot. Write $d_j=S_{j0}/S_{00}$ for the categorical dimension. Taking the trace on $p$ gives the scalar
\[
  \frac{\operatorname{tr}_{\rm cat}(c_{p,m^\vee}c_{m^\vee,p})}
       {d_{m^\vee}d_p}
    =\frac{S_{mp}/S_{00}}{d_m d_p}=\sigma_{mp}
\]
by \cite[Theorem 3.10 and its proof]{DLN}. The dual on the moving label accounts for the dualized first argument in that trace formula. Continue the resulting identity back to the initial positions.

Applying this operation to the zero functions gives, for every $m$,
\[
                         \sum_p\sigma_{mp} f_{J,p}(z)=0 ,
\]
and the matrix $(\sigma_{mp})$ is invertible since it is obtained from $S$ by scaling rows and columns by nonzero numbers. In particular $f_{J,0}=0$, which contradicts \eqref{eq:onetest}. This proves injectivity in general.
\end{proof}

\subsection{A uniform length bound in a fusion category}\label{sec:shortact}

We need to reach every vector in a column of intertwining operators in a number of steps independent of the weight multiplicities. The problem is to pass from an action on $Q$ to the action on $Q\boxtimes X$ when $X$ is simple but need not be invertible. Two steps let us remove a copy of the unit from the second factor. By choosing which dual to tensor with first, we can arrange that these copies account for a fixed fraction of the dimension. It suffices to reach more than half the dimension. We will apply the same estimate to the annihilator with the transposed action.

We use just semisimplicity of the underlying category, rigidity and Frobenius--Perron dimensions. Write $f_X=\operatorname{FPdim}X$ and $\mathbf1$ for the tensor unit. In this subsection $\vee$ denotes the dual used in the indicated contraction or adjunction. For simple objects the left and right duals are isomorphic by semisimplicity. An action of $B$ on $Q$ means a morphism $B\boxtimes Q\to Q$, with no relations imposed. On $Q\boxtimes X$ it acts on the first factor. Write $BU$ for the image of the action on a subobject $U$, and $B^nU$ for the image after $n$ steps.

\begin{theorem}\label{thm:shortact}
Let $\mathcal D$ be a fusion category of Frobenius--Perron dimension at most an integer $R\ge2$. Suppose an action of $B$ on $Q\ne0$ satisfies the following conditions.
\begin{enumerate}
\item Some map $\mathbf1\to B$ acts as the identity, and $BU=Q$ for every nonzero subobject $U\subset Q$.
\item For every simple $Y$ the maps $Q\to Q\boxtimes Y$ commuting with the action are zero for $Y\ne\mathbf1$, and scalar for $Y=\mathbf1$.
\end{enumerate}
Put $\rho=R-1$ and let $j_R$ be the least positive integer with $(1-1/\rho)^{j_R}\le1/2$. Set
\begin{equation}\label{eq:wordlength}
                    n(R)=4\big\lfloor \rho^{j_R/2}\big\rfloor .
\end{equation}
Then for every simple $X$ and every nonzero $U\subset Q\boxtimes X$,
\[
                    B^{n(R)}U=Q\boxtimes X .
\]
Assuming \textup{(1)}, a sufficient condition for \textup{(2)} is that some family of maps $\mathbf1\to B$ induce endomorphisms of $Q$ with common kernel isomorphic to $\mathbf1$.
\end{theorem}

\begin{proof}
For the last assertion, a commuting map takes the common kernel to its tensor product with $Y$. Its restriction there determines it by \textup{(1)}. This gives \textup{(2)} by simplicity of the unit.

Write $q=f_Q$. For $U\subset Q\boxtimes Z$ its \emph{support} is the smallest $Z'\subseteq Z$ with $U\subseteq Q\boxtimes Z'$. It is the image of the contraction $Q^\vee\boxtimes U\to Z$. Thus full support is preserved on tensoring on the right and on projecting the second factor onto a quotient. The subobjects $B^jU$ increase by the identity action and have the same support as $U$, since $B$ acts only on the first factor.

\emph{Removing a copy of the unit.}
Suppose $U$ has full support in $Z$, and $\pi:Z\to\mathbf1$ is nonzero. Write $p=\id_Q\boxtimes\pi$. Then
\begin{equation}\label{eq:losscopy}
       p(BU)=Q,\qquad
       B^2U\cap\ker p\ \text{has full support in }\ker\pi .
\end{equation}
The first assertion follows from $p(U)\ne0$ and \textup{(1)}. For the second let $Z'$ be the indicated support. Modulo $Q\boxtimes Z'$ the inclusion of $B^2U$ factors through $p$ by a map
\[
                       Q\longrightarrow Q\boxtimes(Z/Z').
\]
It commutes with $B$. Indeed after precomposition with the epimorphism $\id_B\boxtimes p|_{BU}$, both composites are the action on $B\boxtimes BU$ followed by projection modulo $Q\boxtimes Z^\prime$. Its image has full support since it contains the image of $U$. By \textup{(2)} this map must be $\id_Q\boxtimes v$ for a morphism $v\colon\mathbf1\to Z/Z'$. Full support makes $v$ epic, so $Z/Z'$ is a single copy of the unit. Thus $Z'=\ker\pi$.

\emph{Removing a fixed fraction.}
For $U$ of full support in $Z\ne0$ consider the fraction of the dimension still missing after $t$ actions,
\[
        d_t(U,Z)=1-\frac{f_{B^tU}}{q f_Z}.
\]
Set $d_t(0,0)=0$ for the terminal case. Tensoring on the right by any nonzero object preserves the fraction, since this exact functor carries every $B^tU$ onto the corresponding subobject for the tensored pair. For a decomposition $Z=\mathbf1\oplus Z'$ take $U'=B^2U\cap(Q\boxtimes Z')$. By \eqref{eq:losscopy} it has full support in $Z'$, and
\begin{equation}\label{eq:actchain}
             f_Z\,d_{t+2}(U,Z)\le f_{Z'}\,d_t(U',Z').
\end{equation}
Indeed $B^{t+2}U$ projects onto $Q$ and contains $B^tU'$ in the kernel. If $Z'=0$ the right side is zero.

If $X=\mathbf1$, one action suffices by \textup{(1)}. Otherwise start with $Z=X$ and the given $U$, which has full support since $X$ is simple. At the start of every round $Z$ will have no unit summand. Thus we can use
\[
                  \sum_{Y\ne\mathbf1} f_Y^2\le R-1=\rho
\]
where the sum runs over simple labels. Choose a label $Y\ne\mathbf1$ maximizing $[Z:Y]/f_Y$. Its multiplicity $m$ satisfies $m/f_Y\ge f_Z/\rho$ by summing $[Z:Y]f_Y$ over the labels. Tensor on the right by $Y^\vee$ and remove all $m$ copies of the unit in $Z\boxtimes Y^\vee$ one at a time. The remaining object $\widetilde Z$ again has no unit summand. For the resulting pair $\widetilde U,\widetilde Z$, iteration of \eqref{eq:actchain} gives
\begin{equation}\label{eq:actiongap}
  d_{t+2m}(U,Z)
       \le \frac{f_{\widetilde Z}}{f_Z f_Y}\,d_t(\widetilde U,\widetilde Z),
   \qquad \frac{f_{\widetilde Z}}{f_Z f_Y}
       =1-\frac{m}{f_Z f_Y}\le 1-\frac1\rho .
\end{equation}

Run at most $j_R$ rounds, stopping if nothing remains. To count the actions, let $s$ be the number of copies removed so far. As $f_Y\le\sqrt\rho$ for each nonunit simple, one round gives
\[
             s+m+f_{\widetilde Z}=s+f_Z f_Y\le \sqrt\rho\,(s+f_Z).
\]
Start from $s=0$, $f_X\le\sqrt\rho$. Just before the last round $s+f_Z\le\rho^{j_R/2}$. In that round $m\le f_Z$ since $m f_Y\le f_Z$ and $f_Y\ge1$. Hence at most $\lfloor\rho^{j_R/2}\rfloor$ copies are removed in all. Each costs two actions. Put $t=n(R)/2$ and pad shorter products with the identity. Reading \eqref{eq:actiongap} backwards gives
\[
                    d_t(U,X)<1/2 .
\]
Indeed, if any object remains then its subobject has full support, so its missing fraction is strictly less than one. Each round contributes a factor at most $1-1/\rho$. If nothing remains the missing fraction is zero.

\emph{The other half.}
Use a left dual with evaluation $Q^\vee\boxtimes Q\to\mathbf1$. Transposition gives a right action $Q^\vee\boxtimes B\to Q^\vee$ by pairing against the action on $Q$. It satisfies the same hypotheses in the category with reversed tensor product. For \textup{(1)}, if $S\subset Q^\vee$ is nonzero and $SB$ is proper, its nonzero annihilator $K\subset Q$ satisfies $S(BK)=0$ under evaluation. This contradicts $BK=Q$. The identity transposes to the identity. For \textup{(2)} the adjunctions
\[
 \operatorname{Hom}(Q^\vee,Y\boxtimes Q^\vee)
  \simeq \operatorname{Hom}(Q^\vee\boxtimes Q,Y)
  \simeq \operatorname{Hom}(Q,Q\boxtimes Y)
\]
identify the two commuting conditions. In the middle both say that evaluating after acting on the first factor agrees with evaluating after acting on the second, as maps from $Q^\vee\boxtimes B\boxtimes Q$.

If $B^{2t}U$ were proper in $Q\boxtimes X$, its annihilator $S\subset X^\vee\boxtimes Q^\vee$ would be nonzero. In the reversed tensor order $Q^\vee$ is the acted-on factor and $X^\vee$ is the simple auxiliary factor. By transposition $SB^t$ annihilates $B^tU$. But each of these subobjects has Frobenius--Perron dimension strictly greater than $qf_X/2$ by the estimate just proved, applied in the two orders. This is impossible since the annihilator of $B^tU$ is dual to the quotient by $B^tU$.
\end{proof}

\subsection{Interpolation with a fixed input}\label{sec:internalend}

We now construct the pair required by \eqref{eq:unittensor}. In fact we can prescribe the entries of any one column of intertwining operators. Use $F,D_3,L_3,H$ from \eqref{eq:shortiter}. Choose an integer $R\ge\max(2,F)$ and put
\begin{equation}\label{eq:actionsdepth}
                 e=\lceil\log_2(2n(R))\rceil ,
\end{equation}
where $n(R)$ is given by \eqref{eq:wordlength}. Superscripts $\circ e$ indicate iteration.

\begin{theorem}\label{thm:vacmatrix}
Let $V$ be strongly rational. Take $a\ge H$, a nonzero $u\in M^k_s$ and a weight $t$, with $s,t\le a$. For every simple label $j$ and any bases $(I^p_\alpha)_\alpha$ of $\mathcal I_{jk}^p$, the following map is onto.
\begin{equation}\label{eq:onecolumn}
 M^j_{\le L_3^{\circ e}(a)}
   \longrightarrow \bigoplus_{p,\alpha} M^p_t,\qquad
      b\longmapsto\big(\proj_t I^p_\alpha(b,1)u\big)_{p,\alpha}.
\end{equation}
\end{theorem}

\begin{proof}
There are two steps. First we reach an arbitrary column by a product of at most $2n(R)$ operators, all with input states of weight at most $a$. Then we replace adjacent pairs simultaneously. One such replacement changes the weight bound from $a_0$ to $L_3(a_0)$, so $e$ replacements give the asserted cutoff. We keep the fusion multiplicities in both steps by working in the opposite category.

\emph{Packaging the coefficient spaces.}
Use the opposite linear category $\mathcal D=\operatorname{Rep}(V)^{\rm op}$, with the tensor factors in the same order and with the opposite inverse associator. This is a fusion category. Write $i$ also for its simple object of label $i$ and use $\boxtimes$ for its tensor product. A tensor product with a vector space denotes a multiplicity space. Put
\[
 Q_s=\bigoplus_i M^i_s\otimes i,\qquad Q=\bigoplus_{s\le a} Q_s .
\]
Thus $\operatorname{Hom}_{\mathcal D}(i,Q_s)=M^i_s$. Viewed back in the original category, the multiplicity space of $i$ in $Q_s$ is $(M^i_s)^*$.

For $s,t\le a$ and a homogeneous $w\in M^i$ use the map
\begin{equation}\label{eq:internalletter}
        C_{ts}(w)\colon i\boxtimes Q_s\longrightarrow Q_t
\end{equation}
whose $j,k$ block is the sum over basis operators $I\in\mathcal I_{ij}^k$ of
\[
         I_t(w,-)\otimes I^* .
\]
Here $I^*\colon i\boxtimes j\to k$ in $\mathcal D$ is the inclusion $k\to i\boxtimes j$ in the original category dual to the projection $I$. In particular $I'I^*=\delta_{I',I}\id_k$ in the original category. The sum is independent of the basis, since a basis change acts on the two factors by mutually inverse matrices. A letter will mean the whole map $C_{ts}(w)$, with $s,t$ specified and all simple labels in $Q_s,Q_t$ retained.

Take one copy of each input space for each ordered pair of weights $s,t$ occurring in $Q$. For $a_0\ge a$ we get a single action
\[
 A(a_0)=\bigoplus_{s,t\le a}\ \bigoplus_i M^i_{\le a_0}\otimes i,
      \qquad \rho_{a_0}\colon A(a_0)\boxtimes Q\longrightarrow Q .
\]
On the copy indexed by $s,t$ use \eqref{eq:internalletter} from $Q_s$ to $Q_t$ and zero on all other weights. In particular $\vac$ in the $s,s$ copy acts as the weight projection. Their sum gives the identity.

\emph{Reaching a prescribed column.}
Use $B=A(a)\boxtimes A(a)$ acting by two successive letters. Since the identity is available, every single letter acts through $B$ as well.

Given a nonzero map $Y\to Q$ from a simple object, take a weight $r$ where the corresponding vector is nonzero. Use a letter from $r$ to zero with a vector of label $Y^\vee$ in weight $r$, or one of its $L(1)$-descendants. By \compref{eq:pairinverse}{15}{(I.3.4)} some such letter has nonzero vacuum coefficient. Restricting the source $Y^\vee\boxtimes Y$ to the unit summand gives precisely the vacuum line in $Q_0$. From the vacuum a second letter reaches every vector by creation. Thus $B\boxtimes Y\to Q$ is onto.

The sum of the weight projections with $s\ne0$ and the block $C_{10}(\omega)$ have common kernel the vacuum line. Indeed $C_{10}(\omega)$ acts on $Q_0$ as $L(-1)$, with the zero map understood if $Q_1=0$. By \compref{eq:vactrans}{55}{(I.7.1)} its kernel consists of the images of $\vac$ under module maps from $V$, so only the vacuum line survives. Apply \cref{thm:shortact} to the nonzero map
\[
      \mathbf1\longrightarrow k\boxtimes k^\vee
          \xrightarrow{u\boxtimes\id} Q\boxtimes k^\vee .
\]
It gives an epimorphism $B^{\boxtimes n(R)}\to Q\boxtimes k^\vee$. In other words, $2n(R)$ successive actions suffice, starting from $u$ with the $k^\vee$ factor carried along.

\emph{Replacing two actions by one.}
We claim that for $a_0\ge a$ there is a map
\begin{equation}\label{eq:internalproduct}
         P\colon A(a_0)\boxtimes A(a_0)\longrightarrow A(L_3(a_0)),
     \qquad \rho_{a_0}(\id\boxtimes \rho_{a_0})
                 =\rho_{L_3(a_0)}(P\boxtimes\id).
\end{equation}
By semisimplicity it suffices to find the replacement on each simple summand of each pair of letters. Incompatible intermediate weights give zero.

Take basis states $w\in M^i_\alpha,b\in M^j_\beta$ of weights through $a_0$, a simple label $x$ and a morphism $f\colon x\to i\boxtimes j$ in $\mathcal D$. It is an operator $I_f\in\mathcal I_{ij}^x$ in the original category. For fixed $s,t\le a$ consider the series in $\operatorname{Hom}_{\mathcal D}(x\boxtimes Q_s,Q_t)$
\[
   \sum_r z^{r-\beta-s}\,
       C_{tr}(w)(\id_i\boxtimes C_{rs}(b))(f\boxtimes\id_{Q_s}),
\]
with associators understood. Here $r$ ranges over all intermediate weights, extending the definition \eqref{eq:internalletter} to these blocks. Its expansion near $1$ is
\begin{equation}\label{eq:internaliterate}
        \sum_v(1-z)^{v-\alpha-\beta}z^{t-v-s}
                 C_{ts}\big((I_f)_v(w,b)\big).
\end{equation}
To see the role of the opposite category, pair the block from $l$ to $k$ with $Z\colon x\boxtimes l\to k$ in the original category. For a product through $d$ with operators $U\in\mathcal I_{jl}^d$ and $W\in\mathcal I_{id}^k$, its coefficient is the scalar on $k$ given by
\[
                Z(I_f\boxtimes\id_l)(\id_i\boxtimes U^*)W^* .
\]
This is precisely the coefficient of the product channel in the expansion of the iterate $Z(I_f\boxtimes\id_l)$, by the dual basis identity. Associativity therefore gives \eqref{eq:internaliterate}.

Apply any linear functional on the indicated Hom space killing $C_{ts}(d)$ for all $d\in M^x_{\le L_3(a_0)}$. By \eqref{eq:internaliterate} the initial branch of the resulting function has order greater than $L_3(a_0)-2a_0$ at $1$. Its scalar continuations span a space of dimension at most
\[
    \sum_{l,k}N_{xl}^k
      \dim\operatorname{Hom}(i\boxtimes j\boxtimes l,k)
        =\tr(N_{x^\vee}N_i N_j)\le F^{3/2}\le D_3 .
\]
Indeed for each basis element at $x,l,k$ the outside matrix coefficients are combined with the same tensor of input and dual output vectors through every continuation. The equality follows by taking the dimension of the Hom space from $x\boxtimes l$ to $i\boxtimes j\boxtimes l$ and summing over $l$. Every branch has order at least $-3a_0$ at $0,1,\infty$ by \compref{eq:modulefour}{16}{(I.3.8)} and its expansions. Hence the function vanishes by \eqref{eq:loopcost}. Taking the coefficient at zero for the chosen intermediate weight $r\le a$ shows that the composite on $f$ belongs to the span of the $C_{ts}(d)$. Choose such a $d$ by linearity. Putting its map $x\to A(L_3(a_0))$ in the $s,t$ copy defines $P$ on this summand and proves \eqref{eq:internalproduct}.

\emph{Reading off the column.}
Pad the $2n(R)$ letters with identities to length $2^e$. Replace adjacent pairs simultaneously, repeating $e$ times. The epimorphism constructed above thus factors through the action of a single letter on $u$,
\[
              A(L_3^{\circ e}(a))\longrightarrow Q\boxtimes k^\vee .
\]
This map too is onto. Apply $\operatorname{Hom}_{\mathcal D}(j,-)$ and project to weight $t$. By semisimplicity and adjunction we can prescribe any map $j\boxtimes k\to Q_t$. Only the $s,t$ copy of label $j$ in the source contributes. Its vector $b$ gives exactly the entries in \eqref{eq:onecolumn} by \eqref{eq:internalletter}.
\end{proof}

To get \eqref{eq:unittensor} take $j=k^\vee$, a nonzero lowest vector $u$ of $M^k$, and $t=0$ in \eqref{eq:onecolumn}. Prescribe $\vac$ in the vacuum component and zero in every other component. With $a=H$ in \cref{thm:vacmatrix} we obtain the required pair at
\begin{equation}\label{eq:unitall}
                          a_*=L_3^{\circ e}(H).
\end{equation}
This proves the asserted choice of cutoff in \cref{prop:loopdensity}.

\subsection{Recovering the module actions and the intertwiners}\label{sec:recovertable}

Here are sufficient cutoffs. Use any integer $R\ge2$ bounding the Frobenius--Perron dimensions of the two categories, for instance any integer at least $\max\{2,D(r)\}$ with $D(r)$ from \compref{prop:effchars}{23}{Proposition~I.3.7}. Write $A=\max\{0,C/24+(R-1)/2\}$ and take
\[
                u=\lceil\log_2(2n(R))\rceil
\]
as in \eqref{eq:actionsdepth}. We may take $u=0$ if in both VOAs $(M^i)_0=0$ whenever $i\ne0$ and $N_{k^\vee k}^i>0$ for at least one $k$. A sufficient condition is $h_i\notin\Z_{\le0}$ for every nonvacuum label $i$. For example the Yang--Lee model satisfies it even though its nonvacuum lowest weight is $-1/5$. For $s=3,5$ take $D_s=\max\{2R,\lceil R^{s/2}\rceil\}$ in \eqref{eq:shortiter}. Put $L=L_5$, or $L=L_3$ if both VOAs are positive. Take
\begin{equation}\label{eq:barecut}
\begin{aligned}
 H_0&=\left\lceil\max\{R,C/4+5(R-1)/2,A+J(R,A)\}\right\rceil,\\
 H&=L_3^{\circ u}(H_0),\qquad K=L^{\circ2}(H),\qquad b=L^{\circ4}(H),\\
 P&=3L(b),\qquad n_0=\max\{P+1,\lceil H+J(2R,H)+RP/6\rceil\} .
\end{aligned}
\end{equation}
The superscript denotes iteration, and $J(d,A)=(d-1)(A+d/12)$. These bounds grow at most linearly in $1+\max(C,0)$ for fixed $R,u$. Both $R$ and $u$ may be chosen in terms of $r$ alone. We make no assumption on a bound for $\dim R_V$.

To read the proof, start at the small end of the cutoffs. The weights through $H$ contain all lowest spaces. We distinguish each intertwining operator through $L(H)$ and compare four-point functions there using coefficients through $K=L(L(H))$. To recover the operators through $K$ we use vacuum channels with inputs through $L(K)$, hence module actions through $b=L(L(K))$. Finally $P$ bounds the states used in the traces recovering those actions, and $n_0$ bounds the coefficients of the traces. The proof follows this list in reverse.

The key point is that a trace with possibly negative coefficients still pairs a direct sum of matrix algebras nondegenerately when each coefficient is nonzero. The modular transform of the vacuum trace supplies just such a trace. We first bound the weights needed to replace a product of modes by single modes.

\begin{lemma}\label[lemma]{lem:moderange}
Let $V$ be a VOA of CFT type. Suppose the untwisted modules under consideration have real conformal weights bounded below by $-H$, where $H$ is a nonnegative integer. Take a product of $l\ge1$ modes of homogeneous states $u_1,\ldots,u_l$ in the VOA, acting along a fixed sequence of weights in $[-H,b]$, for an integer $b\ge0$. On the initial weight space it is a linear combination of single modes of the same total degree. The states in these modes can be formed using products through weight
\[
                     \sum_j\wt u_j+2(l-1)(b+H).
\]
The formula is common to all the modules.
\end{lemma}

\begin{proof}
For two consecutive modes $a_p u_q$, let $t$ be the intermediate weight and $s$ the final weight. Use \compref{eq:singlemode}{36}{(I.5.2)} with $e=\wt a+b+H$, since every entering weight is at most $b$. We have $i\le e$ because $e$ is a nonnegative integer. The entire inner sum vanishes for $j>t+H$. Indeed each term $P_{j+l}=a_{p-j-l}u_{q+j+l}v$ in the proof of \compref{eq:singlemode}{36}{(I.5.2)} passes through weight $t-j-l<-H$. Thus the new states have weights
\[
   \wt(a_{p-e-j+i}u)=\wt u+s-t+e+j-i
                         \le\wt a+\wt u+2(b+H).
\]

Each replacement leaves the weights at the two ends unchanged. Repeating proves the lemma.
\end{proof}

\begin{proof}[\hypertarget{proof-barerecover}{Proof} of \cref{thm:barerecover}]
Identify the two tables through $n_0$, with the possible exception of the product having all three weights $n_0$. For the smaller set of modes this follows from \cref{thm:onedegree}. We will need the top space only for traces of states through $P<n_0$. Their central charges agree by $\omega_3\omega$. In each VOA the rank is at most $R$, the effective central charge is at most $24A$ and all lowest weights lie in $[-H,H]$ by \compref{eq:minweight}{19}{(I.3.15)}, \compref{eq:fpchannels}{20}{(I.3.18)} and \compref{lem:twistlevel}{21}{Lemma~I.3.5}. The number $H$ suffices for \compref{lem:recoverall}{34}{Lemma~I.4.7} by \compref{cor:numericalrecover}{35}{Corollary~I.4.8}.

We use two estimates for any integer $a\ge H$.
\begin{enumerate}
\item Use $H_0$ for $H$ in \eqref{eq:shortiter}. The same numerical bounds give $H_0\ge\max(2,\max_i|h_i|)$. When $u=0$, dual lowest vectors give \eqref{eq:unittensor} at $H_0$, since only the vacuum component can survive in weight zero. Otherwise \cref{thm:vacmatrix} gives it at $H$ of \eqref{eq:barecut}. By \cref{prop:loopdensity} we have surjectivity in \eqref{eq:alldensity} with $B(a)=L(a)-4a$.

\item For fixed external weights at most $a$, a scalar four-point function from either VOA is determined, even in comparison with the other VOA, by its terms through intermediate weight $L(a)$ at any one of the three punctures. Here the labels and matrices of continuation need not yet be identified. Indeed a difference of scalar functions has continuation space of dimension $p\le2R$ by \compref{eq:fpchannels}{20}{(I.3.18)}. All orders at all punctures are at least $-3a$, and at the specified puncture the difference has order greater than $L(a)-2a$. At $1$ one uses the triangular expansion with factor $z^{D-t-C}$ in the notation of \compref{sec:fusion}{15}{Section~I.3}. Thus \eqref{eq:loopcost} gives vanishing since both $D_s\ge2R$. The same proof applies to a sum of channels within either system.
\end{enumerate}

\emph{Step 1. Recover all the actions through $b$.}
Let
\[
             E=\bigoplus_i\End(M^i_{\le b}),\qquad
             \ell(X)=\sum_i S_{0i}\tr(X_i).
\]
Use as generators of the vector space $E$ the blocks from weight $t$ to $s$ of the action at $1$ of states $w\in V_{\le B(b)}$, with all other blocks set to zero. These span by the first estimate. Index the blocks on both sides by the union of the two finite sets of weights through $b$, using zero for missing blocks. For homogeneous $w$ and integral $t-s$ the block uses $w_{\wt w+t-s-1}$. The other blocks are zero.

We claim that the values of $\ell$ on products of two or three generators are the same on the two sides. Only a cycle of matching weights contributes. On its starting weight space the projections can be omitted since each mode has the specified degree. By \cref{lem:moderange} the product is a sum of zero modes of states of weights at most $3B(b)+4(b+H)\le 3L(b)=P$, identified by the given table. Split each state into its bracket weight components. This uses only $L[0]$ on $V_{\le P}$, hence gives the same components in both tables.

For a component $w$ of bracket weight $k\le P$, the vacuum traces $Z_0(w)=\tr_V o(w)q^{L(0)-c/24}$ agree. In fact the table gives their coefficients through exponent $n_0-c/24$. A nonzero difference has at most $2R$ independent translates in weight $k$, with orders at least $-H$. As in \compref{eq:levelval}{22}{(I.3.22)} its order would be at most
\[
                         J(2R,H)+2Rk/12
\]
by \compref{eq:cusporders}{17}{(I.3.10)} for the full group. But $n_0-c/24\ge J(2R,H)+2RP/12$ by \eqref{eq:barecut}, since $H\ge c/24$. Thus $Z_0(w)|_k\sh$ agrees as well. Its coefficient at exponent $t-c/24$ is exactly the required weighted trace on the space of weight $t$.

Since every $S_{0i}\ne0$, the pairing $\ell(XY)$ on $E$ is nondegenerate. The values on pairs of generators give all linear relations, and the values on triples then give the multiplication. The resulting algebra isomorphism matches the simple matrix blocks up to permutation. On each block it is induced by an isomorphism of the underlying spaces, preserving the weights because the blocks of the vacuum give the grading projections. All modules are present since $b\ge H$. The given identification of the vacuum spaces through $b$ intertwines every generator, since the acting states have weights at most $B(b)<n_0$. It therefore identifies the vacuum blocks.

The identification also matches dual labels and we can take the module isomorphisms to preserve the chosen pairings. Indeed the adjoint operation on these blocks uses the contragredient formula with $L(1)$ on the state $w$, so is preserved by the algebra isomorphism. It exchanges dual blocks. On each pair the two resulting perfect pairings differ by a scalar since the full matrix algebra acts. For two distinct dual labels choose the reverse pairing by transposition and rescale one module isomorphism. On a self-dual block rescale by a square root of the required factor. This works for an alternating pairing as well as for a symmetric one. The vacuum pairing already agrees by \compref{eq:contract}{11}{(I.2.2)}.

\emph{Step 2. Recover the spaces of operators.}
By \eqref{eq:allinput}, for any two fixed nonzero lowest vectors $b_0\in M^j$, $a_0\in M^i$ and any output label $k$, the map
\begin{equation}\label{eq:onepairio}
           \mathcal I_{ji}^k\longrightarrow M^k_{\le L(H)},\qquad
           I\longmapsto\proj_{\le L(H)} I(b_0,1)a_0
\end{equation}
is injective. We will use it for both families of operators in \cref{lem:pairedvac}.

Put $K=L^{\circ2}(H)$. We compare the arrays of coefficients of every intertwining operator with all three weights at most $K$. First the vacuum iterates \eqref{eq:crossvac} on the two sides agree for all four weights at most $L(K)$. Their coefficients at $1$ through intermediate weight $b=L(L(K))$ agree by Step~1 and contragredience \cite[(4.54)]{LiReg}. Apply our second estimate. On expanding the continuation at zero, \cref{lem:pairedvac} therefore identifies the sums
\begin{equation}\label{eq:barepair}
                  \sum_{k,\alpha}
                  \big(v,J_\alpha^k(a',1) I_{\alpha,t}^k(u,a)\big)
\end{equation}
over all intermediate labels with a given weight $t$. Here $u$ denotes the input called $b$ in \eqref{eq:crossvac}.

It suffices to test the intermediate vector against a row and return the result to one fixed lowest vector. Fix $k$, nonzero lowest vectors $x\in M^k$ and $a'\in M^{j^\vee}$, and a functional $\lambda$ on $M^k_t$ with $t\le K$. By \eqref{eq:uniformdensity} at $K$ the map
\[
                y\longmapsto\lambda(y)x
\]
on that space, zero on the other labels, is a sum of blocks of modes $w_m$ for homogeneous $w$ of weight at most $B(K)$, with output weight $h_k$. Step~1 gives the same expression on both sides.

We can insert this map between the two operators of \eqref{eq:barepair} for $\wt u,\wt a\le K$. Indeed each summand uses only
\begin{equation}\label{eq:barecomm}
  w_m I_t(u,a)=I_{h_k}(u,w_m a)+
                     \sum_{l\ge0}\binom ml I_{h_k}(w_l u,a),
            \qquad m=\wt w+t-h_k-1 .
\end{equation}
The two changed inputs have weights at most $2K+H$ and $K+B(K)$ respectively, hence at most $L(K)$. They are known by Step~1. The sum is finite by truncation. Apply \eqref{eq:barepair} at weight $h_k$ to each pair of changed inputs on the right of \eqref{eq:barecomm}. Summing the chosen blocks cancels every other intermediate label of the original weight $t$, even if it also contains weight $h_k$. We obtain the same values
\[
                \sum_\alpha (v,J_\alpha^k(a',1)x)\,
                               \lambda(I_{\alpha,t}^k(u,a))
\]
in both VOAs, also as $\lambda,t,u,a$ vary.

By \eqref{eq:onepairio} for the $J$'s, varying $v$ through $L(H)$ prescribes all the scalar coefficients in this sum independently. Thus the image of the map from $v$ to the array indexed by $\lambda,t,u,a$ is exactly the space of truncated operators $I$. By \eqref{eq:onepairio} for the $I$'s, truncation through $K$ is injective. This identifies the fusion multiplicities and lets us choose matching bases of operators through $K$. Keep the given actions, their opposites and the vacuum operators, which already agree.

\emph{Step 3. Recover fusing and exchange.}
Put $a_1=L(H)$. We first check independence of the product channels as families on external inputs through $a_1$. In a relation take the coefficient at the lowest weight $h_k$ of a chosen intermediate label. Fix the second inner input at a nonzero lowest vector. By \eqref{eq:alldensity} at $H$, varying the first input through $B(H)\le a_1$ prescribes a nonzero lowest vector of $M^k$ in one chosen slot and zero in all other slots at this weight. The exponent at zero depends on the weight of this first input. Extract the coefficient for each homogeneous input first and only then take the linear combination. We are left with a relation on the outer operators. Fix their first input at a nonzero lowest vector and use \eqref{eq:onepairio} to conclude that every coefficient in that slot is zero.

In the bases of Step~2 the expansions of each product and each iterate through intermediate weight $L(a_1)=K$ agree for these external inputs. The second estimate identifies their analytic continuations along the same paths. Express each iterate in the independent product basis to see that the fusing matrices agree. Skew symmetry gives the exchange matrices, since in \compref{eq:skewio}{15}{(I.3.2)} translation only raises weights and the operators are distinguished by \eqref{eq:onepairio}. The twists already agree by the gradings.

\emph{Step 4. Extend the identification.}
We have now supplied precisely the common bases, continuation matrices and products used in \compref{lem:recoverall}{34}{Lemma~I.4.7}. Run its induction with starting weight $K\ge H$. This gives a VOA isomorphism agreeing with the given map through $K$.

To prove uniqueness, let an automorphism act trivially on $V_{\le K}$. It permutes the simple modules by transport. On weights through $L(H)$ it fixes the actions of all states used in \eqref{eq:uniformdensity}, since $B(L(H))\le K$. Simultaneous surjectivity forces the permutation to be trivial and the transporting maps to be scalars on these truncations. Normalize the maps to be the identity there. They act trivially on every intertwining space by \eqref{eq:onepairio}. Thus they preserve all the products of \compref{prop:modulespan}{26}{Proposition~I.4.3}, and also the Virasoro actions. Induction from $H$ by that proposition makes them the identity everywhere. On the vacuum module the transporting map fixing the vacuum is the original automorphism.

There is a useful variant if agreement is wanted through a prescribed integer $K'\ge K$. Keep $H$ fixed and in \eqref{eq:barecut} replace $b$ by $L^{\circ 2}(K')$, recomputing $P$ and $n_0$ from this $b$. Step~1 supplies the actions through the new $b$. Step~2 with $K'$ in place of $K$ then identifies all operator coefficients through $K'$. Step~3 uses only the original range through $K$, and Step~4 starts at $K'$. Uniqueness already follows from agreement through $K$.
\end{proof}

\begin{corollary}\label[corollary]{cor:barealgo}
Under the hypotheses of \cref{thm:barerecover}, the action of $\Aut(V)$ on $V_{\le K}$ is faithful. Its image consists exactly of the restrictions to $V_{\le K}$ of the graded automorphisms of $V_{\le n_0}$ that fix the vacuum and preserve the degree $-1$ modes \eqref{eq:onedegree}.
\end{corollary}

\begin{proof}
Every VOA automorphism preserves the indicated modes, and each automorphism of the data restricts through $K$ to a map with a unique extension by \cref{thm:barerecover}.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\raggedright
\bibitem{ABD}
T. Abe, G. Buhl, C. Dong, Rationality, regularity, and $C_2$-cofiniteness, Trans. Amer. Math. Soc. 356 (2004) 3391--3402, \arx{math/0204021v1}.

\bibitem{AK}
D. Addabbo, C.A. Keller, Modularity of vertex operator algebra correlators with zero modes, J. Algebra 692 (2026) 27--69, \arx{2411.08008v2}.

\bibitem{CM}
S. Carnahan, M. Miyamoto, Regularity of fixed-point vertex operator subalgebras, \arx{1603.05645v4}.

\bibitem{CSZ}
K. Coulembier, M. Stroi\'nski, T. Zorman, Simple algebras and exact module categories, \arx{2501.06629v3}.

\bibitem{DMNO}
A. Davydov, M. M\"uger, D. Nikshych, V. Ostrik, The Witt group of non-degenerate braided fusion categories, J. Reine Angew. Math. 677 (2013) 135--177, \arx{1009.2117v2}.

\bibitem{DGL}
C. Dong, R.L. Griess, Jr., C.H. Lam, Uniqueness results for the moonshine vertex operator algebra, Amer. J. Math. 129 (2007) 583--609, \arx{math/0506321v1}.

\bibitem{DJJR}
C. Dong, Z. Jiang, N. Jing, L. Ren, Uniqueness of the Moonshine vertex operator algebra, \arx{2612.27814v1}.

\bibitem{DLM}
C. Dong, H. Li, G. Mason, Modular-invariance of trace functions in orbifold theory and generalized Moonshine, Comm. Math. Phys. 214 (2000) 1--56, \arx{q-alg/9703016v2}.

\bibitem{DLN}
C. Dong, X. Lin, S.-H. Ng, Congruence property in conformal field theory, Algebra Number Theory 9 (2015) 2121--2166, \arx{1201.6644v7}.

\bibitem{DMRank}
C. Dong, G. Mason, Rational vertex operator algebras and the effective central charge, Int. Math. Res. Not. 2004 (2004) 2989--3008, \arx{math/0201318v1}.

\bibitem{DMSmall}
C. Dong, G. Mason, Holomorphic vertex operator algebras of small central charge, Pacific J. Math. 213 (2004) 253--266, \arx{math/0203005v1}.

\bibitem{DMInt}
C. Dong, G. Mason, Integrability of $C_2$-cofinite vertex operator algebras, Int. Math. Res. Not. 2006 (2006) 80468, \arx{math/0601569v1}.

\bibitem{DSW}
C. Dong, K. Sun, H. Wang, Holomorphic integer-graded vertex operator superalgebras are purely even, \arx{2611.12417v1}.

\bibitem{EZ}
M. Eichler, D. Zagier, The Theory of Jacobi Forms, Progress in Mathematics, vol. 55, Birkh\"auser, Boston, 1985.

\bibitem{ENO1}
P. Etingof, D. Nikshych, V. Ostrik, On fusion categories, Ann. of Math. (2) 162 (2005) 581--642, \arx{math/0203060v11}.

\bibitem{EP}
P. Etingof, D. Penneys, Rigidity of non-negligible objects of moderate growth in braided categories, Forum Math. Pi 14 (2026) e7, \arx{2412.17681v3}.

\bibitem{GG}
M.R. Gaberdiel, T. Gannon, Zhu's algebra, the $C_2$ algebra, and twisted modules, Contemp. Math. 497 (2009) 65--78, \arx{0811.3892v1}.

\bibitem{GNik}
J. Green, D. Nikshych, On the braid group representations coming from weakly group-theoretical fusion categories, \arx{1911.02633v1}.

\bibitem{HS}
J. Han, Y. Shen, Twisted regularity and cofiniteness for vertex operator algebras, \arx{2612.38418v1}.

\bibitem{HDiff}
Y.-Z. Huang, Differential equations and intertwining operators, Commun. Contemp. Math. 7 (2005) 375--400, \arx{math/0206206v3}.

\bibitem{HTor}
Y.-Z. Huang, Differential equations, duality and modular invariance, Commun. Contemp. Math. 7 (2005) 649--706, \arx{math/0303049v4}.

\bibitem{HVer}
Y.-Z. Huang, Vertex operator algebras and the Verlinde conjecture, Commun. Contemp. Math. 10 (2008) 103--154, \arx{math/0406291v3}.

\bibitem{HKL}
Y.-Z. Huang, A. Kirillov, Jr., J. Lepowsky, Braided tensor categories and extensions of vertex operator algebras, Comm. Math. Phys. 337 (2015) 1143--1159, \arx{1406.3420v1}.

\bibitem{LL}
J. Lepowsky, H. Li, Introduction to Vertex Operator Algebras and Their Representations, Progress in Mathematics, vol. 227, Birkh\"auser, Boston, 2004.

\bibitem{LiForm}
H. Li, Symmetric invariant bilinear forms on vertex operator algebras, J. Pure Appl. Algebra 96 (1994) 279--297.

\bibitem{LiReg}
H. Li, Regular representations of vertex operator algebras, Commun. Contemp. Math. 4 (2002) 639--683, \arx{math/9908108v1}.

\bibitem{LiFil}
H. Li, Abelianizing vertex algebras, Comm. Math. Phys. 259 (2005) 391--411, \arx{math/0409140v1}.

\bibitem{Liu}
J. Liu, Rational vertex operator algebras with $C_1$-cofinite modules, \arx{2612.33254v1}.

\bibitem{Matsuo}
A. Matsuo, Norton's trace formulae for the Griess algebra of a vertex operator algebra with larger symmetry, Comm. Math. Phys. 224 (2001) 565--591, \arx{math/0007169v1}.

\bibitem{McR}
R. McRae, On rationality for $C_2$-cofinite vertex operator algebras, Camb. J. Math. 14 (2026) 1--115, \arx{2108.01898v3}.

\bibitem{McRP}
R. McRae, Rigidity for pivotal braided $r$-categories of moderate growth and applications to vertex operator algebras, \arx{2611.17732v1}.

\bibitem{Miy}
M. Miyamoto, Modular invariance of vertex operator algebras satisfying $C_2$-cofiniteness, Duke Math. J. 122 (2004) 51--91, \arx{math/0209101v2}.

\bibitem{MR}
S. M\"oller, B.C. Rayhaun, Equivalence relations on vertex operator algebras, I. Genus, \arx{2408.07117v1}.

\bibitem{NarSes}
M.S. Narasimhan, C.S. Seshadri, Stable and unitary vector bundles on a compact Riemann surface, Ann. of Math. (2) 82 (1965) 540--567.

\bibitem{Nitsure}
N. Nitsure, The Narasimhan--Seshadri theorem revisited, \arx{2509.24617v1}.

\bibitem{Shen}
Y. Shen, $C_2$-cofiniteness of vertex operator algebras and their twisted modules, \arx{2612.34624v2}.

\bibitem{Parent}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type, \href{https://hexagonmath.org/2612.07761v2}{Hexagon 2612.07761v2}.

\bibitem{ShenI}
Y. Shen, Finiteness and deformation rigidity of regular vertex operator algebras of CFT type I: Bulk genera, character vectors and deformations over local rings, companion manuscript.

\bibitem{WY}
H. Wang, J. Yang, Equivalence between rationality and modular invariance under $C_2$-cofiniteness, \arx{2610.36565v1}.

\bibitem{Zhu}
Y. Zhu, Modular invariance of characters of vertex operator algebras, J. Amer. Math. Soc. 9 (1996) 237--302.
\end{thebibliography}
\end{document}